\documentclass[11pt,a4paper]{article}
\usepackage[width=166mm,height=244mm,top=25mm,headheight=15pt,
            headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,booktabs,microtype}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathrsfs}
\input{glyphtounicode}
\usepackage{xcolor,enumitem,needspace,fancyhdr}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\usepackage{titlesec}
\titleformat{\section}{\Large\bfseries\color{accent}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries\color{accent}}{\thesubsection}{0.7em}{}
\definecolor{accent}{HTML}{163F58}
\definecolor{quiet}{HTML}{455462}
\definecolor{internal}{HTML}{125A69}
\hypersetup{
  pdftitle={Picard divisibility and vanishing of base-change kernels for degree-nine covers in characteristic three},
  pdfauthor={Rui Hao},
  pdfsubject={Picard groups and logarithmic cohomology of covers of the affine line times the multiplicative group},
  pdfkeywords={Cartier operator, de Rham-Witt complex, Picard group, wild ramification, topological Hochschild homology},
  colorlinks=true,linkcolor=internal,citecolor=internal,urlcolor=internal,
  pdfdisplaydoctitle=true}
\fancypagestyle{opening}{%
 \fancyhf{}
 \fancyfoot[R]{\small\thepage}}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=2.1em}
\setlist[itemize]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.6em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{main}{9pt plus 2pt}{9pt plus 2pt}{\itshape}{}%
 {\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{mainthm}{Theorem}

\theoremstyle{plain}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}

\newcommand{\FF}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\sL}{\mathscr L}

\newcommand{\cK}{\mathcal K}

\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}

\newcommand{\Rrel}{\mathrm{rel}}
\newcommand{\ellr}{\ell_{\Rrel}}

\newcommand{\sep}{\mathrm{sep}}
\newcommand{\ks}{K^{\sep}}
\newcommand{\vk}{\overline K}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\divi}{\operatorname{div}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\THH}{\operatorname{THH}}
\newcommand{\holim}{\operatorname*{holim}}
\newcommand{\dlog}{d\log}

\newcommand{\trans}{\mathsf t}

\newcommand{\proofpart}[1]{\par\medskip\noindent\textit{#1.}\enspace}

\theoremstyle{plain}
\newtheorem{theorem}[prop]{Theorem}
\newtheorem{proposition}[prop]{Proposition}

\theoremstyle{definition}

\begin{document}

\thispagestyle{opening}
\begin{center}
{\fontsize{16.8}{21}\selectfont\bfseries\color{accent}
Picard divisibility and vanishing of base-change\\
kernels for degree-nine covers in characteristic three\par}
\vspace{9pt}
{\large Rui Hao\par}
\end{center}
\begin{abstract}
We prove that the three-primary torsion in the Picard group of a family
of degree-nine covers of the affine line times the multiplicative group
is divisible. We work over the algebraic closure of the field of three
elements. The generic projection has arithmetic and geometric group
$\operatorname{PSL}_2(8)$, dihedral inertia of order eighteen at both
ends, lower jumps $1,7$ and a noncube product of leading coefficients.
Every rational three-torsion class on the generic open curve comes
from a constant genus-three curve after a separable extension of degree
prime to three, unless the group already vanishes. A finite flat norm
then supplies division points on the original surface. We also prove
injectivity on first cohomology with coefficients in units modulo cubes.
Together these results give vanishing of the base-change kernels at all
lengths in the fixed-point tower of topological Hochschild homology.
\end{abstract}

\section{Introduction}\label{sec:intro}

A class of order three in a higher base-change kernel can arise from
a line bundle even when the first kernel is zero. For the degree-nine
case of \cite[Theorem~D]{Hao}, we eliminate both sources of classes.
The main geometric assertion concerns divisibility on a surface, where
the relations among components of each special fibre matter.

\paragraph{Hypotheses.}
Put $k=\overline{\FF}_3$ and $K=k(u)$. Let $p$ be a connected finite
\'etale cover of degree nine of $\Spec\FF_3[u,v_0^{\pm1}]$. Write
\[
 U\longrightarrow X=\Spec k[u,v_0^{\pm1}]
\]
for its base change to $k$. The generic fibre of $U$ over the $u$-line
is $Y^\circ=Y-\{P,Q\}$, with $Y/K$ smooth, projective and geometrically
integral, $P,Q\in Y(K)$ distinct and $\divi_Y(v_0)=9(P-Q)$.
We impose the following conditions on the separable map $v_0$.
\begin{enumerate}[label=(\roman*),leftmargin=2.3em,itemsep=2pt,topsep=4pt]
\item Its Galois closure over $K(v_0)$ and the geometric Galois closure
both have group $G=\PSL_2(8)$ in its natural nine-point action.
\item At zero and infinity inertia is dihedral of order eighteen
with lower wild jumps $1,7$.
\item In local parameters at $P,Q$ let $A_P,A_Q$ be the leading polar
coefficients of $v_0^{-1},v_0$, respectively. Then $t=A_PA_Q\notin K^3$.
\end{enumerate}
The last condition is independent of the parameters, since their
replacement changes each coefficient by a ninth power. We choose
parameters over $\FF_3(u)$, using uniqueness of the points over
the ends and descent of their rationality. The automorphism $\tau$
cubes the constants and fixes the original cover, in particular $u,v_0$.

\vfill
{\footnotesize\color{quiet}\noindent\rule{.24\linewidth}{.35pt}\par
\smallskip\noindent\textbf{Rights notice.} No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par}
\newpage
\paragraph{The Picard group and the first restriction.}
For $m\ge1$ let $\sL_m=\Gm/(\Gm)^{3^m}$ on the small \'etale site.
Put $i_m:H^1(X,\sL_m)\to H^1(U,\sL_m)$, $i=i_1$ and $E_m=\ker i_m$. Put $h_1=\dim_{\FF_3} E_1$.
Here $X_{\rm base}$ also denotes $X$ when $X$ is used as a function.
For an abelian group $A$, write $A[3^\infty]=\bigcup_{r\ge1}A[3^r]$.

\begin{mainthm}\label{thm:main}
Under the hypotheses above, generic restriction identifies
$\Pic(U)[3^\infty]$ with $\Pic(Y^\circ)[3^\infty]$, and
\begin{equation}\tag{P.1}\label{P:1}
 3\Pic(U)[3^\infty]=\Pic(U)[3^\infty].
\end{equation}
In particular,
\begin{equation}\tag{P.2}\label{P:2}
 \im i\ \cap\
 \im\big(\Pic(U)[3^\infty]\longrightarrow\Pic(U)/3
                  \hookrightarrow H^1(U,\sL_1)\big)=0 .
\end{equation}
The map $i$ is injective.
\end{mainthm}

\paragraph{The fixed-point tower.}
For a smooth affine $\FF_3$-algebra $B$ put
\[
 T(B)=\ker\left(\pi_0\holim_F\THH(B)^{C_{3^{j-1}}}
                    \longrightarrow\varprojlim_F W_jB\right),
 \qquad T_m(B)=T(B)/3^mT(B).
\]
The tower starts at $j=1$, with genuine fixed points and inclusions $F$.
Write $\cK_m(p)$ for the kernel on $T_m$ induced by the original cover
over $\FF_3$, and $\cK_\infty(p)$ for the direct limit under
multiplication by three.
\begin{cor}\label{cor:all}
With the same hypotheses one has
\begin{equation}\tag{P.3}\label{P:3}
 E_m=\cK_m(p)=0\quad(m\ge1),\qquad \cK_\infty(p)=0 .
\end{equation}
\end{cor}

The conclusion strengthens the bounds in \cite[Theorem~D]{Hao}
under precisely its degree-nine assumptions. It allows nonzero
divisible Picard torsion. We leave open the existence of covers
satisfying all the hypotheses.

\paragraph{Proof strategy.}
Section~\ref{sec:marked} treats the Galois translation of a marked
three-torsion class. Section~\ref{sec:firstlayer} proves first-level
injectivity for arbitrary inputs. These arguments also supply local
equations and a criterion for a constant quotient. In
Section~\ref{sec:independent} the curvature of the connection on actual
torsion vanishes. We use a cubic trace tensor to recover a horizontal
line, and compare two eliminations at the ramified ends.
Sections~\ref{sec:oneextra} and~\ref{sec:descent} then realize all
remaining classes on one constant quotient after a prime-to-three
extension. Section~\ref{sec:norm} takes norms before using the relations
on vertical divisors and deduces the assertion about the tower.
The letters M, F and P in equation numbers distinguish the marked,
first-level and Picard arguments. Letters used for functions and local
coordinates are local to each argument.

\section{The two ends and the Jacobian}\label{sec:setting}
For a divisor $B$ we use $\mathcal L(B)=H^0(Y,\cO_Y(B))$, with
the indicated curve and field of definition understood. We use
absolute differentials over $k$ and relative differentials over $K$.
Derivations of the base extend uniquely through separable extensions.
When working over geometric constants we use only relative derivations
unless an extension has been specified.

The normal closure has local different exponent
$(18-1)+(9-1)+6(3-1)=37$ at each end, by the lower groups.
The map from the closure to $Y$ has local degree two there, since
inertia acts transitively on nine letters. The tower formula gives
$37=1+2\cdot18$. Thus Riemann--Hurwitz gives $2g_Y-2=-18+36=18$
and the different formula yields
\[
 g_Y=10,\qquad \ellr=d_{\Rrel}\log v_0,\qquad
 \divi(\ellr)=9P+9Q .
\]
For $b=P,Q$ put $V_P=1/v_0$, $V_Q=v_0$. In any rational parameter
$w_b$, \cite[Lemma~6.1]{Hao} gives
\[
 V_b=A_bw_b^{-9}+B_bw_b^{-6}+C_bw_b^{-3}+O(1),\qquad
 B_b\ne0,\qquad B_b/A_b,\ C_b/A_b\in K^3 .
\]
In particular $t$ is separating, so $1,t,t^2$ is a basis of $K/K^3$.
The action of $G$ is sharply triply transitive, hence primitive.
A function on $Y$ outside $K(v_0)$ generates the degree-nine field,
also after extending constants if it remains outside the base field.

Put $J=\Pic^0_{Y/K}$, $D_0=[P-Q]$ and $D_1=3D_0$. The class $D_0$
has order nine. Otherwise $3(P-Q)$ would be principal, making
$v_0$ a cube times a constant, contrary to separability. The rational
point $P$ identifies $J(K)$ with the group of degree-zero line bundle
classes, and deleting the two ends gives $\Pic(Y^\circ)=J(K)/\langle
D_0\rangle$. Evaluating $v_0$ on divisors, with residue norms and
the leading coefficients at the ends, induces a homomorphism
$J(K)\to K^\times/K^{\times9}$. Indeed tame-symbol reciprocity
\cite{SerreAG} expresses evaluation on a principal divisor as a
product of ninth powers and signs, themselves ninth powers.
The value on $D_0$ is $t^{-1}$. Thus $3T=jD_0$ forces $3\mid j$,
and subtracting $(j/3)D_0$ from $T$ gives
\begin{equation}\tag{P.4}\label{P:4}
 \Pic(Y^\circ)[3]=(J(K)/\langle D_0\rangle)[3]
                 \simeq J[3](K)/\FF_3D_1 .
\end{equation}
The same argument works over every separable extension, since
$t$ cannot acquire a cube root there.

For a three-torsion divisor class represented by $A$ with
$3A=\divi H$, the relative logarithm $d_{\Rrel}\log H$ is regular
and independent of the choices. Its kernel is zero, as is seen by
passing to geometric constants, where a function with zero derivative
is a cube. It sends $D_1$ to $\ellr$. By \cite[Lemmas~6.2 and~6.3]{Hao}
the coefficients of these forms modulo $\FF_3\ellr$ have dimension at
most two over $\FF_3$. In particular
\[
 1\le d_K:=\dim_{\FF_3}J[3](K)\le3 .
\]
All torsion groups in this argument consist of field-valued points.

\section{Exclusion of marked classes}\label{sec:marked}

Write \(D_0=[P-Q]\), \(D_1=3D_0\), and \(\pi:J\to J'=J/\langle D_0\rangle\).
For \(z'\in J'[3](K)\) the differences of a separable lift under
\(G_K=\Gal(\ks/K)\) belong to \(\langle D_1\rangle\).
We use the character \(\chi\) for which the difference at \(\sigma\)
is \(-\chi(\sigma)D_1\). Denote the image of this map by \(\mathcal Z_1\).
The order restriction on the rational point \(z'\) is part of this definition.

\begin{theorem}\label{M:marked}
Under the degree-nine hypotheses of this paper, \(\mathcal Z_1=0\).
In particular, for
\[
 b\in\bigoplus_{\substack{j>0\\3\nmid j}} k u^j,\qquad
 [b\,\dlog v_0]\in E_1
\]
one has \(b=0\). The same assertion holds on the generic base.
\end{theorem}

We prove the theorem in this section. A nonzero translation supplies
one logarithmic differential. We first compare its two coefficients
in the complete linear system of \(9P\). A determinant calculation
and the trace form reduce the comparison to two proportional
nonzero directions. In this case one function generates the given
degree-nine field. Its characteristic polynomial satisfies a quintic
identity, and the two ramification jumps constrain five coefficients
of its expansion at each end. We shall use both the arithmetic action
on these coefficients and the geometric group on the nine roots.

\subsection{A lift and its logarithm}

Suppose that \(\chi\ne0\) occurs, and let \(L/K\) be its cyclic cubic
splitting field. By \cite[Theorem~B and \S\S4.1--4.2]{Hao}, \(\chi\)
is unramified at finite places of the \(u\)-line. Thus we can take
\(L=K(z)\), with \(z-z^3=b\) in the displayed polynomial form and
\(\sigma z-z=\chi(\sigma)\). Only the nontriviality of the
Artin--Schreier class will enter the determinant argument.

The separable lifting formula \cite[(6.6)]{Hao} gives
\[
 T\in J[3](L),\qquad \sigma T-T=-\chi(\sigma)D_1 .
\]
Indeed the kernel of \(\pi\) is constant étale. For a lift \(T'\)
with \(3T'=jD_0\), the tame-symbol pairing with \(v_0\) makes
\((A_PA_Q)^{-j}\) a cube modulo ninth powers. A separable extension
cannot supply a cube root of \(A_PA_Q\), so \(3\mid j\) and we can
subtract \((j/3)D_0\). The difference formula then gives the stated
field of definition. Using the rational point \(P\), choose a divisor
\(A_T\) and a function \(H_T\) over \(L\) with
\[
 [A_T]=T,\qquad \divi H_T=3A_T,\qquad
 \frac{\sigma H_T}{H_T}\in
 v_0^{-\chi(\sigma)}L^\times L(Y)^{\times3}.
\]
The last assertion follows by taking divisors. The integer chosen
to represent \(\chi(\sigma)\) makes no difference.

Use \(v=A_Pv_0\), \(s=1/v\), and the separating variable \(t=A_PA_Q\).
Define
\[
 D=v\partial_v|_t,\qquad \delta=t\partial_t|_v,\qquad
 P_*=\delta+D,\qquad Q_*=s\delta .
\]
All extensions of the two derivations here are separable.
They commute and \(D^3=D,\ \delta^3=\delta\).
The different exponent at each end is \(18\), and
\(\divi(\dlog_{\Rrel}v)=9P+9Q\) by \cite[(6.1)]{Hao}.
For a parameter \(w_b\) at an end \(b\), \(Dw_b\) has order \(-9\).
The coefficient of \(\dlog t\) in \(\dlog v\) at fixed \(w_b\)
is \(0\) at \(P\) and \(1\) at \(Q\), each modulo \(w_b^9\).
This follows from the cube ratios in \cite[Lemma~6.1]{Hao}
since the leading coefficients of \(1/v,v\) are now \(1,t\).
Consequently \(\delta\) is regular at \(P\), \(P_*\) is regular
at \(Q\), and each takes a parameter at the opposite end to a
function of pole order at most nine. The same bounds as for \(P_*\)
hold for \(Q_*\). On the open curve the derivations are regular by
étaleness.

Write \(\mathcal L(B)\) for the Riemann--Roch space of a divisor \(B\),
with the indicated extension of constants when needed. Put
\[
 \dlog H_T=x\,\dlog v+y\,\dlog t,\qquad f=x+y,\qquad g=y/v .
\]
This absolute differential is regular. Locally the factor of \(H_T\)
contributed by the divisor is a cube and has zero logarithmic
differential. Evaluation on \(P_*,Q_*\) gives
\(f,g\in\mathcal L(9P)_L\). Closedness and logarithmic differentiation
give
\begin{equation}\tag{M.1}\label{M:1}
 \begin{gathered}
 x=f-vg,\qquad Q_*f=P_*g+g,\qquad D^2x=x-x^3,\\
 P_*^2 f=f-f^3,\qquad Q_*^2 g=s^2g-g^3 .
 \end{gathered}
\end{equation}
Indeed, for a derivation \(R\) and \(a=RH_T/H_T\) one has
\(R^2a+a^3=R^3H_T/H_T\). Here \(P_*^3=P_*\) and \(Q_*^3=s^2 Q_*\).
The relative coefficient satisfies \(\sigma x-x=-\chi(\sigma)\).
Choose \(r=-z\), or any translate by \(K\), and put
\[
 x_0=x-r\in K(Y),\qquad c=r-r^3\in K\setminus(1-F)K ,
\]
where \(F\) denotes cubing. We shall work over \(K(v)\) whenever
we use this last condition.

\subsection{The determinant and the two integral lattices}

Let \(F_0=K(v)\). On the nine-dimensional \(F_0\)-space \(K(Y)\)
use the connection
\begin{equation}\tag{M.2}\label{M:2}
 \nabla=D-\varepsilon x_0,\qquad
 \nabla^3-\nabla=-\varepsilon c,\qquad \varepsilon=\pm1 .
\end{equation}
The scalar terms act by multiplication. The formula follows from
\((D+a)^3=D^3+D^2(a)+a^3\) and \eqref{M:1}.

\begin{lemma}\label{M:det}
Every \(\nabla\)-stable \(F_0\)-subspace has dimension divisible by
three. For \(e\ne0\), the vectors \(e,\nabla e,\nabla^2e\) form a
basis of a stable three-dimensional space.
\end{lemma}

\begin{proof}
On the determinant line of a stable space of dimension \(d\) the
induced derivation is \(D+\lambda\) in a basis. The mixed terms in
the third derivative of a wedge vanish in characteristic three.
Thus
\[
 D^2\lambda+\lambda^3-\lambda=-d\varepsilon c .
\]
Taking the constant Laurent coefficient at \(v=0\) gives
\(\lambda_0^3-\lambda_0=-d\varepsilon c\), with \(\lambda_0\in K\).
This forces \(3\mid d\). The span of the three indicated vectors is
stable by \eqref{M:2}.
\end{proof}

We record separately the geometric facts and the obstruction to
stability that also apply when the scalar in \eqref{M:2} is zero.
Set \(h=h^0(9P)\) and let \(\mathcal M\) be the \(F_0\)-span of
\(\mathcal L(8P)\). The pole orders of a basis of the latter space
can be taken distinct in \([0,8]\). They remain distinct modulo
nine, so \(\dim_{F_0}\mathcal M=h-1\).
For \(h=4\) write the basis as \(1,f_1,f_2\) and put
\[
 m_i=v^2\Tr(f_1^{4-i} f_2^i),\qquad H_4=(m_{i+j})_{0\le i,j\le2},
 \qquad C_4=\begin{pmatrix}m_0&m_1\\m_3&m_4\end{pmatrix}.
\]
The trace is taken in the degree-nine field. An integral lattice at
an end means the elements of \(\mathcal M\) regular there, over the
local ring of the corresponding point of the base.

\begin{lemma}\label{M:geometry}
One has \(2\le h\le4\). If \(h=4\), the entries \(m_i\) are constant
in \(v\), \(\rank H_4\ge2\), and \(\det C_4=0\) implies
\(\det H_4=0\). The two lattices have bases
\((1,vf_1,vf_2)\) at \(P\) and \((1,f_1,f_2)\) at \(Q\).
After constant basis changes their orders are \(0,1,2\) at both ends,
except on a parabolic cone. In that case the orders are \(0,1,5\)
at the vertex end and \(0,j,2j\), \(j\in\{1,2,4\}\), at the other.
The assertions hold after extension of constants.
\end{lemma}

\begin{proof}
We detail the geometric input from \cite[\S\S7--9]{Hao}, since we
shall use it with a single differential. The bound on \(h\) is
\cite[(7.1)]{Hao}. It uses quadratic evaluation on the nine sheets
and triple transitivity. For \(h=4\) the system
\([1:s:f_1:f_2]\) maps \(Y\) birationally to a nondegenerate curve
of degree nine in \(\PP^3\), by primitivity of the geometric action.
For a function regular on the open curve with pole bounds \(i,j\)
at \(P,Q\), the inverse different bounds the two orders of its trace
below by
\[
 \left\lfloor(18-i)/9\right\rfloor,\qquad
 \left\lfloor(18-j)/9\right\rfloor .
\]
In particular products of at most three basis functions have trace
zero, and the fourth traces have the asserted shape. Adding base
linear forms in \(1,s\) to the \(f_i\) leaves the fourth traces
unchanged. Invertible constant changes of the two directions preserve
the ranks in the statement by the induced actions on quadratics
and on cubes.

The argument of \cite[\S7.3, (7.8)]{Hao} identifies a singular
\(H_4\) with the existence of a unique quadric. More precisely, it
factors \(H_4=T_q^{\trans}B_*T_q\) with \(B_*\) nonsingular and
\(T_q\) square. The relations come from \(\ker T_q\). When \(H_4\)
is invertible the model is a smooth intersection of two cubics.
The coprime highest binary cubics and the fibre Jacobian give
\(\det C_4\ne0\) by \cite[\S\S8.1--8.3, (8.3)]{Hao}.
These arguments precede the use of a differential pencil on this
model. In the quadric case the ruling and trace calculations of
\cite[\S\S9.1--9.2]{Hao} exclude a smooth quadric.
On a hyperbolic cone the fibre through the vertex has four simple
zeros and four simple poles of the ruling function, and one vertex.
The two sections in \cite[(9.6)]{Hao} have disjoint nonzero supports
of size four there. Their first three power sums vanish, so each
fourth power sum is \(-4\) times a nonzero product. Thus \(C_4\)
is invertible. Rank one for \(H_4\) would give \(m_0m_4=m_2^2=m_1m_3\), which is impossible.
On a parabolic cone exchange ends if necessary. By
\cite[\S9.4, (9.5)]{Hao} the directions can be taken as
\(z_*,z_*^2\) with pole divisor of \(z_*\) equal to \(4P\),
\(m_0=m_1=m_2=0\), \(m_3\ne0\). This gives rank two.
Only the projective model and its projection enter these calculations.

At \(P\) multiplying the two functions by \(v\) gives distinct
orders in \(1,\ldots,8\). At \(Q\), restriction of \(\mathcal L(9P)\)
to \(9Q\) has kernel \(\langle s\rangle\), so we can again obtain
distinct orders in \([0,8]\). In either case coefficients from the
base have orders divisible by nine. This proves that the displayed
bases generate the full lattices. If \(C_4\) is invertible, any
nonzero direction in \(\mathcal L(8P)/\langle1\rangle\) has pole
order at least seven. Otherwise its cube times either basis function
would have pole order at most \(26\) and trace zero.
Exchanging ends uses \(v(f_i-f_i(Q))\), with the same fourth traces
after changing the base scale. Thus the orders are \(0,1,2\) at both
ends. On the parabolic cone \(4P\) gives orders \(0,1,5\) at \(P\).
At \(Q\) use \(z_*-z_*(Q)\) and its square.
The contact lemma \cite[Lemma~9.1 and \S9.4]{Hao} gives the three
possibilities for \(j\).
\end{proof}

\begin{lemma}\label{M:lattice}
Let \(h=4\), let \(a_0\) be regular off the ends with poles of order
at most nine there, and suppose that \(\nabla=D+a_0\) satisfies
\(\nabla^3-\nabla=c_0\) for a constant \(c_0\) in the field of
constants of the curve, possibly zero. Then \(\mathcal M\) is
not stable under \(\nabla\).
\end{lemma}

\begin{proof}
Suppose it were stable. At an end take the base parameter \(a=v\)
or \(s\), and a curve parameter \(w_b\). Since \(aDw_b\) is a unit
and \(aa_0\) is integral, \(a\nabla\) preserves the full lattice.
It takes an element of order \(j\) prime to three to one of order
\(j-1\). The vertex end of a parabolic cone forbids the transition
\(5\mapsto4\). Otherwise both order triples are \(0,1,2\) by
Lemma~\ref{M:geometry}. For an element \(e\) of order two the vectors
\[
 (a\nabla)^2e,\quad (a\nabla)e,\quad e
\]
give a lattice basis. Since \(Da=\pm a\),
\((a\nabla)^3=a^3(\nabla^3-\nabla)=a^3c_0\).
The connection matrix of \(\nabla\) in this basis has zero trace.
A change of lattice basis adds \(D\) of the determinant divided by
the determinant, whose constant Laurent coefficient is zero for a unit.

Use the basis \(1,f_1,f_2\) on the open curve. It is independent on
each geometric fibre \(s=s_0\ne0,\infty\), since dividing a vanishing
combination by \(s-s_0\) would give a global regular function,
contradicting independence of \(1,s,f_1,f_2\).
Thus any element of \(\mathcal M\) regular on the open curve has
regular base coefficients there. Clearing the largest pole in the
coefficients would otherwise give a dependence on that fibre.
The connection trace \(\lambda_0\) in this basis has no open poles.
The determinant calculation in dimension three gives
\(D^2\lambda_0+\lambda_0^3-\lambda_0=0\).
Since \(D\) preserves Laurent pole bounds on the base, the cube
excludes poles at the ends as well. Hence \(\lambda_0\) is constant.
The lattice at \(Q\) gives \(\lambda_0=0\), whereas the determinant
factor \(v^2\) at \(P\) gives \(\lambda_0+2=0\), a contradiction.
\end{proof}

For the two signs in \eqref{M:2} we now have, when \(h=4\),
\begin{equation}\tag{M.3}\label{M:3}
 \rank_{F_0}\bigl(\mathcal M\xrightarrow{\nabla} K(Y)/\mathcal M\bigr)=2 .
\end{equation}
Indeed \(x_0\in\mathcal M\) by \eqref{M:1} after extending to \(L(v)\),
and hence by linear descent. The map is linear modulo \(\mathcal M\)
and kills \(1\). If its kernel \(N\) had dimension at least two,
the induced linear map \(N\to\mathcal M/N\) would have a nonzero
kernel element \(e\). Then \(e,\nabla e,\nabla^2 e\) would lie in
\(\mathcal M\), making it stable by Lemma~\ref{M:det}. This contradicts
Lemma~\ref{M:lattice}. The rank in \eqref{M:3} is unchanged by scalar
extension and by replacing \(x_0\) with \(x\) after that extension.

\subsection{Two independent directions}

Call the classes of \(f,g\) in \(\mathcal L(9P)/\langle1,s\rangle\)
the two directions. We allow errors from the base in the next lemma,
for use with more general differentials.

\begin{lemma}\label{M:trace}
Over a finite separable extension of \(K\), suppose that
\(f,g\in\mathcal L(9P)\) have independent directions and that
\[
 Q_*f-P_*g-g,\qquad P_*^2f-f+f^3,\qquad Q_*^2g-s^2g+g^3
\]
belong to the base function field. Then \(h=4\), and
\[
 \mathcal B=\mathcal L(18P)/\langle1,s,s^2,f,g,sf,sg\rangle,\qquad
 (a,b)=v^2\Tr(ab)
\]
is a three-dimensional nondegenerate space over the constants.
Write \(M\) for its pairing matrix, \(J_*\) for the \(3\times3\)
reversal matrix, and form the triples of columns in \(\mathcal B\)
\[
 Q=(f^2,fg,g^2),\qquad V=(P_*f,P_*g,Q_*g).
\]
With \(H_4\) formed using \(f,g\), all three matrices
\begin{equation}\tag{M.4}\label{M:4}
 Q^{\trans}M Q=H_4,\qquad V^{\trans}M Q=T_4,\qquad
 V^{\trans}M V=H_4+dJ_*
\end{equation}
are Hankel, meaning constant along each anti-diagonal. In fact
\(d=0\), and for some \(\varepsilon=\pm1\) the columns of
\(V-\varepsilon Q\) span a space of dimension at most one.
\end{lemma}

\begin{proof}
Lemma~\ref{M:geometry} gives \(h=4\).
As in \cite[\S7.3]{Hao}, first choose \(f_i\) with distinct pole orders
\(a_1,a_2\le8\) and use them in the quotient. Its denominator has
seven distinct orders, whereas \(h^0(18P)=10\).
The three orders completing the basis lie in \(10,\ldots,17\)
and avoid \(9+a_i\). Together with \(0,a_1,a_2\) they are distinct
modulo nine. All products of an element of \(\mathcal L(18P)\)
with \(1,f_1,f_2\) have trace zero by the bound \((26,0)\).
Thus extension to the base function field identifies this quotient
with \(\mathcal M^\perp/\mathcal M\) for the nondegenerate trace form.
The bound \((36,0)\) gives constancy of the indicated pairing.
Replacing \(f_i\) by \(f,g\) preserves the denominator.

Both derivations are regular at \(Q\). At \(P\) the parameter
derivative kills the term of order \(-9\), so the derivative columns
are in \(\mathcal L(18P)\). We can use \(Q_*f\) as middle column,
since the base error lies in \(\mathcal L(18P)\) and hence in
\(\langle1,s,s^2\rangle\). Differentiating vanishing traces of
triple products gives a symmetric tensor for each derivation.
For repeated factors this uses \(2a+b=0\Rightarrow a=b\).
The common middle column makes \(T_4\) Hankel.
Differentiating \(\Tr((P_*f)h')=0\), \(h'=f,g\), by \(P_*\)
gives the first two entries \(m_0,m_1\) of the last Gram matrix,
since the base error disappears on taking trace. Applying \(Q_*\)
to the two analogous identities for \(Q_*g\) gives \(m_3,m_4\).
Subtracting the derivatives of \(\Tr((Q_*g)f)\) and
\(\Tr((P_*g)f)\) in opposite orders and using
\([P_*,Q_*]=-Q_*\) gives
\[
 \Tr((P_*f)(Q_*g))=\Tr((Q_*f)(P_*g)).
\]
This leaves a single scalar \(d\) as in \eqref{M:4}.

Put \(U_\pm=V\pm Q\). Symmetry gives
\(U_+^{\trans}M U_-=dJ_*\). If \(d\ne0\), both triples are bases.
Put \(S_0=J_*U_+^{\trans}M U_+\). Expressing \(U_-\) in the
\(U_+\) basis gives
\[
 J_*U_-^{\trans}M U_-=d^2S_0^{-1},\qquad
 J_*H_4=(S_0-dI)^2 S_0^{-1},
\]
where the second equality uses \(4=1\).
The Hankel property gives
\(\operatorname{tr}S_0=\operatorname{tr}S_0^{-1}=0\).
Thus \(S_0\) has characteristic polynomial \(X^3-\det S_0\),
and \(J_*H_4\) also has a single geometric eigenvalue. Consequently
\[
 0=\operatorname{tr}((J_*H_4)^2)=m_1m_3-m_0m_4=-\det C_4 .
\]
By Lemma~\ref{M:geometry} the matrix \(H_4\) is singular.
The sole eigenvalue of \(S_0\) must be \(d\), whence
\((S_0-dI)^2\) has rank at most one. This contradicts
\(\rank H_4\ge2\). Thus \(d=0\). The column spaces of \(U_+\)
and \(U_-\) are orthogonal in a nondegenerate space of dimension
three, which proves the rank assertion.
\end{proof}

For \eqref{M:1}, if the directions are independent, take the sign of
Lemma~\ref{M:trace}. Since \(D=P_*-vQ_*\), modulo \(\mathcal M\)
over \(L(v)\) one has
\[
 \begin{aligned}
 (D-\varepsilon x)f&\equiv(V-\varepsilon Q)_0-v(V-\varepsilon Q)_1,\\
 (D-\varepsilon x)g&\equiv(V-\varepsilon Q)_1-v(V-\varepsilon Q)_2 .
 \end{aligned}
\]
Here columns start at zero. The image of \(1\) vanishes, so the
rank is at most one, contradicting \eqref{M:3}.

\subsection{A single nonzero direction}

\begin{lemma}\label{M:single}
Suppose that \(x\in\mathcal L(9P)\) over a separable extension of
constants is outside the base function field, \(Dx,D^2x\) are
regular at \(Q\), and \(D^2x=x-x^3+c'\) for a constant \(c'\).
Then \(h=3\), \(\ord_Q(x-x(Q))=3\), and
\[
 Dx=A x^2+B x+C_0,\qquad A=\pm1,\quad
 B\in\langle1,s\rangle,\quad C_0\in\langle1,s,s^2\rangle
\]
with the spans taken over the constants.
\end{lemma}

\begin{proof}
Since \(Dw_b\) has order \(-9\), regularity of the two derivatives
implies that \(x,Dx\) modulo \(w_b^9\) use only \(1,w_b^3,w_b^6\).
If \(x-x(Q)\) vanished to order at least nine, division by \(s\)
would give a global regular function. Thus the contact order is
three or six. Neither occurs for \(h=4\) by Lemma~\ref{M:geometry}.
For contact six, \(v(x-x(Q))\) and its square have only poles of
orders three and six at \(Q\), so together with \(1,v\) they would
give \(h^0(9Q)=h\ge4\). Hence \(h=3\) and the contact is three.

The three jets of \(1,x,x^2\) now span the space of coefficients
of \(1,w_b^3,w_b^6\). Take a quadratic \(p\) for which \(Dx-p(x)\)
vanishes to order at least nine. Its only possible pole has order
at most eighteen at \(P\). Therefore
\(v(Dx-p(x))\in\mathcal L(9P)=\langle1,s,x\rangle\), giving the
displayed shape. By primitivity, \(x\) has degree nine over the base.
In \(D^2x\) comparison of cubic coefficients gives \(2A^2=-1\).
\end{proof}

If both directions in \eqref{M:1} vanish, \(x\) is a base Laurent
polynomial in \(1,v,s\), and its equation forces \(x\in\FF_3\),
contrary to the Galois difference. If just one vanishes, exchange
ends by \(v'=t/v\) when needed. This gives \(x'=-x,\ y'=x+y\)
and interchanges the directions up to scalars. We may assume
\(g\in\langle1,s\rangle_L\). The possible term in \(v\) in \(x\)
must vanish. Its cube would have a pole of order \(27\) at \(Q\),
where \(D^2\) gives pole order at most \(19\) on regular functions
and at most nine on the Laurent term. Thus \(y\) is constant,
\(\delta x=0\), \(x\in\mathcal L(9P)_L\), and \(Dx=P_*x\) is regular
at \(Q\). Lemma~\ref{M:single} applies. The equation for \(Dx\)
implies that \(D-Ax_0\) preserves
\(\langle1,x_0\rangle_{F_0}\), since membership can be checked
after extension to \(L(v)\). This violates Lemma~\ref{M:det}.

\subsection{Proportional directions and the residual scalar}

The two directions must be proportional and nonzero.
Their ratio belongs to \(K\) since the difference of the logarithms
under \(\Gal(L/K)\) is a form from the base. Write
\(g_{\rm old}=-\lambda f_{\rm old}+A+Bs\), \(\lambda\in K^\times\).
Replacing \(f_{\rm old}\) by \(f=f_{\rm old}-A/\lambda\) gives
\begin{equation}\tag{M.5}\label{M:5}
 x=(1+w)f+r,\qquad y=-wf+d_0,\qquad
 w=\lambda v,\quad r=A/\lambda-B,\quad d_0=B .
\end{equation}
Closedness becomes
\begin{equation}\tag{M.6}\label{M:6}
 (1+w)\delta f+wDf+(1+\delta\lambda/\lambda)wf=-\delta r .
\end{equation}
On the entire étale fibre \(w=-1\), \(x\) takes the common value
\(r\). Thus \(\sigma r-r=-\chi(\sigma)\) and \(f\) is defined over \(K\).

Set \(a=\delta\lambda/\lambda\) and
\(\Theta=\delta+\frac{w}{1+w}D\). By \eqref{M:6} the plane
\(\langle1,f\rangle_{F_0}\) is stable under \(\Theta\).
The derivation \(\Theta^3-\Theta\) kills \(K\) and hence is a base
multiple of \(D\), by separability. If nonzero, it makes the plane
\(D\)-stable. Then \eqref{M:1} puts \(x^3\) in the span of \(1,x\)
over \(L(v)\), contrary to degree nine. Write \(l=1+w\). We have
\[
 \Theta l=(a+1)l-(a+2)+l^{-1},\qquad
 \Theta^2l=-l^{-3}+(a+2)l^{-2}+O(l^{-1}).
\]
The cube term has zero derivative. The coefficient of \(l^{-4}\)
in \(\Theta^3 l=\Theta l\) gives \(a+2=0\), so \(a=1\).
On the fibre \(w=-1\), \eqref{M:6} and \eqref{M:1} give
\(Df-f=\delta r\) and \(D^2x=Df-f=r-r^3\), respectively. Thus
\begin{equation}\tag{M.7}\label{M:7}
 b_*=\delta r=r-r^3\ne0,\qquad \delta b_*=b_*,
 \qquad b_*/t,\ \lambda/t\in K^{\times3}.
\end{equation}
Here \(r+z\in K\), so \(b_*\) represents the class of \(-b\).
In the remaining argument we only need that \(b_*\ne0\).

Multiply \(v\) by the cube \(\lambda/b_*\) and replace \(\lambda\)
by \(b_*\). This preserves \(w,D,\delta\). Define
\(g_1=f+\lambda\) and \(F_1=(Df-f-\lambda)/(1+w)\).
The numerator vanishes on the entire reduced fibre \(w=-1\).
At \(P\) it has pole order at most eighteen, and at \(Q\) division
by \(1+w\) cancels any pole. Thus \(F_1\in\mathcal L(18P)\).
The equations become
\begin{equation}\tag{M.8}\label{M:8}
 \begin{aligned}
 Dg_1&=g_1+(1+w)F_1, & DF_1&=-F_1-(1+w)f^3,\\
 \delta g_1&=-wF_1, & \delta F_1&=wf^3 .
 \end{aligned}
\end{equation}
Indeed \(D^2x=(1+w)f+\lambda+(1+w)^2(F_1+DF_1)\), and
\eqref{M:6} gives the third equation. Commuting the derivatives
of \(g_1\) gives the fourth.

Let \(\tau\) act by cubing \(k\), fixing \(u,v_0\), and extend it
to the separable closure of \(K\). The two ends are individually
fixed, so the initial parameters and leading coefficients can be
chosen over \(\FF_3(u)\). Now \(T,D_1\) are independent and
\(\dim_{\FF_3}J[3](\ks)=2\) by \cite[\S6.3]{Hao}.
For clarity, if the dimension were larger, one could complete
\(D_1,T\) to an independent triple. The common involution of
\cite[Lemmas~6.2--6.3]{Hao} would fix \(\pi T\) and negate \(D_1\).
As it is defined over \(K\), this would negate the character of
the same point, which is impossible. Thus
\(\tau T=\epsilon T+jD_1\), where \(\epsilon=\pm1,\ j\in\FF_3\).
In particular \(\tau\) preserves \(L\), and relative logarithms give
\(\tau x=\epsilon x+j\). The absolute logarithms differ, after
removing the multiple of \(\dlog v_0\), by a constant differential.
Thus the original direction ratio is fixed, as is \(w\).
The common value gives \(\tau r=\epsilon r+j\).
It follows that after the cube rescaling \(\tau\) multiplies
\(\lambda,v,f\) by the same \(\epsilon\).

\begin{proposition}\label{M:homogeneous}
On the given degree-nine cover, let \(v\) be a constant multiple
of \(v_0\), with the ends possibly exchanged using \(t/v\).
Use \(D,\delta\) relative to \(v,t\) as above.
Take \(\lambda/t\in K^{\times3}\), \(w=\lambda v\), and suppose
that \(\tau\) acts on \(v,\lambda,f\) by the same sign.
There is no \(f\in\mathcal L(9P)\) defined over \(K\) outside \(K(v)\)
satisfying \eqref{M:8} with \(g_1=f+\lambda\) and
\(F_1\in\mathcal L(18P)\). This assertion requires no condition on
the class of \(\lambda\) modulo \((1-F)K\).
\end{proposition}

We prove the proposition through the specialization of the nine roots
below. We keep the given projection throughout, including its étale
fibres, the two jumps and the geometric monodromy group.

\subsection{A homogeneous derivation and the degree-nine polynomial}

Define
\begin{equation}\tag{M.9}\label{M:9}
 \begin{gathered}
 Z=\frac{v}{1-w},\qquad S=Z+\lambda Z^2,\qquad W=(1-\lambda Z)^3,\\
 X=Zg_1,\qquad Y_1=Z^2 F_1,\qquad q=-\lambda^3 .
 \end{gathered}
\end{equation}
Here and below \(X\) denotes a function. We have
\(DZ=S=v/(1-w)^2\), \((1-\lambda Z)^2=1+\lambda S\), and
\(W^2=1-qS^3\). By \eqref{M:8} and \(\Theta Z=-wZ/(1+w)\),
\(S,W,X,Y_1\) are horizontal, meaning killed by \(\Theta\).
Only the nine points over \(Z=\infty\) can be poles of \(X,Y_1\),
of orders at most one and two respectively. The function \(X\)
generates \(K(Y)\) over \(K(Z)\) by primitivity.

Introduce a homogenizing variable \(L_0\). Assign weights one to
\(Z,X\), two to \(S,Y_1\), and three to \(W\). Homogenization of
a function \(A\) to weight \(n\) means \(A L_0^n\), and we retain
the same letters for the homogenized elements. Put
\[
 \mathcal D_0=\frac{S}{1-\lambda Z}D,\qquad
 \mathcal D(A L_0^n)=(\mathcal D_0 A+nSA)L_0^{n+1}
\]
using affine functions on the right. Since
\(S/(1-\lambda Z)=Z/(1+w)\), substitution in \eqref{M:8} gives
\begin{equation}\tag{M.10}\label{M:10}
 \mathcal D L_0=S,\quad \mathcal D S=\mathcal D W=0,\quad
 \mathcal D X=Y_1,\quad \mathcal D Y_1=L_0^3-W-X^3 .
\end{equation}
For instance the affine part of the last derivative is
\(-Z^3 f^3=-X^3+\lambda^3 Z^3\). These are function field identities.

Write
\[
 R=X^3,\quad H=L_0^3,\quad T=S^3=(H^2-W^2)/q,\quad
 U=SL_0,\quad V=SX .
\]
Thus \(U^3=TH,\ V^3=TR\). The monic characteristic polynomial
of \(X\), also its minimal polynomial, has the form
\begin{equation}\tag{M.11}\label{M:11}
 \mathcal P=A+BU+CU^2+(D'+EU+FU^2)V+(G+IU)V^2 ,
\end{equation}
where the letters in this polynomial denote coefficients local to
the calculation. More precisely
\[
 \begin{aligned}
 A&=R^3+jTR+v_3(H,W),& B&=aR^2+t_1R+m_2,\\
 C&=dR+l_1,& D'&=iT,\\
 E&=cR+y_1,&G&=bR+g_1' .
 \end{aligned}
\]
The forms \(t_1,l_1,y_1,g_1'\) are linear in \(H,W\), \(m_2\)
is quadratic and \(v_3\) cubic. All scalar coefficients, including
\(F,I\), belong to \(K^3\).

Indeed the \(j\)-th elementary symmetric function is a horizontal
polynomial in \(Z\) of degree at most \(j\), by the pole bounds
and separability. The horizontal subring of \(K[Z]\) is
\(K^3[S]+WK^3[S]\). To see this, split under
\(Z\mapsto-1/\lambda-Z\) as
\(A_0(S)+(1-\lambda Z)A_1(S)\). The two summands are separately
horizontal since \(\Theta S=0\) and
\((1-\lambda Z)^2=1+\lambda S\) makes the logarithmic derivative
of the odd factor belong to \(K(S)\). The first belongs to \(K^3[S]\).
Dividing the second by \(W\) gives \(A_1(S)/(1+\lambda S)\in K^3(S)\).
Its only possible finite pole would be simple at \(-1/\lambda\).
This point has purely inseparable degree three over \(K^3\),
so such a pole is impossible. The degrees in \(Z\) of the two parts
have opposite parity.

At the two ends \(S=0,\ W=\pm1\). For \(1\le j<9\) the
single point of multiplicity nine makes the coefficient vanish at
both ends. The traces of all integral powers of \(X\) vanish to
order at least two on the base there by the inverse different.
Newton's identities give this bound for each coefficient with
\(3\nmid j\). In the affine chart we therefore list \(S^pW^w\)
with \(w=0,1,\ 2p+3w\le j\), taking \(p\ge2\) for \(3\nmid j\)
and \(p\ge1\) for \(j=3,6\). The two values of \(W\) separate the
terms with equal \(p\). The resulting list is
\[
 \begin{array}{c|l}
 j&\text{allowed monomials}\\\hline
 1,2&\varnothing\\
 3&S\\
 4,5&S^2\\
 6&S,SW,S^2,S^3\\
 7&S^2,S^2W,S^3\\
 8&S^2,S^2W,S^3,S^4\\
 9&1,W,S,SW,S^2,S^2W,S^3,S^3W,S^4 .
 \end{array}
\]
Homogenizing gives exactly \eqref{M:11}.

\subsection{The quintic identity}\label{M:quintic}

Use partial derivatives with \(R,H,W\) fixed, and set
\(L_*=E^2-BI-CG-D'F\), \(J=\mathcal P_V,\ M=\mathcal P_U\).
We claim the following identity in \(K^3[R,H,W]\).
\begin{equation}\tag{M.12}\label{M:12}
 \begin{aligned}
 0={}&-L_* A-B^2 G+B D'E-C(D')^2\\
 &+TH(-B F^2-C^2 I+C E F)\\
 &+TR(-D' I^2+E G I-F G^2)\\
 &+(H-W-R)\bigl\{i^3T^2+E^3 H+F^3T H^2\\
 &\hspace{44mm}{}-(G^3+I^3T H)R\bigr\}.
 \end{aligned}
\end{equation}
Indeed, \(\partial=\mathcal D/S^2\) gives
\(\partial U=1,\ \partial V=Y_1/S,\ \partial^2 V=(H-W-R)/T\).
Since \(\mathcal P_X=SJ\ne0\) at the generic root, we obtain
\(\partial V=-M/J\). A second derivative gives
\[
 \mathcal P_{UU}J^2+\mathcal P_{UV}MJ+\mathcal P_{VV}M^2
       +(H-W-R)J^3/T=0 .
\]
For the first three terms use
\[
 \mathcal P_{UU}=-C-FV,\qquad \mathcal P_{UV}=E-FU-IV,\qquad
 \mathcal P_{VV}=-G-IU .
\]
On subtracting \(L_*\mathcal P\) from their sum the coefficients
of \(1,U^3,V^3\) are precisely the first line of \eqref{M:12}
and the two parentheses in the next two lines. All other coefficients
cancel by expansion. Cubing \(J=D'+EU+FU^2-(G+IU)V\) gives the last
brace after division by \(T\). Dehomogenize at \(H=1\). The element
\(X^3\) still has degree nine over \(K(Z)\) since the extension is
separable. The displayed relation has degree at most five in \(R\),
so every coefficient vanishes. As \(W\) is transcendental over \(K\),
homogeneity gives the asserted polynomial identity. The derivation
of \eqref{M:11}--\eqref{M:12} works unchanged if the term \(H-W\)
in \(\mathcal D Y_1\) is replaced throughout by a linear form in
\(H,W\) over \(K^3\), with horizontality and the same pole bounds.

\subsection{Two polar coefficients from the ramification jumps}

We work at either end, using the affine chart \(L_0=1\).
Write \(W_*=1,-1\) for \(Z=0,-1/\lambda\), respectively.
Let \(\alpha\) be the value of \(X\), and suppose first that
\(u_0=X-\alpha\) is a parameter. Put
\(\mu=\alpha^3,\ \eta=\mu-1+W_*\). Since \(W-W_*=O(S^3)\),
\eqref{M:11} takes the local form
\begin{equation}\tag{M.13}\label{M:13}
 \begin{aligned}
 0={}&u_0^9+S(A_0+B_0 u_0^3+a u_0^6)\\
    &+S^2(M_0+J_0u_0+G_0u_0^2+O(u_0^3))+O(S^3),
 \end{aligned}
\end{equation}
where
\[
 A_0=B(\mu,1,W_*),\quad B_0=B_R(\mu,1,W_*),\quad
 G_0=G(\mu,1,W_*),\quad J_0=E(\mu,1,W_*)-\alpha G_0 .
\]
All the displayed evaluations of \(B,B_R,G,E\) belong to \(K^3\).
The order-nine terms give \(A_0\ne0\). Since \(u_0\) generates
the completed local ring over the base, the different exponent
eighteen gives \(J_0\ne0\) by differentiating the monic polynomial.
Also \(1/S=s+\lambda+\lambda^2v\) has nonzero sixth-order polar
coefficient by \cite[Lemma~6.1]{Hao}, so \(B_0\ne0\).

\begin{lemma}\label{M:polar}
For a geometric completed extension with the prescribed dihedral
closure and lower jumps \(1,7\), let \(S\) be a base parameter and
\(u_0\) a parameter of the degree-nine field. Suppose
\[
 \frac1S=-A_0u_0^{-9}-B_0u_0^{-6}-a u_0^{-3}
 +c_0+\frac{J_0}{A_0}u_0+\frac{G_0}{A_0}u_0^2+O(u_0^3)
\]
with \(A_0B_0\ne0\), as in \eqref{M:13}. For \(x_*=B_0/A_0\),
\begin{equation}\tag{M.14}\label{M:14}
 J_0^3=A_0^6 x_*^{10},\qquad
 G_0^3=A_0^6 x_*^{11}+aA_0^5 x_*^9 .
\end{equation}
\end{lemma}

\begin{proof}
Work over \(\vk\). In the closure take \(\zeta^2=u_0\).
Over the tame quadratic base with parameter \(\sqrt S\) the cyclic
extension of degree nine has the same positive lower jumps.
The upper jumps are \(1,1+(7-1)/3=3\), so the first cubic quotient
has jump one. Take an Artin--Schreier--Witt parameter with reduced
first coordinate \(\gamma_0/\sqrt S\), and take the first root
\(y^3-y=\gamma_0/\sqrt S\). The second coordinate can be taken
as \(\rho/\sqrt S\). Here is a direct verification of the bound.
Reduce the second coordinate by ordinary Artin--Schreier differences,
removing the integral part by Hensel's lemma. A highest pole of order
\(m>3\) has \(3\nmid m\). In the first cubic field substitute
\(1/\sqrt S=(y^3-y)/\gamma_0\). Removing the top cube leaves a
nonzero term of degree \(3m-2>7\) in \(y\), prime to three, beyond
all lower terms and the carry of degree seven. This contradicts the
jump seven of the final cubic extension. The only possible extra
pole has order two. Reflection acts by inversion on the cyclic
group and by negation on \(\sqrt S\). The sum of the Witt class
and its reflected class is zero. The first coordinates cancel
with zero carry, so the sum of the second coordinates must be an
ordinary Artin--Schreier difference. A reduced term of order two
would persist in that sum. This proves the assertion.

Choose the first root anti-invariant under reflection, by adding
an element of \(\FF_3\). Put \(s_0=\zeta^9/\sqrt{-A_0 S}\),
choosing constant term one. Then
\[
 s_0^2\equiv 1+x_*\zeta^6+(a/A_0)\zeta^{12}
 - (c_0/A_0)\zeta^{18}-(J_0/A_0^2)\zeta^{20}
 -(G_0/A_0^2)\zeta^{22}\pmod{\zeta^{23}} .
\]
The negative part of \(y\) is \(\kappa\zeta^{-3}\), since the
right side of its equation has only orders \(-9,-3\) in the negative
part. Thus \(q_0=\zeta^3y\) is even in \(\zeta\) and satisfies
\(q_0^3-\zeta^6q_0=\kappa^3s_0\).
The coefficient of degree six gives \(\kappa^2=1/x_*\). Equating
degrees \(7\) through \(22\) then gives
\[
 \begin{aligned}
 q_0&=\kappa+l\zeta^6+m\zeta^{12}+d\zeta^{14}+e\zeta^{16}
       +O(\zeta^{17}),\\
 l&=-\kappa^{-1}+(a/A_0)\kappa^3,\qquad
 (d,e)=-\kappa^3(J_0,G_0)/A_0^2 .
 \end{aligned}
\]
Indeed the coefficients of \(s_0\) at \(6,12,20,22\) are
\(-x_*,x_*^2-a/A_0,J_0/A_0^2,G_0/A_0^2\).
At degree \(n>6\) subtract \(\kappa^3[\zeta^n]s_0\)
from \([\zeta^n]q_0^3\) to obtain \([\zeta^{n-6}]q_0\).
At \(n=9\) the coefficient of degree three in \(q_0\) is zero by
evenness.

The second root satisfies
\[
 y_1^3-y_1=-y^7+y^5+\rho/\sqrt S .
\]
The carry is \(-y^2(y^3-y)-y(y^3-y)^2\).
The coefficients of \(-q_0^7+\zeta^6 q_0^5\) in degrees
\(0,6,14,16\) are
\(-\kappa^7,-\kappa^6l+\kappa^5,-\kappa^6d,-\kappa^6e\).
In particular the term \(2\kappa^4d\) in the second summand occurs
at degree twenty. Since there is a solution in \(\vk((\zeta))\),
the reduced polar coefficients at orders seven and five vanish.
Combining orders \(21,7\) and \(15,5\), respectively, gives
\[
 -\kappa^6d-\kappa^{7/3}=0,\qquad
 -\kappa^6e+(-\kappa^6l+\kappa^5)^{1/3}=0 .
\]
The term \(\rho/\sqrt S\) contributes to neither. Cubing and using
\(\kappa^2=1/x_*\) proves \eqref{M:14}.
\end{proof}

\subsection{The length-nine local ring and the field of definition}

For this local calculation put \(A=A_0,\ x=x_*,\ k_0=J_0/A\),
\(y_0=G_0/A\).
At the current end the operator \(\mathcal D_0=S(1-\lambda Z)^{-1}D\)
preserves the local ring and \((u_0^9)\). Indeed the denominator is a
unit, \(S\) cancels the order-nine pole of \(Du_0\), and \(D\) kills
\(K\). This regularity is local to the ends. At \(Z=1/\lambda\)
the function \(\mathcal D_0 Z=S^2/(1-\lambda Z)\) has a pole.
In the present local ring
\[
 \mathcal D_0 S=S^2,\qquad \mathcal D_0 X=Y_1-SX,\qquad
 \mathcal D_0Y_1=1-W-X^3-2SY_1 .
\]
Modulo \(u_0^9\) the last two derivatives are \(Y_1,-\eta-u_0^3\).
The equation \(JY_1=-S\mathcal P_U\) from the first derivative of
\eqref{M:11}, after division by \(S\), gives
\[
 Y_1\equiv-\frac{A+B_0u_0^3+a u_0^6}
 {E(\mu+u_0^3,1,W_*)-(\alpha+u_0)G(\mu+u_0^3,1,W_*)}.
\]
The denominator has constant term \(J_0\ne0\). Differentiate once
more and put \(T_*=u_0^3\). Clearing the denominator gives
\[
 (1+xT_*+(a/A)T_*^2)^2(y_0+(b/A)T_*)
 \equiv-(\eta+T_*)(k_0^3-y_0^3T_*)\pmod{T_*^3}.
\]
The three coefficients give
\begin{equation}\tag{M.15}\label{M:15}
 \begin{aligned}
 y_0&=-\eta k_0^3,\qquad b/A=y_0x-k_0^3+\eta y_0^3,\\
 y_0(x^2-a/A)-(b/A)x&=y_0^3 .
 \end{aligned}
\end{equation}
If \(\eta=0\), the last equation forces \(b=0\), contrary to the
middle one. With \(c'=a/A\) and \(s_0=\eta^3k_0^6\),
\eqref{M:15} and \eqref{M:14} give respectively
\(\eta c'+(1+\eta x)s_0=-x\) and \(c'+x s_0=-x^2\).
Solving gives
\begin{equation}\tag{M.16}\label{M:16}
 \eta^3 k_0^6=x(\eta x-1),\qquad a/A=-\eta x^3,\qquad
 k_0^3=A^3x^{10}.
\end{equation}

We also have
\begin{equation}\tag{M.17}\label{M:17}
 \alpha\in K^3,\qquad x\in K^9 .
\end{equation}
Indeed \(J_0^3=E(\mu,1,W_*)^3-\mu G_0^3\). In the differentials of
\(K^3/k\), \eqref{M:14} and \eqref{M:15} give
\[
 A^6 x^9\,dx=-G_0^3\,d\mu,\qquad dx=\eta^3 A^6 x^{21}\,d\mu .
\]
If \(d\mu\ne0\), take \(\eta\) as separating variable of \(K^3\).
The multiplier is a nonzero cube in \(K^3\), so \(x'\ne0,\ x''=0\).
By \eqref{M:16}, \(x'=\eta^3 k_0^6 x=x^2(\eta x-1)\). Thus
\((1/x)'=1-\eta x\) and \((1/x)'''=x'\), impossible since the third
iterate of ordinary differentiation in a separating variable is zero.
Hence \(d\mu=dx=0\), proving \eqref{M:17}. Here the specific forcing
\(H-W\) gives \(d\eta=d\mu\), a point that matters for other
linear forms in \eqref{M:10}.

The arithmetic sign in Proposition~\ref{M:homogeneous} gives
\(\tau Z=\epsilon Z,\ \tau S=\epsilon S\), while \(W,X\) are fixed.
The coefficients of \eqref{M:11} can be read uniquely in the
monomial list, so \(a,b,c\) transform by \(\epsilon,1,1\).
In particular \(A_0,B_0\) transform by \(\epsilon\), and
\(G_0,J_0,\alpha\) are fixed. Define at a parameter end
\[
 p=\frac1{\eta x},\qquad z=\frac{k_0^3}{p x^2},\qquad
 T_0=p^2+1,\qquad Z_0=p^2-z^2 .
\]
Equations \eqref{M:15}--\eqref{M:16} become
\begin{equation}\tag{M.18}\label{M:18}
 \begin{aligned}
 p&=1-z^2,\qquad A_0^3=pz/x^8,\qquad G_0/A_0=-xz,\\
 a/A_0&=-x^2/p,\qquad b/A_0=-x^2 zT_0/p .
 \end{aligned}
\end{equation}
For example \(\eta^3k_0^6=xz^2/p\) gives the first equation.
Thus \(x,p,z\) are nonzero ninth powers by \eqref{M:17} and
\(z=A_0^3 x^8/p\), since \(A_0\in K^3\). Moreover
\(x,p,z^2\in\FF_3(u)\) and \(\tau z=\epsilon z\).
Both \(T_0\) and \(Z_0=1+z^4\) are nonzero, as \(-1\) has no
square root in \(\FF_3(u)\). Hence if there is a parameter end then
\(b\ne0\) and
\[
 (a/b)^2-1=\frac{pZ_0^2}{z^2 T_0^2}\ne0 .
\]

\subsection{Possible contacts and the centred equation}\label{M:contacts}

At either end the contact order \(j_*=\ord(X-\alpha)\) lies between
one and eight. Otherwise division by \(Z-Z(*)\) yields a globally
regular function and puts \(X\) on the base.
The nonzero function \(\mathcal J=\mathcal P_X/S^2\) is regular
away from \(Z=\infty\), with pole order at most four on each of its
nine sheets. In the local closure take a parameter \(\zeta\) whose
square is a parameter below. The other eight conjugates of \(X\)
are given by the cyclic subgroup of order nine. Six elements have
lower jump one and two have jump seven. For an element of jump
\(k'\), \(\ord_\zeta(\sigma\zeta-\zeta)=1+k'\).
If \(j_*\ge3\) the conjugate difference has order at least
\(\min(6+3k',8+k')\), since the change in \(\zeta^6\) is a cube.
As \(\mathcal P_X\) is the product of the eight differences,
\(\ord\mathcal J\ge(6\cdot9+2\cdot15)/2-18=24\) at this end.
The pole bound \(36\) precludes this at both ends.

If \(j_*=2\), the leading order four on the closure is prime to
three. The difference orders are exactly \(4+k'\), and
\(\ord\mathcal J=(6\cdot5+2\cdot11)/2-18=8\).
Modulo the ninth power of a parameter, \(\mathcal J\) is
\(E(X^3,1,W_*)-XG(X^3,1,W_*)\), so its quartic coefficient \(-b\)
is nonzero. Together with \eqref{M:18} this gives \(b\ne0\) in every
case. A contact \(j_*\ge3\) would now give order at least three on the
base for \(\Tr((X-\alpha)^4)\) by the inverse different. Newton's
identities instead give \(-b S^2\). Both contacts are therefore
one or two.

Replace \(X,Y_1\) by \(X-(c/b)L_0,Y_1-(c/b)S\).
This removes the \(R\) coefficient of \(E\) since \(2=-1\).
Write \(\kappa=1-(c/b)^3\) with the original \(c\).
We also allow simultaneous scaling
\[
 (X,S,Y_1,\mathcal D)\longmapsto
 (\gamma X,\gamma S,\gamma^2 Y_1,\gamma\mathcal D)
\]
with \(\gamma=1\) initially, and later \(\gamma^2\bar b=1\),
where \(\bar a,\bar b\) denote the coefficients before scaling.
Put \(K'=K(\gamma)\). This extension is separable of degree at most
two, and \(\gamma\in(K')^3\) since in the second case
\(\gamma=\gamma^3\bar b\).
Now \(a=\gamma^2\bar a,\ b=\gamma^2\bar b\).
Use the following notation in \eqref{M:11}--\eqref{M:12}, with
\(t,f,g\) henceforth polynomial coefficients in this calculation.
\[
 \begin{gathered}
 R=X^3,\qquad r=R+g,\qquad n=g+\gamma^3(\kappa H-W),\\
 T=S^3=(H^2-W^2)/q',\qquad q'=-\lambda^3/\gamma^3,\\
 A=r^3+jTr+v_3,\quad B=ar^2+tr+m,\quad C=dr+l,\\
 D'=iT,\quad E=y,\quad G=br,\quad F=f,\quad I=e .
 \end{gathered}
\]
Here \(g\) is defined by \(G=b(R+g)\). The forms \(g,n,t,l,y\)
are linear in \(H,W\), while \(m,v_3\) have degrees two and three.
The last factor \(H-W-R\) in \eqref{M:12} becomes \(n-r\).
Other explicit occurrences of \(R\) become \(r-g\).

For later comparison we give the full coefficients of the quintic.
In decreasing order of \(r\), the first two equations are
\begin{equation}\tag{M.19}\label{M:19}
 ae+bd=a^2b-b^3=:D_2,\qquad
 bl=b^3(n+g)-(ab+e)t .
\end{equation}
With \(D_*=bl+et\), one has
\(-L_*=D_2r^2+D_*r+em-y^2+ifT\).
Multiplying this by \(r^3+jTr+v_3\) and adding the other terms of
\eqref{M:12} gives the four remaining coefficients
\begin{equation}\tag{M.20}\label{M:20}
\begin{aligned}
0={}&(ab+e)m+b^3ng-bt^2-y^2+T(D_2 j-b^2 f+i f),\\
0={}&D_2 v_3+b t m+T\{H(-a f^2-d^2 e+e^3)\\
 &\hspace{20mm}{}+a i y+b^2 f g+b e y+jD_*\},\\
0={}&-H y^3-b m^2+D_*v_3\\
 &+T\{-H^2 f^3+H(d e l+d f y-e^3(n+g)-t f^2)\\
 &\hspace{14mm}{}-b e y g+j(e m-y^2)+t i y\}\\
 &+T^2(-d i^2-e^2 i+j i f-i^3),\\
0={}&H n y^3+(e m-y^2)v_3\\
 &+T\{H^2 f^3n+H(e^3ng-e l^2-f^2m+f y l)+i f v_3+i m y\}\\
 &+T^2(e^2 i g+i^3n-i^2 l).
\end{aligned}
\end{equation}

\subsection{A trace shared by the two ends}

On \(H=1\) define \(\rho_0,\rho_1\) by
\begin{equation}\tag{M.21}\label{M:21}
 \frac{b}{S^2}\Tr(X^2Y_1^2)=\rho_0+\rho_1 S .
\end{equation}
The trace has degree at most six in \(Z\) and is divisible by \(S^2\)
by the inverse different at both ends. Its quotient is horizontal
of degree at most two. The description of the horizontal subring
therefore gives this form, with the same \(\rho_0\) at both ends.
Write
\[
 \begin{aligned}
 M_1&=br+eS,\qquad F_0'=y+fS+iS^2,\qquad J=F_0'-XM_1,\\
 U_1&=B-CS+(y-fS)SX+eS^2 X^2 .
 \end{aligned}
\]
Thus \(J=\mathcal P_X/S^2\), and \(JY_1=-U_1\).
Let \(K_2\) represent \(JY_1^2\) in the power basis through degree
eight. Lagrange interpolation gives
\[
 [X^8](Jh\bmod\mathcal P)=\Tr(h)/S^2
\]
for every field element \(h\). The coefficients of \(X^8,X^7\) in
\(\mathcal P\) vanish, so replacing \(h\) by \(Xh,X^2h\) extracts
the next two coefficients. Twice differentiating \(\Tr X^2=0\)
by \(\mathcal D\) gives \(\Tr Y_1^2=\Tr X^4=-bS^2\).
The third elementary symmetric function is \(-aSL_0\).
Its derivative is \(\Tr(X^2Y_1)=-aS^2\), since the first two
elementary symmetric functions vanish. Differentiating again gives
\(\Tr(XY_1^2)=0\) since \(\Tr X^5=0\) after centring.
Consequently
\[
 [X^8]K_2=-b,\qquad [X^7]K_2=0,\qquad
 [X^6]K_2=(\rho_0+\rho_1 S)/b .
\]
The second derivative used for \eqref{M:12} now gives
\begin{equation}\tag{M.22}\label{M:22}
 \begin{aligned}
 N={}&-(C+fSX)S^2 J+(y-fS-eSX)S U_1+(n-r)J^2,\\
 M_1 K_2={}&N+(\rho_0+\rho_1 S)\mathcal P .
 \end{aligned}
\end{equation}
Indeed the second line holds modulo \(\mathcal P\) by substituting
\(JY_1=-U_1\). The coefficients of degrees \(11,10,9\) of \(N\)
are \(-b^2,0,0\), so comparison of the three leading terms gives
the polynomial equality.

Reducing modulo \(M_1\) amounts to imposing \(r=-eS/b\).
Taking the coefficient of \(X\) and dividing by \(S^2\) gives
\[
 e(B-CS)|_{r=-eS/b}=(y-fS)^2+
          (\rho_0+(\rho_1-f)S)(y+fS+iS^2).
\]
The elements \(1,S,S^2\) are independent over \(K'(W)\) because
\(S^3=(1-W^2)/q'\) has simple zeros in the variable \(W\).
For \(b=1\), write \(L=a^2-1\). Using \eqref{M:19} and restoring
\(H\) gives
\begin{equation}\tag{M.23}\label{M:23}
 \begin{aligned}
 em&=y(y+\rho_0H)+(\rho_1-f)iT,\\
 -e(n+g-at)&=\rho_1 y+\rho_0 fH,\qquad
 e^2 L=\rho_0 i+\rho_1 f .
 \end{aligned}
\end{equation}
For arbitrary \(b\), evaluation at \(H=1,\ W=W_*\) still gives
\(e m_*=y_*(y_*+\rho_0)\). We use a star for this evaluation.

At a parameter end write \(\Delta=r_*\). Then \(v_{3*}=-\Delta^3\)
by \eqref{M:11}, and \(b\Delta\ne0\) by \eqref{M:18}.
The power basis generates the local ring at the end and \(J\) is
a unit. We may therefore evaluate the trace formula at \(S=0\)
in the length-nine ring with \(u_0=X-X(*)\), \(u_0^9=0\).
There \(r=\Delta+u_0^3\), \(J=y_*-brX\), \(JY_1=-B\).
The second derivative gives \(brB^2=(n_*-r)J^3\).
Thus even when \(y_*=0\),
\begin{equation}\tag{M.24}\label{M:24}
 \rho_0=[u_0^8]\frac{(n_*-r)X^2(y_*-brX)^2}{r}
       =\frac{n_* y_*^2}{\Delta^3} .
\end{equation}
Indeed \(X^3\) and \(X^4\) give no eighth term when multiplied
by a function of \(u_0^3\), and
\(1/r=(\Delta^2-\Delta u_0^3+u_0^6)/\Delta^3\).

For the conversion of parameters from \eqref{M:18} put
\[
 \mathfrak a=\bar a/\bar b,\qquad
 \Delta_0=\frac{p}{xT_0},\qquad n_0=-\frac1{pxT_0},\qquad
 \theta=\kappa-W_* .
\]
The following table keeps the scale \(\gamma\) explicit.
\begin{equation}\tag{M.25}\label{M:25}
 \begin{gathered}
 \begin{aligned}
 \mathfrak a&=\frac1{zT_0},&
 \bar b^3&=-\frac{z^4 T_0^3}{p^2 x^2},\\
 \Delta&=\gamma^3\Delta_0,& n_*&=\gamma^3 n_0,\qquad
 g_*=n_*-\gamma^3\theta,\\
 t_*&=-\gamma^5\bar b\,\frac{p^3}{xzT_0^2},&
 m_*&=-\gamma^8\bar b\,\frac{pZ_0^2}{x^2zT_0^3},
 \end{aligned}\\
 y_*^3=\gamma^{18}\bar b^3\Delta_0^3
            \left(\theta-\dfrac{Z_0}{pxz^2}\right).
 \end{gathered}
\end{equation}
To derive it first take \(\gamma=1\). Then \(G_0=\bar b\Delta_0\)
and \(n_0=\Delta_0-\eta\). Evaluating \(B_R,B,J_0\) before the
translation gives after it
\[
 \begin{aligned}
 t_*&=A_0x+\bar a\Delta_0,\quad
 m_*=A_0-A_0x\Delta_0+\bar a\Delta_0^2,\\
 y_*&=J_0+(\alpha-c/\bar b)G_0 .
 \end{aligned}
\]
Use \(\alpha^3=\eta+1-W_*\), \(J_0^3/G_0^3=-p/(xz^2)\),
\(1-z^2T_0^2=pZ_0^2\), and \(p^3+z^4T_0=Z_0^2\).
Scaling \(X,S\) multiplies the monic equation by \(\gamma^9\),
so the coefficients of \(rS,S,S^2X\) scale by
\(\gamma^5,\gamma^8,\gamma^6\), respectively. This accounts for
the exponent eighteen in the last row.

\subsection{Exclusion of contact two}

For now take \(\gamma=1\). Suppose one end has contact two.
In the centred coordinates \(J\) has order eight and is congruent
to \(y_*-b(X^3+g_*)X\) modulo order nine.
The coefficient of \((X-X(*))^3\) is \(-bX(*)\), so \(X(*)=0\).
The constant and linear coefficients then give \(y_*=g_*=0\).
Choose a geometric parameter \(P_0\) with \(X=P_0^2\).
The constant term and the terms of orders nine and fifteen in
\(\mathcal P\) give \(v_{3*}=m_*=t_*=0\). By \eqref{M:19},
\(l_*=b^2N\), where \(N=n_*=\kappa-W_*\). Write
\[
 S^{-1}=A'P_0^{-9}+B'P_0^{-6}+C'P_0^{-3}
                 +c_0+c_1P_0+c_2P_0^2+\cdots .
\]
Dividing \(\mathcal P\) by \(S^2\) gives through order eleven
\[
 P_0^{18}/S^2+aP_0^{12}/S+l_*+dP_0^6+bP_0^{10}
                 +S(\text{constant}+fP_0^2)+O(P_0^{12})=0 .
\]
The orders \(0,3,6,10,11\) give respectively
\[
 (A')^2=-b^2N,\qquad B'=a,\qquad A'C'=d-a^2,\qquad
 c_1=b/A',\qquad c_2=f/(A')^2 .
\]
In particular \(a,N\ne0\), since \(B'\ne0\) by the nonzero
sixth-order polar coefficient, preserved under change of parameter.
In Lemma~\ref{M:polar} use
\((A_0,B_0,a,J_0,G_0)=(-A',-B',-C',-A'c_1,-A'c_2)\).
We obtain
\begin{equation}\tag{M.26}\label{M:26}
 b^7N^2=-a^{10},\qquad f^3=-db^5N/a .
\end{equation}
Indeed the second polar equation gives
\(-f^3/(A')^3=d a^9/(A')^5\), and the first eliminates \(a^{10}\).
In the last line of \eqref{M:20}, divide by \(T\) and evaluate at
the end. The forms \(m,v_3,y,g\) vanish to order at least one in
\(T\), so \(f^3=b^4Ne\). Thus \(bd+ae=0\), forcing \(a^2=b^2\)
by \eqref{M:19}. This rules out a parameter end on the other side
by \eqref{M:18}.

If both contacts are two, \eqref{M:26} gives the same \(N^2\) at
both ends, so \(\kappa=0,\ b^3=-1\).
The two values \(b^4Ne\) are opposite, whence \(e=f=d=0\).
The linear forms \(g,t,y\) vanish at both ends and are zero.
Thus \(a=\pm1,\ b=-1,\ n=l=-W,\ r=R\). The first three lines
of \eqref{M:20} reduce successively to
\[
 abm=0,\qquad jblT=0,\qquad blv_3=i^3T^2 .
\]
It follows that \(m=j=0\), then \(i=v_3=0\) since \(W\nmid T\).
On \(H=1\) the polynomial reduces to
\begin{equation}\tag{M.27}\label{M:27}
 0=X^9+aX^6 S+bX^5 S^2-WS^2 .
\end{equation}
At \(W=0\), or \(Z=1/\lambda\), the original fibre is étale and
\(S\ne0\). The characteristic polynomial records the values of
\(X\) on its nine geometric sheets, so one sheet has \(X=0\).
There \(Z-1/\lambda\) has order one. The last term of \eqref{M:27}
has order three and the others have order at least five, a
contradiction. This uses the actual sheets of the cover and requires
no normality of the monogenic model at this fibre.

\subsection{Comparison of the two parameter ends}

Take \(\gamma^2\bar b=1\) from now on, so
\(b=1,\ a=\mathfrak a,\ L=a^2-1\ne0\).
Label the two ends by \(W=1,-1\) on \(H=1\).
By \eqref{M:25} the values of \(D_5(z)=z^5+z^3-z=zT_0\)
at \(z_+,z_-\) coincide. In characteristic three
\begin{equation}\tag{M.28}\label{M:28}
 \frac{D_5(X)-D_5(Y)}{X-Y}
 =\prod_{\beta^2+\beta-1=0}
       \bigl(X^2+Y^2-\beta(XY+1)\bigr).
\end{equation}
If \(z_+\ne z_-\), one factor vanishes there. Cubing the constants
exchanges the two roots \(\beta\), while \(\tau z_\pm=\epsilon z_\pm\)
leaves both quadratic expressions in the arguments unchanged.
Both factors therefore vanish. Subtraction yields
\(z_+ z_-=-1,\ z_+^2+z_-^2=0\), contrary to \(1+z_+^4\ne0\).
Write \(z=z_+=z_-\).

Equality of the values of \(\bar b^3\) in \eqref{M:25} gives
\(x_-=\pm x_+\). In either case \(m_*\) is the same at both ends,
as is the nonzero ratio \(n_*/\Delta^3\).
Equation \eqref{M:24} makes \(y_*^2\) the same at both ends.
The last equation in \eqref{M:20} gives
\(em_*=y_*^2+n_*y_*^3/\Delta^3\), so \(y_*^3\) is also the same.
Equality \(x_-=x_+\) contradicts the two distinct values of
\(\theta\) in \eqref{M:25}. Thus \(x_-=-x_+\), and the last row
of that table gives \(\kappa=0\).

Put \(N=n_+,\ G_c=g_+,\ t_c=t_+,\ Y=y_+,\ M=m_+\),
\(V=v_{3+}=-\Delta_+^3\), and \(o=N+G_c-at_c\).
Here \(Y,V\) are local coefficient names.
Equations \eqref{M:19} and \eqref{M:25} give
\begin{equation}\tag{M.29}\label{M:29}
 \begin{aligned}
 n&=NW,\quad g=G_c W,\quad t=t_c W,\quad y=Y H,\quad G_c=N+\gamma^3,\\
 d&=L-ae,\qquad l=(o-e t_c)W,\qquad T=(H^2-W^2)/Q,\quad
 Q=-\lambda^3/\gamma^3,\\
 m&=M W^2+\mu T,\qquad v_3=V W^3+(\nu W+\sigma H)T .
 \end{aligned}
\end{equation}
The last line uses divisibility by \(H^2-W^2\) of a homogeneous
form vanishing at the two ends. Simplifying \eqref{M:25} by
\(\gamma^2\bar b=1\) yields
\begin{equation}\tag{M.30}\label{M:30}
 \begin{aligned}
 a&=1/(zT_0),\qquad N^2=-1/(z^4T_0^5),\\
 t_c&=Np^4/(zT_0),\qquad M=-N^2p^3Z_0^2/(zT_0),\qquad V=N^3p^6 .
 \end{aligned}
\end{equation}
All five quantities are nonzero. At the two ends \eqref{M:20},
\eqref{M:23} and \eqref{M:24} give
\begin{equation}\tag{M.31}\label{M:31}
 \begin{aligned}
 LV+t_cM&=0,\qquad (a+e)M+NG_c-t_c^2=Y^2,\\
 oV&=Y^3+M^2,\qquad \rho_0=-NY^2/V,\qquad eM=Y(Y+\rho_0),\\
 eo&=0,\qquad \rho_1Y+\rho_0 f=0,\qquad e^2L=\rho_0 i+\rho_1 f .
 \end{aligned}
\end{equation}
In particular \(eo=0\) and \(\rho_1Y+\rho_0f=0\) are the two
coefficients of the linear relation in \eqref{M:23}.
All scalar coefficients of \eqref{M:29} are in \((K')^3\).
Furthermore \(N,t_c,M,V,a\in(K')^9\) by \eqref{M:17}--\eqref{M:18}
and \(N=-\gamma^3/(px_+T_0)\). But \(Q\notin(K')^9\), since
otherwise \(\lambda\) would be a cube in a separable extension of
\(K\), contrary to \(\lambda/t\in K^{\times3}\) and \(t\notin K^3\).

\subsection{Eliminating a nonzero value of \(Y\)}\label{M:eliminate}

We compare coefficients after replacing \(H^2\) by \(W^2+QT\).
The ring \(K'[H,W]\) is free over \(K'[W,T]\) on \(1,H\),
so the two sets of coefficients can be compared separately.
Two contradictions below are tests of rational identities in
\(k(z,N)\). For \(\alpha^2=-1\), evaluating \eqref{M:30} at
\(z=\alpha\) gives
\[
 p=T_0=Z_0=-1,\quad a=\alpha,\quad L=1,\qquad
 N=\pm1,\quad t_c=\alpha N,\quad M=\alpha,\quad V=N .
\]
If \(z\) is constant, \(z^2\in\FF_3^\times\) and \(p\ne0\) give
exactly this case. Otherwise choose a place of \(k(z,N)\) over
\(z=\alpha\). The value \(N^2\) is a unit there, all the denominators
in \eqref{M:30} are units and both possible residues of \(N\)
will be covered. This procedure specializes only rational identities.

\proofpart{The case \(e\ne0\)}
By \eqref{M:31}, \(Y,\rho_0\ne0,\ o=0\),
\(G_c=at_c-N\), and \(Y^3=-M^2\).
Put \(I=e^2 L/\rho_0\), so \(i=I+f^2/Y\).
The coefficient of \(HWT\) in the third equation of \eqref{M:20} is
\[
 0=-de^2 t_c-e^3(N+G_c)-t_cf^2-eYG_c+t_c iY .
\]
Substituting \(d=L-ae\) and \(N+G_c=at_c\) gives
\(t_c IY=e^2Lt_c+eYG_c\).
Put \(r_1=\rho_0/Y=-NY/V\). In
\(eLt_c(1/r_1-1)=YG_c\) use \(e=Y^2(1+r_1)/M\)
and \(LV=-t_c M\). Together with \(Y^3=-M^2\) this gives
\begin{equation}\tag{M.32}\label{M:32}
 r_1^2=1-\frac{NG_c}{t_c^2},\qquad
 r_1^3=\frac{N^3M^2}{V^3}.
\end{equation}
The cube of the first right side equals the square of the second
in \(k(z,N)\). At \(z=\alpha\), \(G_c=N\) and both right sides
are \(-1\), whose cube and square differ.

\proofpart{The case \(e=0,\ Y\ne0\)}
By \eqref{M:31},
\(\rho_0=-Y,\ Y=V/N,\ \rho_1=f,\ i=f^2/Y\).
Put \(s_1=f/Y\), \(A_1=Q-s_1^3\).
As \(s_1\in(K')^3\) and \(Q\notin(K')^9\), we have \(A_1\ne0\).
In the first two equations of \eqref{M:20} the coefficients of
\(T,WT,HT\) give
\[
 Lj=Y^2A_1+Ys_1-a\mu,\qquad
 L\nu+t_c\mu+Ys_1G_c+jo=0,\qquad \sigma=0.
\]
After substitution of \(V=NY\), the \(W^3T\) coefficient in the last equation is
\(Y^2(VA_1+s_1o-\nu)\), whence \(\nu=VA_1+s_1o\).
In the third equation the coefficients of \(W^2T,T^2\) give
\begin{equation}\tag{M.33}\label{M:33}
 \begin{aligned}
 Y^2j&=(Y^3+oV)A_1+M\mu+(o^2+LY^2)s_1,\\
 \mu^2&=-Y^3 A_1^2+Y^2 A_1(Ls_1-j) .
 \end{aligned}
\end{equation}
For the second equation the terms \(-Hy^3,-H^2 f^3 T,-i^3T^2\)
contribute in total
\(-Y^3(Q^2+Qs_1^3+s_1^6)=-Y^3A_1^2\).
Setting \(U=\mu/A_1,\ J=j/A_1,\ R=s_1/A_1\) yields
\begin{equation}\tag{M.34}\label{M:34}
 \begin{aligned}
 aU+LJ-YR&=Y^2,\\
 t_cU+oJ+(Lo+YG_c)R&=-LV,\\
 -MU+Y^2J-(o^2+LY^2)R&=Y^3+oV,\\
 U^2&=-Y^3+Y^2(LR-J).
 \end{aligned}
\end{equation}
The coefficients belong to \(k(z,N)\) since \(Y=V/N\),
\(o=(Y^3+M^2)/V,\ G_c=o-N+at_c\).
At \(z=\alpha\) one has \(Y=1,\ o=0,\ G_c=N\).
After division of the second row by \(N\) the first three rows become
\[
 \alpha U+J-R=1,\qquad \alpha U+R=-1,\qquad
 -\alpha U+J-R=1 .
\]
They have the unique solution \((U,J,R)=(0,0,-1)\). The determinant
is therefore a unit at the chosen place. Cramer's rule puts the
original solution in \(k(z,N)\), integral there with those residues.
The last row now says \(0=-1-1=1\). This excludes \(Y\ne0\).
By \eqref{M:31} we have proved
\begin{equation}\tag{M.35}\label{M:35}
 Y=e=\rho_0=0,\qquad oV=M^2\ne0 .
\end{equation}

\subsection{The last possible polynomial}

Now \(y=0,\ d=L,\ l=oW\). If \(f\ne0\), the last relation in
\eqref{M:23} gives \(\rho_1=0\) and the first gives \(i=0\).
The last equation in \eqref{M:20} divided by \(HTf^2\) gives
\(m=fHn\). Its two end values are opposite, yet both equal
\(M\ne0\). Thus \(f=0\), and \eqref{M:20} becomes
\begin{equation}\tag{M.36}\label{M:36}
 \begin{aligned}
 0&=am+ng-t^2+LjT,\\
 0&=Lv_3+tm+jlT,\\
 0&=-m^2+lv_3-i^2(L+i)T^2,\\
 0&=i^2(in-l)T^2 .
 \end{aligned}
\end{equation}
From \eqref{M:31} and \eqref{M:35}, \(o=-LM/t_c\).
Comparing \(T,WT,HT,T^2,W^2T\) in the first three equations yields
\begin{equation}\tag{M.37}\label{M:37}
 \begin{gathered}
 Lj=-a\mu,\qquad L\nu=-t_c\mu-jo,\qquad \sigma=0,\\
 \mu^2=-i^2(L+i),\qquad M\mu+o\nu=0 .
 \end{gathered}
\end{equation}

Suppose \(i=0\). Then \(\mu=j=\nu=0\).
On \(H=1\), the remainder of \(\mathcal P\) modulo \(r=X^3+g\) is
\[
 v_3+mS+lS^2=oW\bigl(S+(t_c/L)W\bigr)^2 .
\]
The expression in parentheses is cubic in \(Z\), with derivative
\(\gamma(1-\lambda Z)\). At \(W=0\), \(S\) is nonzero. Hence its
roots are simple, away from \(W=0\) and the ends. At such a root
\(X^3=-g\) gives a root of the characteristic polynomial on an
actual étale sheet. On this sheet \(r\) vanishes to order at least
three since \(g=G_cW\) and \(W\) is a cube over geometric constants.
The remainder has order exactly two, a contradiction.

Suppose \(i\ne0\). The last equation of \eqref{M:36} gives \(o=iN\).
Eliminating \(j,\nu\) from \eqref{M:37} gives
\[
 (L^2M-Lt_c o+ao^2)\mu=0 .
\]
If \(\mu\ne0\), substitution of \(o=-LM/t_c\) gives \(t_c^2=aM\).
Thus \(G_c=0\) by \eqref{M:31}. Since
\(o=N-at_c=-Lt_c/a\), we get \(t_c=aN\) and \(o=-LN\).
This gives \(i=-L\), contradicting \(\mu^2=-i^2(L+i)\).
Therefore \(\mu=0,\ i=-L,\ j=\nu=0\).
Now \(o=-LN\), so \(M=Nt_c\) and \(G_c=-a^2N+at_c\).
The first line of \eqref{M:31} gives \((t_c-aN)^2=0\).
Again \(t_c=aN,\ G_c=0\).

Equation \eqref{M:30} now gives \(p^4=1\).
Since \(p\in\FF_3(u)\) and \(p\ne1\), we get \(p=-1,\ z^2=-1\).
Take \(\alpha=z\). The relation
\(0=G_c=N+\gamma^3\), with \(N=-\gamma^3/(px_+T_0)\),
gives \(x_+=1\). Thus \(\bar b=1\) by \eqref{M:25} and we may
choose \(\gamma=1\). The coefficients are
\[
 \begin{gathered}
 N=-1,\qquad a=M=\alpha,\qquad t_c=-\alpha,\qquad
 L=o=1,\qquad V=i=-1,\qquad g=0,\\
 m=\alpha W^2,\qquad v_3=-W^3,\qquad l=W,\qquad d=b=1 .
 \end{gathered}
\]
Substitution in \eqref{M:11} leaves, on \(H=1,\ R=X^3\),
\begin{equation}\tag{M.38}\label{M:38}
 \mathcal P=(R-W)^3+\alpha(R+W)^2S
           +(R+W)S^2-S^4X+S^2X^5 .
\end{equation}

\subsection{A specialization and the normalizer of the nine-point group}

Since \(\lambda\notin K^3\), it is transcendental over \(k\).
Here \(Q=-\lambda^3=(1-W^2)/S^3\), and \(S\) is transcendental
over \(K\). Hence \(S,W\) are algebraically independent over
\(\FF_9\). Set \(E=\FF_9(S,W)\). In a common algebraic closure,
\(\vk\) is the algebraic closure of \(\FF_9(Q)\). The identity
\(W=(1-\lambda Z)(1+\lambda S)\) gives
\(E\vk=\vk(Z)\). Every automorphism fixing \(E\) preserves
\(\vk\) and hence \(\vk(Z)\), even though this algebraic extension
of \(E\) may have an inseparable part. Taking images on the same
nine roots, the splitting group over \(\vk(Z)\) is therefore normal
in the splitting group over \(E\). As \(X\) generates the given
field even geometrically, the former group is \(G=\PSL_2(8)\) in
its natural action. The latter lies in \(N_{\mathfrak S_9}(G)\).

This normalizer contains no five-cycle. Such a cycle fixes four
letters. It would normalize the pointwise stabilizer in \(G\) of
two of them. By sharp triple transitivity that stabilizer is cyclic
of order seven, regular on the remaining seven letters. Its
automorphism group has order six, so the five-cycle would centralize
the stabilizer. Fixing one of the remaining letters would then force
it to fix all seven.

To exhibit a five-cycle in the splitting group over \(E\), set
\(S=1+\alpha,\ W=1\) in \eqref{M:38}. This gives
\[
 \begin{aligned}
 F&=X^9+(\alpha-1)X^6-\alpha X^5+(1+\alpha)X^3+X+1=F_4F_5,\\
 F_4&=X^4+X^3+X^2+1-\alpha,\\
 F_5&=X^5-X^4+\alpha X^2-(1+\alpha)X-(1+\alpha).
 \end{aligned}
\]
Encode \(i+j\alpha\) by \(i+3j\), with
\(0\le i,j\le2\), and write coefficient tuples in increasing degree.
Successive ninth powers modulo \(F\), using \(\alpha^2=-1\),
give the following residues and monic greatest common divisors.
\[
 \begin{array}{c|c|c}
 h & X^{9^h}\bmod F &\gcd(F,X^{9^h}-X)\\\hline
 1&(2,2,0,8,0,3,7)&1\\
 2&(0,8,6,2,6,3,6,7,8)&1\\
 3&(8,6,1,8,6,2,6,7,8)&1\\
 4&(3,8,0,1,7,2,1,2)&F_4\\
 5&(0,2,8,4,4,3,4,6,6)&F_5
 \end{array}
\]
Thus both factors are irreducible and the specialization is separable.
Over \(\FF_9[S,W]\) invert just the discriminant of \eqref{M:38}.
The ordered labellings of the roots form a finite étale cover of
this normal integral base. Each connected component has connected
generic fibre by normality. Choosing a labelling above the specified
point, its Frobenius permutation therefore belongs, up to conjugacy,
to the generic splitting group. This argument permits \(Q=0\)
at the point, since the specialization concerns the two independent
variables \(S,W\). The permutation has type \((4,5)\) and its
fourth power is a five-cycle. The contradiction proves
Proposition~\ref{M:homogeneous}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{M:marked}]
A nonzero translation has been reduced to \eqref{M:8} with all the
hypotheses of Proposition~\ref{M:homogeneous}. We conclude that
\begin{equation}\tag{M.39}\label{M:39}
 \mathcal Z_1=\partial\bigl(J'[3](K)\bigr)=0 .
\end{equation}
Return to \(v_0\). For \(z-z^3=b\) the local solution
\(z^3\,\dlog v_0\) of the Cartier equation
\((\cC-1)(z^3\,\dlog v_0)=b\,\dlog v_0\) gives the difference
\([v_0^{\chi(\sigma)}]\), \(\chi(\sigma)=\sigma z-z\).
If the class dies on the cover, it dies on the generic open curve.
By \cite[\S4.1, (4.1)--(4.3)]{Hao} the compensating function there
has difference \(v_0^{-\chi(\sigma)}\) modulo cubes and divisor
\(3A+r(P-Q)\). Thus \(3[A]=-rD_0\) and
\(\sigma[A]-[A]=-\chi(\sigma)D_1\), giving exactly a rational
point of \(J'[3]\) with this character. By \eqref{M:39} the character
vanishes. If \(b=h-h^3\) with \(h\in K\), a finite pole of \(h\)
would give a finite pole of \(b\). A nonconstant polynomial \(h\)
would give leading degree divisible by three. Both are excluded by
the specified form of \(b\), whose constant term also vanishes.
Hence \(b=0\).
\end{proof}

\section{Vanishing at the first level}\label{sec:firstlayer}

This section proves \(E_1=0\). Theorem~\ref{M:marked} excludes a
class supported on the logarithmic term in the Laurent normal form.
For the remaining classes a single solution of the Cartier equation
provides two operators, one for each direction on the base surface.
Their common invariant spaces control the first part of the proof.
The final case produces an involution of \(Y\). On its quotient we
will need a criterion for a constant model using only one fixed
differential.

\begin{proposition}\label{F:vanishing}
Under the hypotheses of this paper the map
\(H^1(X_{\rm base},\sL_1)\to H^1(U,\sL_1)\) is injective.
Consequently \(E_1=0\) and \(h_1=0\).
\end{proposition}

\subsection{The equations of one solution}\label{F:solution}

Suppose \(E_1\ne0\). By \cite[Theorem~D]{Hao},
\(h_1=1\) and \(J_Y[3](K)=\FF_3 D_1\), where \(D_1=3[P-Q]\).
Choose a nonzero class. By \cite[(5.1)--(5.4), Lemmas~5.1
and~5.2]{Hao}, its unique normal representative and a closed
regular absolute form \(\xi\) on \(U\) satisfy
\begin{equation}\tag{F.1}\label{F:1}
 \eta=b\,d\log v_0+(a_-/v_0+a_+v_0)\,du=\xi-\cC\xi,
 \qquad \omega=\xi-\eta=\cC\xi .
\end{equation}
Here \(a_\pm\in k[u]\) and \(b\in k[u]\) is supported in positive
degrees prime to three. By Theorem~\ref{M:marked},
\((a_-,a_+)\ne(0,0)\).

We recall why \(\omega\) is absolutely regular on \(Y\). In the
logarithmic basis at either end, Cartier divides the pole bound of a
closed form by three, rounding down. An outer Laurent index of
absolute value \(i\ge2\) would give \(9i-10\le3i\) by applying this
bound to \(d\eta=-d\cC\xi\). For the remaining indices the bounds on
\(\xi,\cC\xi\) are nine and three. The two residue equations of
\cite[Lemma~5.2]{Hao} have determinant, up to sign,
\((dt/du)/t\ne0\), so the relative part of \(\xi\) is regular.
Write \(B_P,B_Q\) for the coefficients of order \(-6\) in \(1/v_0\)
at \(P\) and \(v_0\) at \(Q\), and \(a_P=a_-,a_Q=a_+\).
At either end \(b'\), the coefficient of \(\xi\) at order
\(-6\) is \(B_{b'}a_{b'}\,du\). At order \(-2\) the term of
\(\eta\) vanishes. Closedness and \eqref{F:1} thus give
\(\cC_K(B_{b'}a_{b'}\,du)=0\). Since \(B_{b'}/A_{b'}\) is a
nonzero cube, there are \(f_P,f_Q\in K\) with
\[
 d(A_P f_P)=A_Pa_-\,du,\qquad d(A_Q f_Q)=A_Qa_+\,du .
\]
All polar coefficients divided by the leading one are cubes
\cite[Lemmas~6.1 and~6.3]{Hao}. Subtracting
\(d(f_P/v_0+f_Qv_0)\) from both \(\eta\) and \(\xi\) removes the
poles of the former. Contraction and vanishing of the relative
residues give absolute regularity of the latter. Their difference is
\(\omega\). This uses only the regularity argument of
\cite[Lemma~10.1]{Hao} for one input.

Use the coordinates and derivations
\[
 \begin{gathered}
 v=A_Pv_0,\quad s=1/v,\quad F=K(v),\quad M_Y=K(Y),\\
 D=v\partial_v|_t,\quad \delta=t\partial_t|_v,\quad
 P_*=\delta+D,\quad Q_*=s\delta .
 \end{gathered}
\]
Here \(t=A_PA_Q\) is separating. Parameters at the two rational
ends may be chosen over \(\FF_3(u)\), since each end is unique over
its base point. Thus the constant Frobenius \(\tau\) fixes \(v,t\).
Write \(\ell=d\log v,\ \ell_t=d\log t\) and set
\[
 \begin{aligned}
 \eta&=b\ell+L\ell_t,\qquad L=A/v+Bv+C_0,\\
 \xi&=x\ell+(y+L)\ell_t,\qquad
 \omega=(x-b)\ell+y\ell_t .
 \end{aligned}
\]
In particular \(A\ell_t=A_Pa_-\,du,\ B\ell_t=a_+\,du/A_P\)
and \(C_0\ell_t=-b\,d\log A_P\). We have
\((A,B)\ne(0,0)\) and \(\delta l_0=A\) for some \(l_0\in K\).

The \(\ell_t\)-coefficient of \(\ell\) at fixed local parameter is
zero at \(P\) and one at \(Q\), with errors of order at least nine.
Since \(\divi(\ellr)=9P+9Q\), the derivations \(\delta,P_*\) are
regular at \(P,Q\), respectively, and at the opposite end send a
parameter to a function of pole order at most nine. Regularity of
\(\omega\) now gives
\begin{equation}\tag{F.2}\label{F:2}
 f_0=x+y,\qquad g_0=y/v,\qquad f_0,g_0\in\mathcal L(9P),
 \qquad x=f_0-vg_0 .
\end{equation}
For a \(k\)-derivation \(R\) of \(F\), extended by separability,
\((\cC\xi)(R)^3=\xi(R^3)-R^2(\xi(R))\). Closedness and this
identity give
\begin{equation}\tag{F.3}\label{F:3}
 \begin{aligned}
 \delta x-Dy&=DL,\qquad D^2x=x-x^3+b^3,\\
 Q_*f_0-P_*g_0-g_0&=s DL,\\
 P_*^2 f_0-f_0+f_0^3&\in F,\qquad
 Q_*^2g_0-s^2g_0+g_0^3\in F .
 \end{aligned}
\end{equation}
Indeed \(P_*^3=P_*,\ Q_*^3=s^2Q_*\), and the evaluations of
\(\xi\) on these derivations are \(f_0+L,\ g_0+sL\).
The term \(b^3\) comes from \((\cC\xi)(D)=x-b\).

As \(h_1=1\), uniqueness gives \(\tau\eta=\epsilon\eta\) with
\(\epsilon=\pm1\). The form \(\tau\xi-\epsilon\xi\) is Cartier-fixed,
hence an absolute logarithm \(d\log h\) over \(M_Y\).
The orders of \(h\) on \(Y^\circ\) are divisible by three. At a
point with inseparable residue field over \(K\) one uses the
absolute conormal of the corresponding divisor of the smooth
\(k\)-surface \(U\), as in \cite[Proposition~5.3]{Hao}.
At the two rational ends relative regularity suffices. The description
of \(J_Y[3](K)\) gives \(d_{\Rrel}\log h=j\ellr\) for
\(j\in\FF_3\). Thus \(\tau\omega-\epsilon\omega-j\ell\) is an
absolutely regular form with zero relative part, hence a scalar
multiple of \(\ell_t\) over \(K\). We have proved
\begin{equation}\tag{F.4}\label{F:4}
 \tau x=\epsilon x+j,\qquad \tau y-\epsilon y\in K,
 \qquad j\in\FF_3 .
\end{equation}

If \(x\in F\), the pole bound in \eqref{F:2} puts it in
\(\langle 1,v,s\rangle_K\), and the cubic term of \eqref{F:3}
forces \(x\in K\). Then \(y\) is regular everywhere, so \(y\in K\)
and \(\delta x=DL\) forces \(A=B=0\). Consequently \(x\notin F\).
Primitivity of the nine-point action gives \([F(x):F]=9\).

\subsection{Two derivations on the same space}\label{F:connection}

For either sign \(\varepsilon=\pm1\) put
\(\nabla_R=R-\varepsilon\,\xi(R)\) on \(M_Y\). Multiplication by a
function is understood in the second summand.

\begin{lemma}\label{F:rank}
Every \(F\)-subspace stable under both \(\nabla_D\) and
\(\nabla_\delta\) has dimension divisible by three.
\end{lemma}

\begin{proof}
Such a space is stable under \(\nabla_R\) for every \(k\)-derivation
of \(F\). Closedness of \(\xi\) and
\((R+c)^3=R^3+R^2(c)+c^3\) give
\begin{equation}\tag{F.5}\label{F:5}
 [\nabla_R,\nabla_T]=\nabla_{[R,T]},\qquad
 \nabla_R^3-\nabla_{R^3}=-\varepsilon\,\eta(R)^3 .
\end{equation}
For a subspace of dimension \(d>0\), choose a generator of its
determinant line. The induced connection is \(R+\beta(R)\) with
\(d\beta=0\) by the commutator formula. In the third iterate on a
wedge all mixed terms vanish in characteristic three. Hence
\[
 (\beta-\cC\beta)(R)^3=-d\varepsilon\,\eta(R)^3 .
\]
If \(3\nmid d\), this gives \(\eta=\zeta-\cC\zeta\) for a closed
form over \(F\). The class of \(\eta\) therefore vanishes at the
generic point. The power exact sequence injects
\(H^1(X_{\rm base},\sL_1)\) into the Brauer group because
\(\Pic(X_{\rm base})=0\), and restriction to the function field is
injective on the Brauer group of a regular integral scheme.

One can also descend the form directly. At the generic point of any
prime divisor use a logarithmic basis formed with a uniformizer and
a separating residue coordinate. A pole of positive order \(m\) in
this basis contracts to order at most \(\lfloor m/3\rfloor\) under
Cartier, in conflict with regularity of \(\eta\).
The remaining logarithmic residue is a cube by closedness and equals
its cube root by the equation. Subtract logarithms of global prime
elements with these \(\FF_3\)-coefficients. The resulting form extends
by normality and represents the same difference, contradicting the
nonzero class on \(X_{\rm base}\).
\end{proof}

\begin{lemma}\label{F:four}
Let \(\mathcal M\subset M_Y\) have dimension three over \(F\).
Then
\(\mathcal S=\mathcal M+\nabla_D\mathcal M+\nabla_\delta\mathcal M\)
cannot have dimension four.
\end{lemma}

\begin{proof}
Suppose it does. For any basis \(R_1,R_2\) of the derivations of
\(F/k\), write \(\nabla_i=\nabla_{R_i}\). The Leibniz rule gives
linear maps
\[
 A_i\colon\mathcal M\longrightarrow\mathcal S/\mathcal M,\qquad
 B_i\colon\mathcal S/\mathcal M\longrightarrow M_Y/\mathcal S
\]
induced by \(\nabla_i\). The second map is well defined because
\(\nabla_i\mathcal M\subset\mathcal S\).
By \eqref{F:5}, \(B_1 A_2=B_2 A_1\). If \(A_1,A_2\) are independent,
the intermediate space is a line and \(B_1=B_2=0\). This makes
\(\mathcal S\) stable, contrary to Lemma~\ref{F:rank}.

Otherwise change the basis of derivations so that \(A_2=0\ne A_1\).
Then \(B_2=0\) and \(N=\ker A_1\) has dimension two.
For \(n\in N\) both \(\nabla_i n\) lie in \(\mathcal M\), and
\(\nabla_2\mathcal M\subset\mathcal M\). The commutator on \(n\)
lies in \(\mathcal M\), so \(\nabla_1\nabla_2n\in\mathcal M\).
This proves \(\nabla_2N\subset N\). Lemma~\ref{F:rank} now gives
\(n\in N\) with \(\nabla_1 n\in\mathcal M\setminus N\).
Then \(\nabla_1^2n\) generates \(\mathcal S/\mathcal M\) modulo
\(\mathcal M\), whereas
\[
 \nabla_1^3 n=\nabla_{R_1^3}n-\varepsilon\eta(R_1)^3n\in\mathcal M
\]
since \(R_1^3\) is again a derivation of \(F\).
It follows that \(B_1=0\), again making \(\mathcal S\) stable.
\end{proof}

\subsection{Independent directions and a single direction at one end}
\label{F:directions}

Consider the images of \(f_0,g_0\) in
\(\mathcal L(9P)/\langle1,s\rangle_K\).
If they are independent, \(h^0(9P)=4\) by Lemma~\ref{M:geometry}.
Write \(f=f_0,\ g=g_0\) and
\(\mathcal M=\langle1,f,g\rangle_F\). Use the pairing
\(v^2\Tr(ab)\) on
\[
 \mathcal B=\mathcal L(18P)/
   \langle1,s,s^2,f,g,sf,sg\rangle_K .
\]
It is nondegenerate of dimension three, and after scalar extension
gives \(\mathcal M^\perp/\mathcal M\)
\cite[\S\S7.2--7.3]{Hao}. Denote its matrix by \(M\) and form the
two matrices of columns in \(\mathcal B\)
\[
 \mathbf Q=(f^2,fg,g^2),\qquad
 \mathbf V=(P_* f,P_*g,Q_*g).
\]
The three Hankel identities of Lemma~\ref{M:trace} still hold,
with \(J\) the reverse identity matrix,
\begin{equation}\tag{F.6}\label{F:6}
 \mathbf Q^{\trans}M\mathbf Q=H_4,\quad
 \mathbf V^{\trans}M\mathbf Q=T_4,\quad
 \mathbf V^{\trans}M\mathbf V=H_4+dJ .
\end{equation}
Here is the verification for the extra terms of \eqref{F:3}.
The derivatives are regular at \(Q\), and the possible leading
term of order \(-9\) at \(P\) has zero parameter derivative.
The middle column may be replaced by \(Q_*f\), since
\(g+sDL\) belongs to the denominator of \(\mathcal B\).
The inverse different bounds the two orders of the trace of a
function with pole bounds \(i,j\) by
\(\lfloor(18-i)/9\rfloor,\lfloor(18-j)/9\rfloor\) from below.
Using first a basis from \(\mathcal L(8P)\) gives zero traces of
products of at most three factors, and of a derivative times at
most one undifferentiated factor. Adding base linear forms in \(s\)
preserves these vanishings. Differentiating the cubic traces makes
the two tensors with one derivative symmetric, giving the Hankel
condition for \(T_4\). Differentiating the traces with one derivative
gives the four outer entries of the last matrix, since the errors
in the last line of \eqref{F:3} multiply zero traces.
The equality
\(\Tr((P_* f)(Q_* g))=\Tr((Q_* f)(P_* g))\)
follows by interchanging the derivatives and using
\([P_*,Q_*]=-Q_*\). This proves \eqref{F:6}.

By Lemmas~\ref{M:geometry} and~\ref{M:trace}, \(d=0\) and for
some sign \(\varepsilon\) the rank of
\(\mathbf V-\varepsilon\mathbf Q\) is at most one.
These are exactly the images of \(f,g\) modulo \(\mathcal M\)
under the two connections for \(P_*,Q_*\), with the middle column
repeated. The images of 1 vanish there.
Lemma~\ref{F:four} implies \(\mathcal S=\mathcal M\).
In particular \(D-\varepsilon x\) preserves \(\mathcal M\).
Its third iterate minus itself is multiplication by
\(-\varepsilon b^3\in K\). This is impossible by
Lemma~\ref{M:lattice}, which applies also when \(b=0\).

The two directions cannot both vanish, since this would put \(x\)
in \(F\). If just one vanishes, interchange the ends if necessary
by \(v'=t/v\). In the new coordinates \(x'=-x,\ y'=x+y-b\),
and the directions are interchanged up to nonzero scalars.
We may suppose \(g_0\in\langle1,s\rangle_K\).
Then \(x\) differs from a function regular at \(Q\) by a scalar
multiple of \(v\). A nonzero multiple would give a pole of order
27 in \(x^3\), whereas \(D^2\) on the regular part gives pole
order at most 19 and on the base term at most nine. Hence
\begin{equation}\tag{F.7}\label{F:7}
 y\in K,\qquad x\in\mathcal L(9P),\qquad \delta x=-As+B/s .
\end{equation}

Suppose first \(B\ne0\). Since \(P_*x\) is regular at \(Q\),
\(sDx\equiv-B\bmod s\). The derivation \(sD\) sends a local
parameter to a unit, so \(u_0=x-x(Q)\) is a parameter.
Let \(P_9(X,s)\) be the monic characteristic polynomial of \(x\).
The coefficient of \(X^{9-j}\) belongs to \(K[s]\) and has
degree at most \(j\). At \(s=0\), the inverse different makes
all positive power traces vanish to order at least two. Newton's
identities give this order for the coefficient when \(3\nmid j\).
Applying the same argument at \(P\) to \(x/s\) bounds the degree
by \(j-2\) when \(3\nmid j\). In particular the first two
coefficients vanish. In the translated variable \(u_0\) we obtain
\begin{equation}\tag{F.8}\label{F:8}
 P_9=u_0^9+s(A_0+B_0u_0^3+a u_0^6)+s^2R_2(u_0)+O(s^3),
 \qquad \deg R_2'\le4 .
\end{equation}
Here the coefficient of \(s^2\) in degree six has zero derivative,
and \(A_0\ne0\) by the terms of order nine.
Applying \(D\) at the root gives
\((P_9)_s=((P_9)_X/s^2)sDx\).
Modulo \(s\), that is, modulo \(u_0^9\), this yields the polynomial
identity
\[
 A_0+B_0u_0^3+a u_0^6=-B R_2'(u_0)
\]
because both degrees are less than nine.
Thus \(a=0\) and \(G_0=[u_0^2]R_2=0\).
The pole of order six in \(1/s\) gives \(B_0\ne0\).
Lemma~\ref{M:polar} applied to \eqref{F:8} now gives
\(G_0^3=A_0^6(B_0/A_0)^{11}\ne0\), a contradiction.

If \(B=0\), then \(Dx=P_*x-\delta x\) is regular at \(Q\), and
so is \(D^2x\) by \eqref{F:3}. Lemma~\ref{M:single} gives
\(h^0(9P)=3\), contact order three at \(Q\), and
\[
 Dx=c_2x^2+c_1x+c_0,\qquad c_i\in F,\qquad c_2=\pm1 .
\]
In fact \(1,x,x^2\) fit the coefficients of \(Dx\) in degrees
\(0,3,6\) modulo the ninth power of a parameter. The cubic
coefficient after a second differentiation satisfies
\(2c_2^2=-1\). With \(\varepsilon=c_2\), the space
\(\langle1,x\rangle_F\) is stable under \(D-\varepsilon x\).
Equation~\eqref{F:7} makes it stable also under
\(\delta-\varepsilon(y+L)\), contrary to Lemma~\ref{F:rank}.

\subsection{Proportional directions and the horizontal equation}
\label{F:horizontal}

We are left with \(g_0=-\lambda f_0+C_1+C_2s\), where
\(\lambda\in K^\times,\ C_1,C_2\in K\). Put \(w=\lambda v\),
\(f=f_0-C_1/\lambda\) and \(r=C_1/\lambda-C_2\). Then
\begin{equation}\tag{F.9}\label{F:9}
 x=(1+w)f+r,\qquad y=-wf+C_2 .
\end{equation}
Equation~\eqref{F:4} fixes the ratio of the two directions, so
\(\tau\lambda=\lambda\). The value of \(x\) on the entire fibre
\(w=-1\) is \(r\). Thus \(\tau r=\epsilon r+j\) and
\(\tau f=\epsilon f\). Put \(a_0=\delta\lambda/\lambda\),
\(c=r-r^3+b^3\). Since \(\delta c=\delta r\), closedness gives
\begin{equation}\tag{F.10}\label{F:10}
 (1+w)\delta f+w Df+(a_0+1)wf=DL-\delta c .
\end{equation}
The derivation \(\Theta=\delta+wD/(1+w)\) preserves
\(\langle1,f\rangle_F=\langle1,x\rangle_F\).
Its third iterate minus itself is a derivation killing \(K\),
hence a base multiple of \(D\) by separability. If the multiple
were nonzero, the same plane would be stable under \(D\) and would
contain \(x^3\) by \eqref{F:3}, against the degree of \(x\).
Therefore \(\Theta^3=\Theta\). With \(l=1+w\),
\[
 \Theta l=(a_0+1)l-(a_0+2)+l^{-1},\qquad
 \Theta^2 l=-l^{-3}+(a_0+2)l^{-2}+O(l^{-1}).
\]
The coefficient of \(l^{-4}\) in \(\Theta^3l\) must vanish.
Thus \(a_0=1\), or \(\lambda/t\in K^{\times3}\).

At \(w=-1\), \(D^2((1+w)f)=Df-f\), so \eqref{F:3} gives
\(Df-f=c\) on this fibre. Substitution in \eqref{F:10} yields
\begin{equation}\tag{F.11}\label{F:11}
                  \delta c-c=A\lambda-B/\lambda .
\end{equation}
Set \(g=f+c,\ F_1=(Df-f-c)/(1+w)\). The numerator vanishes on
the entire \'etale fibre, so \(F_1\) is regular there. Equations
\eqref{F:3} and \eqref{F:10} give
\[
 Dg=g+(1+w)F_1,\qquad DF_1=-F_1-(1+w)f^3,\qquad
 \delta g=-wF_1+A\lambda(1-1/w).
\]
Choose \(l_0\) with \(\delta l_0=A\) by setting the first component
in \(K=K^3\oplus tK^3\oplus t^2K^3\) to zero. This gives
\(\tau l_0=\epsilon l_0\). Introduce
\begin{equation}\tag{F.12}\label{F:12}
 \begin{gathered}
 Z=v/(1-w),\qquad S=Z+\lambda Z^2,\qquad W=(1-\lambda Z)^3,\\
 X=Zg+l_0,\qquad Y_1=Z^2 F_1+l_0 S .
 \end{gathered}
\end{equation}
Call an element horizontal if \(\Theta\) kills it. Since
\(\Theta Z=-wZ/(1+w)\), we get \(\Theta(Zg)=-A\), so \(X\)
is horizontal, as are \(S,W\). Put
\(\mathcal D_0=S D/(1-\lambda Z)\).
The identity
\(\Theta(1-\lambda Z)/(1-\lambda Z)=-w/(1+w)^2\)
gives \([\Theta,\mathcal D_0]=0\).

To record pole bounds homogeneously, let \(L_0\) have weight one,
put \(H=L_0^3\) and set
\[
 \mathcal D(a L_0^n)=(\mathcal D_0a+nSa)L_0^{n+1}.
\]
We use the same letters for the functions in \eqref{F:12} and their
homogeneous versions, with weights \(1,2,2,3\) for \(X,Y_1,S,W\),
respectively. Using \(DZ=S\), one obtains
\begin{equation}\tag{F.13}\label{F:13}
 \begin{aligned}
 \mathcal D L_0&=S,\quad \mathcal D S=\mathcal D W=0,\quad
 \mathcal D X=Y_1,\qquad \mathcal D Y_1=M(H,W)-X^3,\\
 M(H,W)&=l_0^3 H+(c/\lambda)^3(H-W).
 \end{aligned}
\end{equation}
In particular \(Y_1\) is horizontal. Since \(f\in\mathcal L(9P)\)
and \(F_1\in\mathcal L(18P)\), the only possible poles of \(X,Y_1\)
are above \(Z=\infty\), of orders at most one and two. Also \(X\)
generates the given degree-nine extension of \(K(Z)=F\).

The endpoints \(P,Q\) have \(Z=0,-1/\lambda\), respectively, and
\(W=1,-1\). Set \(M_\pm=M(1,\pm1)\). Equation~\eqref{F:11} gives
\begin{equation}\tag{F.14}\label{F:14}
 \begin{gathered}
 M_+=l_0^3,\qquad M_-=(l_0-c/\lambda)^3,\\
 \delta\sqrt[3]{M_+}=A,\qquad
 \delta\sqrt[3]{M_-}=B/\lambda^2 .
 \end{gathered}
\end{equation}
Thus \(M_+,M_-\) cannot both belong to \(K^9\). Translating \(X\)
by an element of \(K^3\) shifts both values by the same ninth power.
We will specify when the nonvanishing in \eqref{F:14} is needed.

\subsection{The polynomial of a horizontal generator}\label{F:poly}

Set
\[
 R=X^3,\qquad T=S^3=(H^2-W^2)/(-\lambda^3),\qquad
 U_*=S L_0,\quad V_*=S X .
\]
As in \eqref{M:11}, the monic characteristic polynomial has the form
\begin{equation}\tag{F.15}\label{F:15}
 \begin{aligned}
 \mathcal P={}&\mathsf A+\mathsf B U_*+\mathsf C U_*^2\\
 &+(\mathsf D+\mathsf E U_*+f_2 U_*^2)V_*
          +(\mathsf G+eU_*)V_*^2 ,
 \end{aligned}
\end{equation}
where
\[
 \begin{aligned}
 \mathsf A&=R^3+jTR+v_3(H,W),&\mathsf B&=\bar a R^2+t_1R+m_2,\\
 \mathsf C&=dR+l_1,&\mathsf D&=iT,\\
 \mathsf E&=c_1R+y_1,&\mathsf G&=\bar b R+g_1 .
 \end{aligned}
\]
Here \(t_1,l_1,y_1,g_1\) are linear forms in \(H,W\),
\(m_2,v_3\) have degrees two and three, and all scalar coefficients
are in \(K^3\). Letters in the coefficient tables are local to these
calculations.

Indeed, the \(j\)-th elementary symmetric function is a horizontal
polynomial in \(Z\) of degree at most \(j\). The horizontal
subring of \(K[Z]\) equals \(K^3[S]+W K^3[S]\).
To see this, split a polynomial into even and odd parts for
\(Z\mapsto-1/\lambda-Z\), of the form
\(A_1(S)+(1-\lambda Z)B_1(S)\). This splitting commutes with
\(\Theta\), by \((1-\lambda Z)^2=1+\lambda S\) and
\(\Theta S=0\). Thus \(A_1\) has cube coefficients, and dividing
the odd part by \(W\) gives \(B_1(S)/(1+\lambda S)\in K^3(S)\).
A simple pole at \(-1/\lambda\) is impossible because that point
has purely inseparable degree three over \(K^3\). At the two
ends \(S=0\) the polynomial specializes to a ninth power, so the
coefficients for \(1\le j<9\) vanish there. If \(3\nmid j\),
they vanish to order at least two by the inverse different and
Newton's identities. Enumerating \(S^pW^q\) with \(q=0,1\),
\(2p+3q\le j\) under these conditions gives dimensions
\(0,0,1,1,1,4,3,4,9\) in order. This proves \eqref{F:15}.

For \(\partial=\mathcal D/S^2\) we have
\(\partial U_*=1,\ \partial V_*=Y_1/S,\ \partial^2 V_*=(M-R)/T\).
Subscripts \(U,V\) denote partial derivatives with \(R,H,W\)
fixed. Separability gives \(\mathcal P_V\ne0\) at the generic root.
Eliminating \(\partial V_*=-\mathcal P_U/\mathcal P_V\) from the
second derivative gives
\begin{equation}\tag{F.16}\label{F:16}
 \mathcal P_{UU}\mathcal P_V^2
 -2\mathcal P_{UV}\mathcal P_U\mathcal P_V
 +\mathcal P_{VV}\mathcal P_U^2
 +(M-R)\mathcal P_V^3/T=0 .
\end{equation}
Subtracting
\((\mathsf E^2-\mathsf B e-\mathsf C\mathsf G-\mathsf D f_2)
\mathcal P\) from the first three terms leaves a linear combination
of \(1,U_*^3,V_*^3\). Substitute \(U_*^3=TH,\ V_*^3=TR\).
This gives \eqref{M:12} with \(M-R\) replacing \(H-W-R\).
The resulting polynomial has degree at most five in \(R\).
At \(H=1\), \(X^3\) still has degree nine by separability, so each
coefficient vanishes. Since \(W\) is transcendental, homogeneity
gives an identity in \(R,H,W\).

\subsection{Local equations and possible orders of contact}\label{F:local}

For the next calculations the data are \eqref{F:12}--\eqref{F:13},
the pole bounds and generation assertion for \(X,Y_1\), and
\(\tau X=\epsilon X\) with \(S,W\) fixed. In particular the
calculation applies if \(M=0\). Work first with \(H=1\) at an end
\(W_*=\pm1\). Write \(\alpha=X(*)\), \(u_0=X-\alpha\),
\(\mu=\alpha^3\) and \(\eta_*=\mu-M(1,W_*)\).
Suppose \(u_0\) is a parameter. As \(W-W_*=O(S^3)\),
\[
 \mathcal P=u_0^9+S(A_0+B_0u_0^3+\bar a u_0^6)
       +S^2(M_0+J_0u_0+G_0u_0^2+\cdots)+O(S^3).
\]
Here \(A_0=\mathsf B_*,\ B_0=(\mathsf B_R)_*,\
G_0=\mathsf G_*,\ J_0=\mathsf E_*-\alpha G_0\).
The order-nine term gives \(A_0\ne0\), and the different exponent
18 gives \(J_0\ne0\). The pole of order six gives \(B_0\ne0\).
Indeed \(1/S=s+\lambda+\lambda^2v\), so \(S\) is a base parameter
at each end and the completed extensions retain the given jumps.
For \(x_*=B_0/A_0\), Lemma~\ref{M:polar} gives
\begin{equation}\tag{F.17}\label{F:17}
 J_0^3=A_0^6x_*^{10},\qquad
 G_0^3=A_0^6x_*^{11}+\bar a A_0^5x_*^9 .
\end{equation}
One can also obtain these equations from \cite[Lemma~10.6,
(10.11)--(10.14)]{Hao}. Dividing by \(S\) and substituting once,
the three polar coefficients of \(1/S\) are
\((-A_0,-B_0,-\bar a)\), and the coefficients of \(u_0,u_0^2\)
are \(J_0/A_0,G_0/A_0\). Thus the two derivative data in that
lemma are \(A_0/J_0,G_0/J_0\). This argument also applies to
\eqref{F:8} with \(s\) as parameter.

The derivation \(\mathcal D_0\) is regular on the local ring at
the end under consideration. The factor \(1-\lambda Z\) is a unit
there and the order-nine zero of \(S\) cancels the pole of \(D\)
on a parameter. This assertion is local, since
\(\mathcal D_0 Z=S^2/(1-\lambda Z)\) has a pole at \(w=-1\).
It preserves \((u_0^9)\), and modulo this ideal
\[
 \mathcal D_0X=Y_1,\qquad
 \mathcal D_0Y_1=-\eta_*-u_0^3,\qquad
 Y_1=-\frac{\mathsf B}{\mathsf E-X\mathsf G}.
\]
The first two equations follow by subtracting \(SX,2SY_1\)
from the homogeneous derivatives. The third is the first derivative
of \eqref{F:15}, whose denominator here has constant term \(J_0\).
Set \(k_0=J_0/A_0,\ y_0=G_0/A_0,\ T_*=u_0^3\).
Differentiating the third equation in this ring gives
\[
 (1+x_*T_*+(\bar a/A_0)T_*^2)^2(y_0+(\bar b/A_0)T_*)
 \equiv-(\eta_*+T_*)(k_0^3-y_0^3 T_*)\pmod{T_*^3}.
\]
Consequently
\[
 \begin{gathered}
 y_0=-\eta_* k_0^3,\qquad
 \bar b/A_0=y_0x_*-k_0^3+\eta_* y_0^3,\\
 y_0(x_*^2-\bar a/A_0)-(\bar b/A_0)x_*=y_0^3 .
 \end{gathered}
\]
If \(\eta_*=0\), the last two identities force both
\(\bar b/A_0=-k_0^3\) and \(\bar b=0\), impossible.
With \(s_0=\eta_*^3 k_0^6\), these equations and \eqref{F:17} give
\[
 \eta_*\bar a/A_0+(1+\eta_*x_*)s_0=-x_*,
 \qquad \bar a/A_0+x_*s_0=-x_*^2.
\]
Thus \(s_0=x_*(\eta_*x_*-1)\) and
\(\bar a/A_0=-\eta_*x_*^3\).

Define
\[
 p=(\eta_*x_*)^{-1},\qquad z=k_0^3/(p x_*^2),\qquad
 T_0=p^2+1,\quad Z_0=p^2-z^2 .
\]
Substitution gives
\begin{equation}\tag{F.18}\label{F:18}
 \begin{gathered}
 p=1-z^2,\quad A_0^3=pz/x_*^8,\quad G_0/A_0=-x_* z,\\
 \bar a/A_0=-x_*^2/p,\qquad \bar b/A_0=-x_*^2zT_0/p .
 \end{gathered}
\end{equation}
Under \(\tau\) the quantities \(\alpha,\eta_*,A_0,x_*,z\)
transform by \(\epsilon\), by comparison in the monic polynomial
and in \eqref{F:13}. In particular \(p,z^2\in\FF_3(u)\).
Neither \(T_0\) nor \(Z_0=1+z^4\) can vanish, since \(-1\)
is not a square in \(\FF_3(u)\). At any end where \(u_0\) is a
parameter we therefore have
\begin{equation}\tag{F.19}\label{F:19}
 \bar b\ne0,\qquad
 (\bar a/\bar b)^2-1=pZ_0^2/(z^2T_0^2)\ne0 .
\end{equation}

Now allow any contact order \(j_*=\ord_*(X-\alpha)\).
It lies between one and eight, since otherwise division by
\(Z-Z(*)\) gives a globally regular function, contradicting generation.
The nonzero function \(\mathcal J=\mathcal P_X/S^2\) has pole
divisor of degree at most 36 by \eqref{F:15}. In the geometric
normal closure choose a parameter \(\zeta\) whose square is a
parameter of the sheet. The eight differences in \(\mathcal P_X\)
come from six elements of lower jump one and two of jump seven.
For \(j_*\ge3\), a difference at jump \(k'\) has order at least
\(\min(6+3k',8+k')\), since the change in \(\zeta^6\) is a cube.
Thus \(\ord_*\mathcal J\ge(6\cdot9+2\cdot15)/2-18=24\).
This cannot occur at both ends.

For \(j_*=2\) each difference has order exactly \(4+k'\), so
\(\ord_*\mathcal J=8\). Modulo \(S\),
\(\mathcal J=\mathsf E-X\mathsf G\) with \(W=W_*\). Its coefficient
of degree four in \(X-\alpha\) must be nonzero, giving
\(\bar b\ne0\). Together with \eqref{F:19} this proves
\(\bar b\ne0\) in all cases. If either contact order were at least
three, \(\Tr((X-\alpha)^4)\) would vanish to order at least three
by the inverse different, whereas Newton's identities give
\(-\bar b S^2\). Both contact orders thus belong to \(\{1,2\}\).

\subsection{Coefficient identities and the trace common to both ends}
\label{F:coefficients}

Replace \(X\) by \(X-(c_1/\bar b)L_0\), and \(Y_1\) by
\(Y_1-(c_1/\bar b)S\). Write
\(\theta=M-(c_1/\bar b)^3H\). The coefficient of \(R\) in
\(\mathsf E\) is now zero. The derivatives in \eqref{F:14}
are unchanged. We allow a further scaling of \(X,S,Y_1,\mathcal D\)
by \(\gamma,\gamma,\gamma^2,\gamma\), respectively. We take either
\(\gamma=1\) or \(\gamma^2\bar b=1\). The latter requires at most
a separable quadratic extension \(K'=K(\gamma)\), and then
\(\gamma=\gamma^3\bar b\in(K')^3\).

For the coefficient calculation only, put \(a=\gamma^2\bar a\)
and \(b=\gamma^2\bar b\), using \(b\) here for the coefficient of
the polynomial. Introduce \(g\) by \(\mathsf G=b(R+g)\), and write
\begin{equation}\tag{F.20}\label{F:20}
 \begin{gathered}
 R=X^3,\quad r=R+g,\quad n=g+\gamma^3\theta,\qquad
 T=S^3=(H^2-W^2)/Q_0,\quad Q_0=-\lambda^3/\gamma^3,\\
 \mathsf A=r^3+jTr+v_3,\qquad
 \mathsf B=a r^2+t_1 r+m,\qquad \mathsf C=d r+l,\\
 \mathsf D=i T,\qquad \mathsf E=y,\qquad
 \mathsf G=b r,\qquad f_2=f .
 \end{gathered}
\end{equation}
Here \(g,n,t_1,y,l\) are linear in \(H,W\), and \(m,v_3\)
are homogeneous of degrees two and three.
For \(\mathsf L=\mathsf E^2-\mathsf B e-\mathsf C\mathsf G-
\mathsf D f\), the polynomial identity from \eqref{F:16} is
\[
 \begin{aligned}
 0={}&-\mathsf L\mathsf A-\mathsf B^2\mathsf G
       +\mathsf B\mathsf D\mathsf E-\mathsf C\mathsf D^2\\
 &+TH(-\mathsf B f^2-\mathsf C^2 e+\mathsf C\mathsf E f)\\
 &+T(r-g)(-\mathsf D e^2+\mathsf E\mathsf G e-f\mathsf G^2)\\
 &+(n-r)\{i^3T^2+\mathsf E^3H+f^3TH^2
            -(\mathsf G^3+e^3TH)(r-g)\}.
 \end{aligned}
\]
In particular the new term of \eqref{F:13} enters only through
\(n-r\). Taking the coefficients of \(r^5,r^4\) gives
\begin{equation}\tag{F.21}\label{F:21}
 ae+bd=a^2 b-b^3=:L_2,\qquad
 b l=b^3(n+g)-(ab+e)t_1 .
\end{equation}
With \(D_*=b l+e t_1\), the coefficients of \(r^3,r^2,r,1\)
give, in that order,
\begin{equation}\tag{F.22}\label{F:22}
 \begin{aligned}
 0={}&(ab+e)m+b^3ng-bt_1^2-y^2+T(L_2j-b^2 f+i f),\\
 0={}&L_2 v_3+b t_1 m+T\{H(-a f^2-d^2 e+e^3)\\
 &\hspace{23mm}{}+a i y+b^2 f g+b e y+jD_*\},\\
 0={}&-H y^3-bm^2+D_*v_3\\
 &+T\{-H^2 f^3+H(d e l+d f y-e^3(n+g)-t_1 f^2)\\
 &\hspace{16mm}{}-b e y g+j(e m-y^2)+t_1 i y\}\\
 &+T^2(-d i^2-e^2 i+j i f-i^3),\\
 0={}&H n y^3+(e m-y^2)v_3\\
 &+T\{H^2 f^3n+H(e^3ng-e l^2-f^2m+f y l)+i f v_3+i m y\}\\
 &+T^2(e^2 i g+i^3n-i^2 l).
 \end{aligned}
\end{equation}

In the chart \(H=1\) we also have
\begin{equation}\tag{F.23}\label{F:23}
       \frac{b}{S^2}\Tr(X^2Y_1^2)=\rho_0+\rho_1 S .
\end{equation}
In fact the numerator has degree at most six in \(Z\) and vanishes
twice at each end. Its quotient by \(S^2\) is horizontal of degree
at most two, which proves the assertion by the horizontal subring
calculation. In particular both ends use the same \(\rho_0\).

For the coefficient extraction put
\[
 \begin{aligned}
 M_1&=b r+e S,\qquad J=y+f S+i S^2-X M_1,\\
 U_1&=\mathsf B-\mathsf C S+(y-f S)S X+e S^2 X^2 .
 \end{aligned}
\]
Then \(J=\mathcal P_X/S^2,\ JY_1=-U_1\).
Trace duality in the separable power basis gives
\([X^8](J h\bmod\mathcal P)=\Tr(h)/S^2\).
For \(K_2=JY_1^2\bmod\mathcal P\) the coefficients of
\(X^8,X^7,X^6\) are
\(-b,0,(\rho_0+\rho_1 S)/b\), respectively.
Indeed the coefficients of \(X^8,X^7\) in \(\mathcal P\)
vanish, so the next two extractions use \(Xh,X^2h\).
Twice differentiating \(\Tr X^2=0\) gives
\(\Tr Y_1^2=\Tr X^4=-b S^2\). The third elementary symmetric
function is \(-a S L_0\), whose derivative gives
\(\Tr(X^2Y_1)=-aS^2\). Differentiating again and using
\(\Tr X^5=0\) after translation gives \(\Tr(XY_1^2)=0\).
All terms involving \(\gamma^3\theta\) multiply vanishing traces.

The second derivative identity before clearing \(J\) gives
\[
 \begin{aligned}
 M_1 K_2={}&-(\mathsf C+f S X)S^2 J+(y-f S-e S X)S U_1\\
            &+(n-r)J^2+(\rho_0+\rho_1 S)\mathcal P .
 \end{aligned}
\]
Indeed the congruence modulo \(\mathcal P\) determines the first
three summands, whose combined coefficients in degrees \(11,10,9\)
are \(-b^2,0,0\). The top three coefficients of \(K_2\) give the
displayed multiple of \(\mathcal P\).
Reduce modulo \(M_1\), so \(r=-eS/b,\ X^3=-g-eS/b\).
Taking the coefficient of \(X\) in the remainder and dividing by
\(S^2\) gives
\[
 e(\mathsf B-\mathsf C S)|_{r=-eS/b}
  =(y-fS)^2+(\rho_0+(\rho_1-f)S)(y+f S+iS^2).
\]
We may compare \(1,S,S^2\) over \(K'(W)\), since
\(S^3=(1-W^2)/Q_0\) is a noncube there.
When \(b=1\), put \(L=a^2-1\). Using \eqref{F:21} and restoring
homogeneity gives
\begin{equation}\tag{F.24}\label{F:24}
 \begin{gathered}
 e m=y(y+\rho_0H)+(\rho_1-f)i T,\qquad
 -e(n+g-a t_1)=\rho_1y+\rho_0 f H,\\
                    e^2L=\rho_0 i+\rho_1 f .
 \end{gathered}
\end{equation}
Without the scaling we still have \(e m_*=y_*(y_*+\rho_0)\),
where a star denotes evaluation at \(H=1,\ W=\pm1\).

At an end of contact one put \(\Delta=r_*\).
Then \(v_{3*}=-\Delta^3\) and
\begin{equation}\tag{F.25}\label{F:25}
                     \rho_0=n_*y_*^2/\Delta^3 .
\end{equation}
To include \(y_*=0\), observe that \(b\Delta\ne0\) by
\eqref{F:18}. In the local ring modulo \(S\), the element \(J\)
is a unit and \(b r\,\mathsf B^2=(n_*-r)J^3\) by the polynomial
identity. Since \(u_0=X-X(*)\) is a parameter, the local power
basis is integral and the fibre ring has \(u_0^9=0\). Hence
\[
 \rho_0=[u_0^8]\frac{(n_*-r)X^2(y_*-brX)^2}{r}
       =\frac{n_* y_*^2}{\Delta^3}.
\]
Here \(r=\Delta+u_0^3\), and the terms with \(X^3,X^4\) make no
contribution in degree eight.

\subsection{Contact of order two}\label{F:second}

Take \(\gamma=1\). At an end of contact two, the order of
\(\mathcal J\) is eight. In
\[
 \mathcal J\equiv y_*-b(X^3+g_*)X\pmod S
\]
expand in \(X-X(*)\). The term of degree three has order six if
its coefficient is nonzero. Vanishing through degree three gives
\(X(*)=0,\ g_*=y_*=0\). Over geometric constants choose a parameter
\(\pi\) with \(X=\pi^2\). We have \(v_{3*}=0\). In \eqref{F:15}
the terms of orders nine and fifteen give \(m_*=(t_1)_*=0\).
Put \(N=n_*=\theta_*\), so \(l_*=b^2N\) by \eqref{F:21}.
Writing
\[
 1/S=A'\pi^{-9}+B'\pi^{-6}+C'\pi^{-3}+c_0+c_1\pi+c_2\pi^2+\cdots ,
\]
divide \(\mathcal P\) by \(S^2\). Modulo \(\pi^{12}\) the result is
\[
 0\equiv \pi^{18}/S^2+a\pi^{12}/S+l_*+d\pi^6+b\pi^{10}
                    +S(\text{constant}+f\pi^2) .
\]
The coefficients in orders \(0,3,6,10,11\) give
\[
 (A')^2=-b^2N,\qquad B'=a,\qquad A'C'=d-a^2,\qquad
 c_1=b/A',\qquad c_2=f/(A')^2 .
\]
In particular \(aN\ne0\). The principal part calculation following
\eqref{F:17} permits the substitution
\[
 (A_0,B_0,\bar a,J_0,G_0)=(-A',-B',-C',-A'c_1,-A'c_2).
\]
The two polar equations then yield
\[
 b^7N^2=-a^{10},\qquad f^3=-d b^5N/a .
\]
The last equation of \eqref{F:22}, divided by \(T\) and evaluated
at the end, gives \(f^3=b^4Ne\). Indeed \(m,v_3,y,g\) all vanish
there and \(l_*=b^2N\). Hence \(bd+ae=0\), so
\(a^2=b^2\) by \eqref{F:21}. This contradicts \eqref{F:19} if the
other end has contact one.

If both contacts are two, both values satisfy \(N^2=-b^3\in K^9\)
because \(b\in K^3\). Thus \(N\in K^9\) at each end.
The translation of \(X\) changed the two values of \(M\) by a
ninth power. We conclude \(M_\pm\in K^9\), contradicting
\eqref{F:14}. Only this last exclusion uses the nonvanishing of
one of the two derivatives in \eqref{F:14}.

\subsection{Comparing two ends of contact one}\label{F:compare}

At each end retain the unscaled local data of \eqref{F:18} and put
\(\Delta_0=p/(x_* T_0)\). In the translated and scaled coefficients
the relations are
\begin{equation}\tag{F.26}\label{F:26}
 \begin{aligned}
 \bar a/\bar b&=1/(z T_0),&
 \bar b^3&=-z^4 T_0^3/(p^2 x_*^2),\\
 \Delta&=\gamma^3\Delta_0,& n_*&=-\gamma^3/(p x_* T_0),\\
 (t_1)_*&=-\gamma^5\bar b\,\frac{p^3}{x_* z T_0^2},&
 m_*&=-\gamma^8\bar b\,\frac{p Z_0^2}{x_*^2 z T_0^3},\\
 y_*^3&=\gamma^{18}\bar b^3\Delta_0^3
          \left(\theta_*-\frac{Z_0}{p x_* z^2}\right),&
 g_*&=n_*-\gamma^3\theta_* .
 \end{aligned}
\end{equation}
Indeed before scaling one has \(\bar b\Delta_0=G_0\) and
\(\Delta_0-n_*=\eta_*\).
The value and first derivative of \(\mathsf B\) give
\((t_1)_*=A_0x_*+\bar a\Delta_0\) and
\(m_*=A_0-A_0x_*\Delta_0+\bar a\Delta_0^2\).
Also \(y_*=J_0+(\alpha-c_1/\bar b)G_0\) and
\(J_0^3/G_0^3=-p/(x_*z^2)\). The three coefficients
\((t_1)_*,m_*,y_*\) acquire factors \(\gamma^5,\gamma^8,\gamma^6\),
respectively. This proves the table for arbitrary \(\theta_*\).

First take \(\gamma=1\). The value \(zT_0=z^5+z^3-z\) is common
to both ends. If \(z_+\ne z_-\), division of the difference by
\(z_+-z_-\) gives
\[
 \prod_{\beta^2+\beta-1=0}
     \big(z_+^2+z_-^2-\beta(z_+z_-+1)\big)=0 .
\]
Constant Frobenius exchanges the factors, since \(z_+,z_-\)
transform by the same sign. Both vanish. Subtracting gives
\(z_+z_-=-1\), and then \(z_+^4=-1\), contrary to \(Z_0\ne0\).
Thus \(z_+=z_-=z\), and \eqref{F:26} gives \(x_-=\pm x_+\)
for the two local ratios \(x_*\).

In either case \(m_*\) and \(n_*/\Delta^3\) take the same nonzero
values at the two ends. Equation~\eqref{F:25} identifies \(y_*^2\)
at the two ends, and the last equation of \eqref{F:22} gives
\[
                    e m_*=y_*^2+n_* y_*^3/\Delta^3 .
\]
Hence \(y_*^3\) also has the same value at both ends and \(y=YH\)
for a scalar \(Y\). The first equation of \eqref{F:22} identifies
\(n_*g_*\) at the ends. Thus \(g_*\) and \(n_*\) vary by the same
sign.

\subsection{Elimination for opposite local ratios}\label{F:opposite}

Suppose \(x_-=-x_+\). Take \(\gamma^2\bar b=1\) and
\(L=a^2-1\ne0\). Write
\[
 N=n_+,\quad G_c=g_+,\quad t_c=(t_1)_+,\quad M_c=m_+,\quad
 V=v_{3+},\qquad o=N+G_c-a t_c .
\]
Interpolation at the two ends and \eqref{F:21} give
\[
 \begin{aligned}
 n&=NW,\qquad g=G_cW,\qquad t_1=t_cW,\qquad l=(o-e t_c)W,\\
 m&=M_cW^2+\mu T,\qquad v_3=VW^3+(\nu W+\sigma H)T .
 \end{aligned}
\]
Equations \eqref{F:21}--\eqref{F:26} imply
\begin{equation}\tag{F.27}\label{F:27}
 \begin{gathered}
 a=1/(zT_0),\qquad N^2=-1/(z^4 T_0^5),\\
 t_c=N p^4 a,\qquad M_c=-N^2p^3 Z_0^2 a,\qquad V=N^3 p^6,\\
 L V+t_c M_c=0,\qquad (a+e)M_c+N G_c-t_c^2=Y^2,\\
 o V=Y^3+M_c^2,\quad \rho_0=-N Y^2/V,\quad e M_c=Y(Y+\rho_0),\\
 e o=0,\qquad \rho_1Y+\rho_0 f=0,\qquad e^2 L=\rho_0 i+\rho_1 f .
 \end{gathered}
\end{equation}
For instance, the first two terms of the last line are the
\(W,H\) coefficients of the middle equation in \eqref{F:24}.
Here \(G_c\) is an unknown. In comparing further coefficients we
reduce \(H^2=W^2+Q_0 T\) and separate \(1,H\).

Two of the cases will use the same specialization. If \(z\) is
constant, \(z^2\in\FF_3^\times\) and \(p\ne0\) force \(z^2=-1\).
Otherwise use a place of \(k(z,N)\) above \(z=\alpha\) with
\(\alpha^2=-1\). By \eqref{F:27}, \(N\) is a unit there. The
residue data in either case are
\[
 a=\alpha,\qquad L=1,\qquad N=\pm1,\qquad
 t_c=\alpha N,\qquad M_c=\alpha,\qquad V=N .
\]
We will specialize only identities over \(k(z,N)\).

\proofpart{The case \(e\ne0\)}
Equation~\eqref{F:27} gives \(Y\ne0,\ o=0,\ G_c=a t_c-N\),
and \(Y^3=-M_c^2\). In the third equation of \eqref{F:22}
the coefficient of \(HWT\) gives
\[
 -d e^2t_c-e^3(N+G_c)-t_c f^2-eYG_c+t_ciY=0 .
\]
Put \(I=e^2L/\rho_0\). The last line of \eqref{F:27} gives
\(i=I+f^2/Y\). Since \(d=L-ae\), the preceding equation becomes
\(t_c IY=e^2L t_c+eY G_c\). With \(r_1=\rho_0/Y=-NY/V\),
substitute \(e=Y^2(1+r_1)/M_c\) and \(LV=-t_cM_c\) to obtain
\[
 r_1^2=1-\frac{NG_c}{t_c^2},\qquad
 r_1^3=\frac{N^3 M_c^2}{V^3}.
\]
Cubing the first right side and squaring the second gives an
identity over \(k(z,N)\). At \(z=\alpha\), \(G_c=N\), and both
right sides before taking powers are \(-1\). Their indicated
powers differ, a contradiction.

\proofpart{The case \(e=0,\ Y\ne0\)}
Now \(\rho_0=-Y,\ Y=V/N,\ \rho_1=f,\ i=f^2/Y\).
Put \(s_1=f/Y,\ A_1=Q_0-s_1^3\). The coefficients are horizontal,
so \(s_1\in(K')^3\). Since \(\gamma\in(K')^3\) and
\(\lambda/t\in K^{\times3}\), we have
\(Q_0=-\lambda^3/\gamma^3\notin(K')^9\) by separability.
Thus \(A_1\ne0\). This argument imposes no ninth-power condition
on \(z\) or \(N\).

In the first two equations of \eqref{F:22} the coefficients of
\(T,WT,HT\) give
\[
 Lj=Y^2A_1+Ys_1-a\mu,\qquad
 L\nu+t_c\mu+Ys_1G_c+jo=0,\qquad \sigma=0 .
\]
The coefficient of \(W^3T\) in the last equation gives
\(\nu=V A_1+s_1o\). In the third equation the coefficients of
\(W^2T,T^2\) give
\[
 \begin{aligned}
 Y^2j&=(Y^3+oV)A_1+M_c\mu+(o^2+LY^2)s_1,\\
 \mu^2&=-Y^3A_1^2+Y^2A_1(Ls_1-j).
 \end{aligned}
\]
In the second line we used \(Q_0^2+Q_0s_1^3+s_1^6=A_1^2\).
Hence \(U=\mu/A_1,\ J=j/A_1,\ R=s_1/A_1\) satisfy
\[
 \begin{aligned}
 aU+LJ-YR&=Y^2,\\
 t_c U+oJ+(Lo+Y G_c)R&=-L V,\\
 -M_c U+Y^2 J-(o^2+L Y^2)R&=Y^3+o V,\\
 U^2&=-Y^3+Y^2(L R-J).
 \end{aligned}
\]
Here \(Y=V/N,\ o=(Y^3+M_c^2)/V,\ G_c=o-N+a t_c\) belong to
\(k(z,N)\). At \(z=\alpha\) they have values \(1,0,N\).
After dividing the second row by \(N\), the linear equations become
\[
 \alpha U+J-R=1,\qquad \alpha U+R=-1,\qquad
 -\alpha U+J-R=1 .
\]
They have unique solution \((0,0,-1)\). Hence the determinant is
a unit at the chosen place, and Cramer's rule puts \(U,J,R\) in
\(k(z,N)\), regular there with those residues. The last equation
then says \(0=-1-1\), a contradiction.

\proofpart{The case \(e=Y=0\)}
If \(f\ne0\), the last and first equations in \eqref{F:24} give
\(\rho_1=i=0\), and the last equation of \eqref{F:22} gives
\(m=f H n\). This conflicts with the common nonzero value \(M_c\)
of \(m\) at the two ends. Thus \(f=0\). We have \(l=oW\), and
\eqref{F:22} reduces to
\[
 \begin{aligned}
 0&=a m+n g-t_1^2+L j T,&
 0&=L v_3+t_1 m+j l T,\\
 0&=-m^2+l v_3-i^2(L+i) T^2,&
 0&=i^2(i n-l)T^2 .
 \end{aligned}
\]
Together with \eqref{F:27} this gives
\[
 \begin{gathered}
 o=-L M_c/t_c,\qquad i^2(iN-o)=0,\qquad L j=-a\mu,\quad \sigma=0,\\
 L\nu=-t_c\mu-j o,\qquad \mu^2=-i^2(L+i),\qquad M_c\mu+o\nu=0 .
 \end{gathered}
\]
If \(i=0\), we have \(\mu=j=\nu=0\).
In the chart \(H=1\), the remainder of \(\mathcal P\) modulo
\(r=X^3+G_cW\) is
\[
                oW(S+t_cW/L)^2 .
\]
Both \(o\) and \(t_c/L\) are nonzero. The expression in parentheses
is cubic in \(Z\) with derivative \(\gamma(1-\lambda Z)\).
Its roots are simple and avoid \(W=0\) and the two ends.
At any such geometric root the value \(X^3=-G_c W\) occurs on
a sheet of the given \'etale cover, since \(\mathcal P\) is the
characteristic polynomial on the fibre. On this sheet \(r\)
vanishes to order at least three, being a cube over geometric
constants. The remainder has order exactly two, which is impossible.

If \(i\ne0\), then \(o=iN\). Eliminating \(j,\nu\) gives
\[
           (L^2 M_c-Lt_c o+a o^2)\mu=0 .
\]
For \(\mu\ne0\), substituting \(o=-L M_c/t_c\) gives
\(t_c^2=aM_c\), and \eqref{F:27} gives \(G_c=0\).
Comparing the two expressions for \(o\) now yields \(t_c=aN\)
and \(i=-L\), contradicting \(\mu^2\ne0\). For \(\mu=0\)
we have \(i=-L,\ M_c=Nt_c,\ G_c=-a^2N+a t_c\).
The third line of \eqref{F:27} gives \((t_c-a N)^2=0\), so
again \(t_c=aN\) and \(G_c=0\).

The only remaining possibility thus has \(g=0,\ n=NW,\ N\ne0\).
Since \(t_c=Np^4a\), we have \(p^4=1\). As
\(p\in\FF_3(u)\) and \(p\ne1\), we obtain \(p=-1,\ z^2=-1\).
Now \(N^2\) is constant and
\(\theta_\pm=\pm N/\gamma^3\in(K')^9\).
Separability gives \(M_\pm\in K^9\), contrary to \eqref{F:14}.
For later use, when \(\theta=\theta_0 H\) the possibility
\(g=0,\ n=NW\) already contradicts \(n-g=\gamma^3\theta\).

\subsection{Equal local ratios and the involution}\label{F:equal}

We now have \(x_-=x_+\). Return to \(\gamma=1\).
Equation~\eqref{F:26} and equality of \(y_+,y_-\) imply
\(\theta_+=\theta_-\). Hence \(c=0\) in \eqref{F:13}.
In the original notation of \eqref{F:9} we have \(r^3-r=b^3\),
so \(b=(r-b)^3-(r-b)\). A rational Artin--Schreier difference
which is a polynomial supported in positive degrees prime to three
is zero, by looking first at finite poles and then at infinity.
It follows that \(b=0,\ r\in\FF_3\). We can subtract \(r\ell\)
from \(\xi\) on the generic curve while preserving \eqref{F:1}.
Equation~\eqref{F:11} yields
\begin{equation}\tag{F.28}\label{F:28}
                       A=B/\lambda^2\ne0 .
\end{equation}

In the coefficient notation of \eqref{F:20}, the forms
\(n,g,t_1,y,l\) are all multiples of \(H\) by their endpoint
values. The quadratic \(m\) belongs to the span of \(H^2,T\).
Since \(L_2\ne0\) by \eqref{F:19}, the second equation of
\eqref{F:22} puts \(v_3\) in the span of \(H^3,HT\).
Thus at \(H=1\) every coefficient of the monic polynomial
belongs to \(K^3[S]\). The substitutions
\begin{equation}\tag{F.29}\label{F:29}
               \iota(Z)=-1/\lambda-Z,\qquad \iota(X)=X
\end{equation}
preserve this irreducible polynomial and define a \(K\)-involution
of \(K(Y)=K(Z,X)\), hence of the smooth projective curve.
They fix \(S\), negate \(W\) and send \(v\) to \(1/(\lambda^2 v)\).
The field of invariants is \(K(S,X)\), since \(Z\) satisfies a
quadratic over it and is moved. The same involution fixes \(X\)
before the translation as well.

\subsection{The two fixed fibres}\label{F:fixed}

The two fixed base points \(w=1,-1\) belong to the \'etale locus.
On either geometric fibre the induced permutation normalizes
\(G\). In fact the covering isomorphism intertwines the action of
the geometric fundamental group based there with its transform
by the base automorphism. The normalizer modulo \(G\) has order
three. To see this, use sharp triple transitivity to fix
\(\infty,0,1\). A normalizing permutation fixing them preserves the
translation subgroup of order eight in the stabilizer of \(\infty\)
and the multiplicative subgroup of order seven fixing \(0,\infty\).
It therefore preserves addition and multiplication on \(\FF_8\).
Conversely field automorphisms normalize the group. Thus every
nonidentity involution of a fixed fibre belongs to \(G\) and fixes
exactly one point.

At \(w=1\), or \(Z=\infty\), some value of \(X/Z\) is nonzero,
since otherwise \(X\) would be regular on the projective curve.
The involution negates these values. This fibre therefore has
exactly one fixed point.

At \(w=-1\), put \(S_0=-1/\lambda\). If only one point is fixed,
the other eight are four pairs with equal \(X\)-values on each pair.
The characteristic polynomial counts all nine sheet values with
multiplicity, even if the plane equation is singular on the fibre.
In the notation of \eqref{F:20} its derivative there is
\[
 \mathcal P_X=S_0^2\{y+fS_0+iS_0^2-X[b(X^3+g)+eS_0]\},
\]
where \(b=\bar b\ne0\) and \(g,y\) are evaluated at \(H=1\).
If two different pairs share a value, or a pair shares the fixed
value, then \(\deg\gcd(\mathcal P,\mathcal P_X)>4\), since each
multiplicity \(m\) contributes at least \(m-1\). Thus there are
four distinct double roots and one simple root. The monic associate
of the derivative has the four double roots as its roots.
Its cubic coefficient vanishes, so its square has no term of
degree seven. As \(\mathcal P\) has no term of degree eight, the
simple root is zero. We have
\[
 \begin{aligned}
 \mathcal P(X,S_0)&=X(X^4+JX+K_0)^2,\\
 J&=g+eS_0/b,\qquad K_0=-(y+f S_0+i S_0^2)/b .
 \end{aligned}
\]
Comparing degrees six and five gives \(a S_0=-J,\ b S_0^2=-K_0\).
The elements \(1,S_0,S_0^2\) are independent over \(K^3\).
Consequently \(g=0,\ e=-ab,\ y=f=0,\ i=b^2\).
The unscaled endpoint identity following \eqref{F:24} gives
\(e m_*=0\), contrary to \(ab m_*\ne0\) by \eqref{F:26}.
Hence all nine points are fixed at \(w=-1\).
There are ten fixed points altogether, and the tame
Riemann--Hurwitz formula \(18=2(2g-2)+10\) gives genus three
for \(Z_c=Y/\iota\).

\subsection{The quotient projection and one fixed differential}
\label{F:quotient}

On the quotient let \(\mathfrak t=1/S=1/v+\lambda+\lambda^2v\).
The map to the \(\mathfrak t\)-line has degree nine.
The two ends give a single rational pole \(R\). Above \(w=1\)
the fixed point gives a simple zero \(O\) and the exchanged pairs
give four double zeros with reduced sum \(D_0'\).
Indeed at a fixed point the two ramification indices in the
quadratic quotient diagram cancel, and an exchanged pair gives a
ramified point downstairs. Over \(w=-1\) the quotient projection
is unramified. This gives
\begin{equation}\tag{F.30}\label{F:30}
 \divi(\mathfrak t)=2D_0'+O-9R,\qquad
 \divi(d_{\Rrel}\mathfrak t)=D_0' .
\end{equation}
The points of \(D_0'\) are distinct and separable, and \(O\) is
rational by uniqueness. At the original ends both degree-two maps
have local degree one. Thus the degree-nine extension at the pole
has the original lower jumps \((1,7)\) and different exponent 18,
which accounts for the coefficient zero in the differential divisor.

The arithmetic and geometric monodromy groups of this projection
are both \(G\). Indeed the quadratic base change adjoining \(v\)
recovers the original extension, so each of the two groups contains
\(G\) as a normal subgroup of index at most two. The normalizer
quotient of order three gives equality.

The derivation \(\Theta\) kills \(\mathfrak t\), hence commutes with
\(\iota\) by separability and restricts to \(Z_c\). It is regular
there. At \(R\) use the lift to \(P\), where \(\delta\) is regular
and the zero of \(w/(1+w)\) cancels the pole of \(D\).
At each double zero one may use a square root of \(\mathfrak t\)
as parameter in the completion after separable extension of scalars.
At \(O\) use \(\mathfrak t\) itself. These parameters are killed by
\(\Theta\), which thus preserves the local rings and their maximal
ideals. Elsewhere use \'etaleness. In particular
\(\mathcal L(D_0')\) is stable and has a horizontal basis.
Indeed \(\Theta^3=\Theta\) splits the space over \(K^3\) into the
three eigenspaces for \(0,1,-1\). Multiplication by \(t,t^2\)
identifies the first with the other two, where \(t=A_PA_Q\).

Take \(X\) before translation. Since \(c=0\) and
\(D\mathfrak t=-(1+w)/Z\), we have
\[
 (x-r)\ellr=-(X-l_0)d_{\Rrel}\mathfrak t .
\]
The left side is regular and Cartier-fixed by \eqref{F:1} with
\(b=0,\ r\in\FF_3\). The right side descends to the quotient.
Pullback by a separable map is injective on relative differentials,
and a pole remains a pole under tame quadratic pullback.
Writing \(F_0=X-l_0\) and \(\partial\) for the relative derivation
with \(\partial\mathfrak t=1\), we obtain
\begin{equation}\tag{F.31}\label{F:31}
 F_0\in\mathcal L(D_0'),\qquad
 -\partial^2 F_0=F_0^3,\qquad \Theta F_0=-A\ne0 .
\end{equation}
Indeed over geometric constants write
\(F_0=e_0^3+e_1^3\mathfrak t+e_2^3\mathfrak t^2\).
Cartier fixedness gives \(e_2=F_0\), which is the middle equation.
The last assertion follows from \eqref{F:28} and horizontality of \(X\).

\subsection{A constant model criterion in genus three}\label{F:criterion}

We isolate the part of the argument independent of the last
inequality in \eqref{F:31}.

\begin{proposition}\label{F:constant}
Let \(Z_c/K\) be a smooth projective geometrically integral curve
of genus three with a separable degree-nine projection \(\mathfrak t\)
satisfying \eqref{F:30}, where \(O,R\) are rational and \(D_0'\)
consists of four distinct separable points. Assume both monodromy
groups are \(G\), and the geometric inertia at the pole is dihedral
of order eighteen with lower jumps \((1,7)\).
Suppose \(t\partial_t\) on \(K\) has a regular lift \(\Theta\)
on \(Z_c\) killing \(\mathfrak t\), with \(\Theta^3=\Theta\).
If some \(0\ne F_0\in\mathcal L(D_0')\) over \(K\) satisfies
\(-\partial^2 F_0=F_0^3\), then after a finite separable extension
of \(K\) of degree prime to three the curve and a horizontal
rescaling of \(\mathfrak t\) are defined over \(k\) in horizontal
coordinates. In particular \(\Theta F_0=0\).
\end{proposition}

We prove the proposition in the remainder of this section.
On any finite separable extension \(L/K\), the horizontal scalars
are \(L^3\). The derivations \(\Theta,\partial\) commute, as one
sees on \(L(\mathfrak t)\). Replacing \(\mathfrak t\) by
\(\gamma\mathfrak t\) for \(\gamma\in L^{\times3}\) replaces
\(\partial,F_0\) by \(\partial/\gamma,F_0/\gamma\), preserving the
equation and the vanishing condition for \(\Theta F_0\).
As above the ideals of \(O\) and the four double zeros are stable,
and \(\mathcal L(D_0')\) has a horizontal basis.

First we control the field of definition of the four double zeros.
At \(\mathfrak t=0\) the inertia group is generated by an involution.
Indeed the residue fields are separable and geometrically a single
quadratic extension of the complete base field splits the fibre.
The decomposition group normalizes inertia, hence lies in the
centralizer of this involution in the arithmetic group \(G\).
A nontrivial translation on \(\PP^1(\FF_8)\) fixes just \(\infty\),
and among the affine transformations only translations commute with
it. The centralizer has order eight. Modulo inertia its order is
four, so the four double zeros split over a Galois extension
\(L_D/K\) of degree dividing four. The use of the arithmetic group
here will also allow descent of a cubic resolvent.

If a constant model in horizontal coordinates is obtained, choose
a constant basis \(e_i\) of \(\mathcal L(D_0')\) in those coordinates.
Write \(F_0=\sum b_i e_i\) after the indicated rescaling.
In the finite-dimensional \(k\)-space spanned by the \(e_i^3\)
and \(\partial^2 e_i\), extend the independent \(e_i^3\) to a
basis. Applying the corresponding dual coordinates to the equation
expresses each \(b_i^3\) as a \(k\)-linear combination of all \(b_j\).
Thus the algebra they generate is spanned by monomials with every
exponent at most two. All \(b_i\) belong to \(k\), proving
\(\Theta F_0=0\). This works for a single solution.

\proofpart{Polar equations for the projection}
We will use \cite[Lemma~10.6, (10.11)--(10.14)]{Hao}.
For a separating coordinate \(z\) such that \(q=z-z(R)\)
is a parameter at \(R\), write \(A_*,B_*,C_*\) for the coefficients
of \(q^{-9},q^{-6},q^{-3}\) in \(\mathfrak t\). Set
\(v_*=(\partial z)(R),\ j_*=(\partial^2 z)(R)/v_*^2\).
The local conditions are
\[
 B_*\ne0,\qquad
 A_*(C_*-B_*j_*^3)+B_*^2=0,\qquad B_*^{10}v_*^3+A_*^7=0 .
\]
In particular the order-six pole contributes to the transformed
order-three coefficient. Put \(T=1/\mathfrak t\).
Whenever an elimination gives
\[
 0=c_0q^9+T R_1(z)+T^2R_2(z)+O(T^3),\qquad
 R_1(z)=U_0+U_3 q^3+U_6 q^6,\quad c_0\ne0 ,
\]
we have \(U_0\ne0\) exactly when \(q\) is a parameter, by the
order of \(T\). In this case division by \(T\) and one substitution
give
\[
 (A_*,B_*,C_*)=-(U_0,U_3,U_6)/c_0,\qquad
 v_*=U_0/R_2'(z(R)),\qquad j_*=-R_2''(z(R))/R_2'(z(R)).
\]

\proofpart{The hyperelliptic case}
Over \(L_D\), the canonical divisor \(D_0'\) is the sum of two
unramified fibres of the hyperelliptic map. Choose the quotient
coordinate \(z\) with these fibres at \(0,\infty\) and \(z(O)=-1\).
Then \(\Theta z/z\) is regular everywhere and vanishes at \(O\),
so \(z\) is horizontal. Write \(p=z(R)\).
As in \cite[\S10.6]{Hao}, the trace of \(\mathfrak t\) on this
line has zero relative derivative, since \(d_{\Rrel}\mathfrak t\)
is anti-invariant. The trace vanishes to order at least two at
\(0,\infty\) and has at most a pole of order nine at \(p\).
Using its norm from \eqref{F:30} gives
\[
 (z-p)^9\mathfrak t^2+z^3(ez^3+d)\mathfrak t+bz^4(z+1)=0,\qquad
 b\ne0 .
\]
The coefficients \(e,d,b\) are horizontal. Put \(H_z=ez^3+d\).
After removing \(z^4\), the discriminant is
\(G_z=z^2H_z^2-b(z-p)^9(z+1)\).
If \(H_z(p)=0\), a square factor of degree at least six leaves
degree at most four, impossible for genus three.
Since \(G_z-(z+1)G_z'=z(1-z)H_z^2\), the only possible multiple
root is 1. Genus three forces such a root, which is double by the
second derivative. Thus \(p\ne1,\ (e+d)^2=-b(1-p^9)\).

Put \(X_*=p^3,\ W_0=eX_*+d\ne0,\ \sigma=(eX_*-d)/W_0\).
Dividing the quadratic by \(\mathfrak t^2\) gives \(U_0=X_*W_0\).
The polar equations with
\[
 (A_*,B_*,C_*)=(-X_*W_0,\sigma W_0,-e),\qquad
 v_*=\frac{W_0}{b(1-p)},\qquad j_*=\frac1{1-p}
\]
yield
\[
 \sigma^2-\sigma-1+\frac{X_*\sigma}{1-X_*}=0,\qquad
 \sigma^{10}=X_*^7(1-X_*)(b/W_0^2)^3 .
\]
In particular \(\sigma\ne0\). With
\(N=\sigma^2-\sigma-1,\ D_*=\sigma^2+\sigma-1\) we get
\(X_*=N/D_*\), where both factors are nonzero. The double root
equation gives
\(b/W_0^2=D_*^3(\sigma^2+1)^2/(\sigma^3N^2)\).
Substitution gives
\[
             \sigma^{18}+(\sigma^4+1)(\sigma^2+1)^6=0 .
\]
Thus \(\sigma,p,e/W_0,d/W_0,b/W_0^2\in k\).
The projection \(\mathfrak t/W_0\) and the curve have the required
constant model.

\subsection{The canonical plane quartic}\label{F:quartic}

In the nonhyperelliptic case take a horizontal basis \(1,x,y\)
over \(K\), with \(x,y\) vanishing at \(O\). It exists by stability
of the ideal of \(O\). These are canonical coordinates on the smooth
plane quartic, whose line at infinity cuts out \(D_0'\).
Write \(V=(x,y)^{\trans}\). The two entries of \(TV\) belong to
\(\mathcal L(3D_0')\), whose basis consists of the ten monomials
of degree at most three. Hence \(TV=\Phi(V)\) for a unique pair
of cubics with horizontal coefficients. At \(O\), one coordinate
vanishes simply and \(\Phi(0)\ne0\). Thus
\(\mathcal G=x\Phi^{(2)}-y\Phi^{(1)}\) is a nonzero equation of
the quartic, with superscripts denoting rows. If both highest forms
vanished in one direction, that direction would belong to \(D_0'\),
where one row of \(TV\) has a pole of order three. Hence they have
no common direction. The two cubics have a length-nine intersection
supported at \(R\), since any common zero lies on the quartic away
from \(O\) and must have \(T=0\). At \(R\) one coordinate is a unit
and the intersection ring is \(\cO_{Z_c,R}/(T)\).

Let \(J\) be the Jacobian matrix of \(\Phi\), and \(\Phi_i\)
its degree-\(i\) part. The adjunction differential
\(dx/(-\mathcal G_y)=dy/\mathcal G_x\) has divisor \(D_0'\).
Thus the tangent derivation
\(D_{\mathcal G}=(-\mathcal G_y,\mathcal G_x)^{\trans}\) takes
\(\mathfrak t\) to a nonzero scalar. On the curve
\(D_{\mathcal G}V=\operatorname{adj}(TI-J)V\). Differentiating
\(TV=\Phi\) gives
\(D_{\mathcal G}\mathfrak t=\det(TI-J)/T^2\), which has value one
at \(O\). Hence \(D_{\mathcal G}=\partial\) and
\(\det J=T\operatorname{tr}J\).
The degree-four part of \(\det J\) vanishes since the Jacobian of
\(\Phi_3\) kills the radial vector. The constant term of the trace
vanishes at \(O\), and its quadratic part vanishes in the four
directions of \(D_0'\) by pole orders. It follows as in
\cite[(10.18)--(10.21)]{Hao} that for a row \(\ell_*\)
\begin{equation}\tag{F.32}\label{F:32}
 \begin{gathered}
 \operatorname{tr}J=\ell_*V,\qquad
 \det J=\ell_*\Phi,\qquad
 \partial V=\Phi_3-\Phi_1+\Phi_0-(\ell_*V)V,\\
 \Phi_3=(a x^3+b y^3+d x^2y,\ c x^3+e y^3-dxy^2)^{\trans}.
 \end{gathered}
\end{equation}
The determinant identity holds as a polynomial since both sides
have degree at most three.

\proofpart{No mixed term in the leading cubics}
If \(d=0\), then \(\deg\det J\le2\), and independence of the
leading forms gives \(\ell_*=0\). Write \(\Phi_1=M_1V\).
Its matrix has zero trace and determinant, and
\(-\partial^2 V=M_1\partial V\). If \(M_1=0\), every element of
\(\mathcal L(D_0')\) has zero second derivative, contradicting
the equation for \(F_0\). Otherwise choose a horizontal basis with
\(\Phi_1=(y,0)^{\trans}\). The linear part of \(\det J=0\) makes
the \(x\)-derivative of the second quadratic zero. Its quadratic
part and the trace condition then make both diagonal derivatives
zero. Thus \(\Phi_2=(h y^2,0)^{\trans}\).

The \(x\)-coefficient of \(F_0\) in \(1,x,y\) must be nonzero,
since \(\partial^2 y=0\). Comparing \(x^3\) in
\(-\partial^2 F_0=F_0^3\) now gives \(c\ne0\). The second cubic
is a triple line over geometric constants and one can solve its
reduced equation for \(x\) in terms of \(y\). On it the first
cubic has degree three by the condition at infinity and derivative
\(1+2hy\). It cannot have a single triple root. This contradicts
support of the intersection at \(R\).

\proofpart{Normalization when \(d\ne0\)}
The normalization of \cite[\S\S10.7--10.9]{Hao} for \(d\ne0\)
uses \eqref{F:32}, smoothness, the length-nine intersection and the
polar equations. We recall the reductions to specify the field of
definition and the hypotheses. Since \(J_{\Phi_3}=dV(-y,x)\),
a horizontal linear change of determinant \(d\) makes \(d=1\).
If \(\ell_*=0\), comparing degrees three and two in \(\det J=0\)
writes \(\Phi\) as a translate of \(\Phi_3\) plus a constant vector.
If the vector is zero, the quartic is singular at the common zero.
Otherwise a nonzero row annihilating it gives a binary cubic with a
mixed term, hence at least two projective roots. In each direction
the leading vector is nonzero and proportional to the constant
vector, so scaling gives a common zero, again impossible.

A determinant-one change now makes \(\operatorname{tr}J=x\).
By \cite[(10.22)--(10.24)]{Hao}, comparing coefficients of
\(\det J=\Phi^{(1)}\), shearing \(y\) by a multiple of \(x\),
scaling \(x,T\) together and translating gives
\[
 \begin{aligned}
 \mathsf P&=a x^3+x^2y+b(y^3-y^2)+(ab-g)x-a^2b^2+g^2=T(x+g),\\
 \mathsf Q&=c x^3+a x^2+x(y-y^2)+e y^3-(ab+g)y+q_0=T(y-f).
 \end{aligned}
\]
The choice \(b=g=0\) would give \(a=0,\ \mathsf P=x^2y\)
and both components would meet \(\mathsf Q=0\) at the origin
with both gradients zero. The remaining choices are
\((b,g,a)=(0,1,0)\) and \((b,g)=(-1,0)\).
The latter has \(a\ne0\), since otherwise the two components of
\(y(x^2-y^2+y)\) give the same singularity. Only the latter
scaling can require a separable extension \(L/K\) of degree two.
Its square belongs to \(K^3\), so the scale is horizontal.
In both cases \(\partial V=(-\mathcal G_y,\mathcal G_x)^{\trans}\)
for \(\mathcal G=(x+g)\mathsf Q-(y-f)\mathsf P\) and the
rescaled projection.

In the first case, setting \(y=(x-1)/x^2\) on \(\mathsf P=0\)
gives \(x^6\mathsf Q=cx^9+(q_0+1)x^6+(e-1)x^3-e\).
Its sole root \(\zeta=x(R)\) forces \(q_0=-1,e=1,c\zeta^9=1\).
The general fibre has equation
\[
 cx^9-1+T((f+1)x^6-x^3)+T^2(x^5-x^3)+T^3(x^3+1)=0.
\]
The formula for \(y\) modulo \(T\) shows that \(x-\zeta\)
generates the maximal ideal of the length-nine fibre, so it is
a parameter. With \(X_*=\zeta^3,\ E=(f+1)X_*\), substitution
in the two polar equations gives
\[
 E^2+E-1=0,\qquad X_*(E+1)^{10}+(E-1)^4=0 .
\]
Thus \(X_*,E,c,f\in k\), giving a constant model.

In the second case put \(h=ae\). The normalization of
\(\mathsf P=0\) has one branch at its cusp
\((\theta,\theta^2)\), \(\theta^3=-a\). In the slope coordinate
\(\omega\) through the cusp, with \(L_\omega=a+\omega-\omega^3\),
the coordinates are
\(x=\theta-(\omega+\theta)^2/L_\omega\) and
\(y=\theta^2-\omega(\omega+\theta)^2/L_\omega\).
The pullback \(L_\omega^3\mathsf Q\) is a binary nonic supported
at one point, hence a scalar times a ninth power. The coefficients
at \(\omega^6,\omega^3\) are \(-c+e\theta^3+1\) and
\(-c\theta^3+q_0-\theta^3\). Their vanishing gives
\cite[(10.25)]{Hao}
\begin{equation}\tag{F.33}\label{F:33}
 \begin{aligned}
 \mathsf P&=a x^3+x^2y-y^3+y^2-a x-a^2=T x,\\
 \mathsf Q&=(1-h)x^3+a x^2+x(y-y^2)+(h/a)y^3\\
          &\hspace{18mm}{}+a y+a(1+h)=T(y-f),\qquad a\ne0 .
 \end{aligned}
\end{equation}
The auxiliary cube root is used only for this geometric computation.
If \(L/K\) is nontrivial, conjugation negates \(a,x,T\)
and preserves \(h,f,y\).

\subsection{Elimination at the rational pole with a single solution}
\label{F:pole}

For \(z=x,y\) denote by \(E_z\) the eliminant retaining \(z\).
In the other variable write
\(p=\mathsf P-Tx=\sum p_i Z^i\),
\(q=a(\mathsf Q-T(y-f))=\sum q_i Z^i\),
and \([ij]=p_iq_j-p_jq_i\).
With the convention of \cite[(10.26)]{Hao}, take
\[
 E_z=\det\begin{pmatrix}
 [10]&[20]&[30]\\
 [20]&[30]+[21]&[31]\\
 [30]&[31]&[32]
 \end{pmatrix}.
\]
The entries are the coefficients of
\((p(Z)q(Z')-p(Z')q(Z))/(Z-Z')\), so this determinant vanishes
on the curve. Put \(N=h-a^2,\ L_0=N^2-h^3\).
The terms independent of \(T\) are
\[
 [T^0]E_x=-aL_0 x^9-a^4(L_0-N),\qquad
 [T^0]E_y=aL_0 y^9-a^7(L_0+N-1).
\]
The leading coefficients are nonzero by the resultant of the
two leading forms. Write \(\zeta=x(R),\ \eta_0=y(R)\).
Since \(R\) is rational, \(\zeta,\eta_0\in L\). Differentiate
\(\zeta^9=-a^3(L_0-N)/L_0\) in \(L^3/k\), using \(a,h\in L^3\).
This gives \((N^2+h^3)dN=0\). If the factor vanishes, \(N\ne0\)
since \(L_0\ne0\), and differentiating the factor again gives
\(dN=0\). Hence \(N=\nu^3\) with \(\nu\in L^3\).
This differentiation takes place entirely in \(L^3\).
By conjugation and separability \(h,\nu,f\in K^3\).
Set \(\Delta=\nu^2-h,\ H=h+\nu^2,\ w=f-1-\nu\).
We have proved
\begin{equation}\tag{F.34}\label{F:34}
 \zeta^3=-a(\Delta-\nu)/\Delta,\qquad
 \eta_0^3=a^2(\Delta+\nu-1)/\Delta,\qquad \Delta^3=L_0\ne0 .
\end{equation}

Let \(U_z=([T]E_z)(z(R))\). For both coordinates the determinant
gives
\begin{equation}\tag{F.35}\label{F:35}
     \Delta^2 U_x=a^3wH^3,\qquad
     \Delta^2 U_y=-a^6w(H+\nu)^3 .
\end{equation}
For a direct expansion, use the coefficient of \(T\) in the
determinant, replace \(z^6,z^3\) using \eqref{F:34}, multiply by
\(\Delta^2\) and insert \(f=1+\nu+w,\ a^2=h-\nu^3\).
The second expression becomes
\(w(\nu^5+\nu^4+\nu^3 h-\nu^2 h-\nu h-h^2)^3\).
Both equalities hold also at \(H=0\).

If \(w=0\), both \(U_z\) vanish. At least one of the two coordinate
differences at the smooth affine point \(R\) is a parameter.
For this coordinate the term independent of \(T\) has exact
order nine, and \(T U_z\) is the only term that could cancel it.
Thus \(w\ne0\). This replaces the invertibility argument for two
differentials in \cite[(10.31)]{Hao}.

For completeness, the coefficient data for the next local steps
are those of \cite[(10.32)--(10.35)]{Hao}. If \(H=0\), then
\(h=\Delta=-\nu^2,\ a^2=-\nu^2(\nu+1),\ \eta_0=-(\nu+1)\).
Here \(\nu(\nu+1)\ne0\) and \eqref{F:35} permits use of \(y\).
For \(R_i=[T^i]E_y\) the three coefficients of \(R_1\) at
\(y=\eta_0\) and the derivative of \(R_2\) are
\[
 \begin{aligned}
 U_0&=\nu^5w(\nu+1)^3,\qquad U_3=\nu^5(w-\nu)(\nu+1)^2,\\
 U_6&=\nu^5(\nu+1)(\nu^2-(\nu-1)w),\\
 R_2'(y)&\equiv a\nu^6(\nu+1)^2(y+\nu-1)/\Delta
                       \pmod{(y-\eta_0)^3}.
 \end{aligned}
\]
Thus \(j_*=-1\). The first polar identity gives
\(U_0(U_6+U_3)+U_3^2=0\). Dividing by \(\nu^{10}(\nu+1)^4\)
reduces this to \(\nu^2=0\), impossible.

For \(H\ne0\) use \(x\) by \eqref{F:35}. With \(R_i=[T^i]E_x\),
\[
 \begin{aligned}
 \Delta^2 U_0&=a^3wH^3,\qquad
 \Delta U_3=a^2H^2(\Delta+\nu w),\\
 U_6&=-ah(hw-\nu\Delta),\\
 R_2'(x)&\equiv a^2H^2(\nu x-a)/\Delta
                            \pmod{(x-\zeta)^3}.
 \end{aligned}
\]
Since \((\nu\zeta-a)^3=aH^2/\Delta\), we obtain
\[
 \begin{gathered}
 A_*=a^2 w H^3/\Delta^5,\quad
 B_*=a H^2(\Delta+\nu w)/\Delta^4,\qquad
 v_*^3=a^2 w^3 H/\Delta^2,\\
 j_*=-\nu/(\nu\zeta-a),\qquad
 C_*-B_*j_*^3=H(\nu+w)/\Delta^2 .
 \end{gathered}
\]
Substituting in the two polar equations gives
\[
          \Delta^2=H w^2,\qquad
          a^2w^4\Delta^7+(\Delta+\nu w)^{10}=0 .
\]

\subsection{The four directions and their cubic resolvent}
\label{F:resolvent}

Put \(r=-\Delta/w,\ m=\nu/r\), both in \(K^3\). Here \(m\)
denotes a parameter. The preceding identities give
\begin{equation}\tag{F.36}\label{F:36}
 \begin{gathered}
 H=r^2,\qquad h=r^2(1-m^2),\qquad w=r(1+m^2),\\
 f=1+r(m-1)^2,\qquad a^2=r^2(1-m)^{10}/(1+m^2),\\
 m\big((1-m)((1-m)^2+m^8)-m^2(1+m^2)r\big)=0 .
 \end{gathered}
\end{equation}
Indeed the second polar identity yields \(a^2 w=r^3(m-1)^{10}\).
Comparing with \(a^2=h-\nu^3\) gives the last equation, including
the factor \(m\). We have \(1+m^2\ne0,\ m\ne1\).
If \(m\) is a nonzero constant then \(r\) is constant. Whenever
both are constant, \eqref{F:33} defines a constant model with
its projection. We exclude the remaining possibilities.

The highest homogeneous part of
\(\mathcal G=x\mathsf Q-(y-f)\mathsf P\) has value \(y^4\) at
\(x=0\). Thus the four directions at infinity have finite slopes
\(U=y/x\) and are exactly the four distinct roots of
\[
                U^4+(h/a)U^3+U^2-a U+1-h=0 .
\]
They are defined over \(L_D L\), of degree prime to three over
\(K\), by the decomposition group calculation above.
For roots \(u_1,\ldots,u_4\), consider the three pairings
\(B=u_i u_j+u_k u_l\). In terms of the elementary symmetric
functions \(e_j\), their polynomial is
\[
 B^3-e_2B^2+(e_1e_3-4e_4)B+4e_2e_4-e_1^2e_4-e_3^2 .
\]
Putting \(e_1=-h/a,\ e_2=1,\ e_3=a,\ e_4=1-h\) gives
\[
 (B-1)^2(B+1)=\Delta^3/a^2=-\Omega^2,\qquad
 \Omega=\frac{w^2}{(1-m)^5}\in K^\times .
\]
The second equality uses \(\Delta=-rw\) and \eqref{F:36}.
Thus \(Z=\Omega/(1-B)\) is defined and satisfies
\(Z^2=-(B+1)\), hence \(Z^3-Z=\Omega\). Taking the normalized
trace from \(L_D L\) to \(K\) yields
\begin{equation}\tag{F.37}\label{F:37}
                 z^3-z=\Omega\qquad\text{for some }z\in K .
\end{equation}

If \(m\) is nonconstant, then \eqref{F:36} gives
\[
         \Omega=\frac{((1-m)^2+m^8)^2}{m^4(1-m)^3}.
\]
In the rational function field \(k(m)\) this has a pole of order
four at \(m=0\). Hence \(k(m,z)/k(m)\) is an Artin--Schreier
extension of degree three with lower jump four and different
exponent ten there. Riemann--Hurwitz gives \(2g-2\ge-6+10\).
This contradicts \(k(m,z)\subset k(u)\) by L\"uroth's theorem,
which allows inseparability of \(k(u)/k(m)\).

\subsection{The remaining parameter and the first kernel}
\label{F:finish}

It remains to consider \(m=0\) and \(r\) nonconstant. Then
\(a^2=r^2,\ h=r^2,\ f=1+r\). As \(a=\pm r\in K^\times\),
there can be no nontrivial conjugation negating \(a\) in
\eqref{F:33}. The coordinates are defined over \(K\).
Changing the signs of \(a,x,T\) simultaneously if necessary,
take \(a=r\).

Write \(V^{[3]}\) for the column of cubes of the coordinates.
For the relative derivative \(\partial V=(-\mathcal G_y,\mathcal G_x)^{\trans}\)
one obtains
\begin{equation}\tag{F.38}\label{F:38}
 -\partial^2 V=
 r^2\begin{pmatrix}1+r&-1\\r-1&-1\end{pmatrix}V^{[3]}
   +\binom{-r^4+r^3+r^2}{-r^4-r^3-r^2}.
\end{equation}
Indeed, writing \(\mathbf b=(-\mathcal G_y,\mathcal G_x)^{\trans}\)
and adding \(J_{\mathbf b}\mathbf b\) to the right side gives
\((x,y-f-1)^{\trans}\mathcal G\) in the polynomial ring, as in
\cite[(10.30)]{Hao}. Write \(F_0=r(b_1 x+b_2 y)+b_0\) in the
rescaled coordinates, with \(b_i\in K\). It cannot be a scalar
since \(-\partial^2 F_0=F_0^3\) and \(F_0\ne0\).
Comparing the independent terms \(1,x^3,y^3\) gives
\[
 b_1^3=(1+r)b_1+(r-1)b_2,\qquad b_2^3=-b_1-b_2 .
\]
Hence \(Y=b_2\ne0\). Eliminating \(b_1=-Y^3-Y\) gives
\begin{equation}\tag{F.39}\label{F:39}
 Y^9-rY^3+Y=0,\qquad r=Y^6+Y^{-2},\qquad
 Y\in K^\times\setminus k^\times .
\end{equation}
Only the one solution over \(K\) enters this calculation.

In this case \eqref{F:37} gives \(z^3-z=r^2\).
One may also see the same obstruction directly on the fibre of
the projection. With \(s=T/r\), substitution in \(E_x/r^7\)
gives
\begin{equation}\tag{F.40}\label{F:40}
 \begin{aligned}
 0={}&x^9-sx^6-s^2 x^5+\big((r+1)s+s^2-r^2s^3\big)x^3\\
    &-\big(r s^2+(r+1)s^3\big)x^2+
        \big(s^2-(r+1)s^3+s^4\big)x\\
    &+r^3+(-r^2+r+1)s+(r-1)s^2+(r^2+1)s^3 .
 \end{aligned}
\end{equation}
Over geometric constants set \(s=q^{-2},\ Z=qx\), multiply by
\(q^9\) and reduce modulo \(q\). The polynomial becomes
\(Z(Z^8-Z^4-r^2Z^2+1)\). The nonzero squared roots satisfy
\((B^2+1)^2-r^2B=0\), a separable quartic since a common root
with its derivative would force \(B^2+1=r=0\).
Thus all nine roots are simple. They occur on the nine sheets
because \(x\) has pole degree at most four and is nonconstant,
so primitivity makes \eqref{F:40} its minimal polynomial.
The simple point \(O\) gives zero, and each double point gives
a common residue of \(Z^2=x^2/s\) on its two sheets. Hence all
four \(B\)'s are defined over \(L_D\). Setting
\(W=(B^2+1)/r\) gives \(W^2=B\) and \(W^4-rW+1=0\).
The three pairings of these four roots have polynomial
\(Z^3-Z-r^2\), again giving a solution over \(K\) by normalized
trace.

By \eqref{F:39}, subtracting the Artin--Schreier difference of
\(Y^4\) and renaming the solution gives
\begin{equation}\tag{F.41}\label{F:41}
 r^2=(Y^4)^3-Y^4+Y^{-4},\qquad z^3-z=Y^{-4},\qquad z\in K .
\end{equation}
The extension \(k(Y,z)/k(Y)\) has degree three, with a single
ramified point at \(Y=0\), of lower jump four and different exponent
ten. Hence \(2g-2=-6+10=4\), contrary to L\"uroth's theorem.
This excludes every nonconstant case. The constant models were
obtained over \(L_D\) or over an extension of degree at most two,
and the argument with the constant basis gives \(\Theta F_0=0\).
This proves Proposition~\ref{F:constant}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{F:vanishing}]
The quotient in \eqref{F:30} meets the hypotheses of
Proposition~\ref{F:constant}. Its conclusion contradicts
\(\Theta F_0=-A\ne0\) in \eqref{F:31}. Thus no nonzero class
with \((a_-,a_+)\ne(0,0)\) admits \eqref{F:1}. Theorem~\ref{M:marked}
excludes the remaining normal forms. Since \eqref{F:1} came from
a solution on \(U\), this proves the asserted injectivity on
the open surfaces.
\end{proof}

\section{The two directions of a rational three-torsion class}\label{sec:independent}

Take \(T_0\in J[3](K)\setminus\FF_3D_1\). The point \(P\) gives a
divisor representative \(A_0\) over \(K\), and we can choose
\(H\in K(Y)^\times\) with \(\divi H=3A_0\). Use the notation
\begin{equation}\tag{P.5}\label{P:5}
\begin{gathered}
 v=A_Pv_0,\qquad s=1/v,\qquad F=K(s),\qquad M=K(Y),\\
 D=v\partial_v|_t,\qquad \delta=t\partial_t|_v,\qquad
 P_*=\delta+D,\qquad Q_*=s\delta,\\
 \xi=\dlog H=x\,\dlog v+y\,\dlog t,\qquad
 f=x+y,\qquad g=sy,\qquad x=f-vg .
\end{gathered}
\end{equation}
Here \(t=A_PA_Q\) is separating. We extend derivations through
separable field extensions. The form \(\xi\) is regular as an
absolute differential on \(Y\), since the logarithmic term from
each local parameter has coefficient divisible by three.
In the expansion of \(\dlog v\) in a rational parameter at an end,
the coefficient of \(\dlog t\) is \(0\) at \(P\) and \(1\) at \(Q\),
up to terms of order at least nine. This follows from the cube
ratios in the principal parts \cite[\S6.1]{Hao}. The relative
coefficient has order nine at both ends. Thus \(\delta\) is regular
at \(P\) and \(P_*\) at \(Q\), each with pole order at most nine
on a local parameter at the other end. The factor \(s\) makes
\(Q_*\) regular at \(Q\) and allows a pole of order nine at \(P\).
Consequently \(f=\xi(P_*)\) and \(g=\xi(Q_*)\) belong to
\(\mathcal L(9P)\). Closedness and logarithmic differentiation give
\begin{equation}\tag{P.6}\label{P:6}
\begin{gathered}
 Q_*f=P_*g+g,\qquad D^2x=x-x^3,\\
 P_*^2 f=f-f^3,\qquad Q_*^2g=s^2g-g^3 .
\end{gathered}
\end{equation}
Indeed \([P_*,Q_*]=-Q_*\), and \(D^3=D\), \(P_*^3=P_*\),
\(Q_*^3=s^2Q_*\).

If \(x\in F\), it is Laurent in \(v\). A pole at either end is
impossible in \(D^2x=x-x^3\), so \(x\in\FF_3\). Injectivity of
the relative logarithm and \(d_{\Rrel}\log v=\ellr\) would give
\(T_0=xD_1\). We conclude that \(x\notin F\).
Primitivity of the nine-point action implies \(F(b)=M\) for every
\(b\in M\setminus F\).

\begin{proposition}\label{P:dependence}
The images of \(f,g\) in \(\mathcal L(9P)/\langle1,s\rangle_K\)
span a line.
\end{proposition}

They cannot both vanish by \(x\notin F\). We assume for the rest of
this section that the two images are independent. We shall first
obtain a horizontal line from the triple trace, then use the
projection of \(Y\) to compare the two ramified fibres. The argument
works for every value of \(d_K\).

\subsection{A four-dimensional space}

By Lemma~\ref{M:geometry}, \(h^0(9P)=4\). Set
\[
 \mathcal M=\langle1,f,g\rangle_F,\qquad
 \mathcal B=\mathcal L(18P)/
 \langle1,s,s^2,f,g,sf,sg\rangle_K .
\]
After subtracting multiples of \(s\) and changing basis over \(K\),
the two directions have distinct pole orders in \(1,\ldots,8\).
Thus \(1,f,g\) are independent over \(F\) by orders modulo nine.
We use \(\Tr=\Tr_{M/F}\) and write powers of a subspace for spans
of products. Recall that \(\Tr(\mathcal M^3)=0\). After removing
multiples of \(s\) the pole orders of the directions at \(P\) are
at most eight. The inverse different gives lower bounds
\(\lfloor(18-24)/9\rfloor=-1\) and \(\lfloor18/9\rfloor=2\)
on the orders of the trace of a triple product at the two ends.
This proves the assertion, including products with fewer factors.
The form \(s^{-2}\Tr(ab)\) on \(\mathcal B\) is nondegenerate
over \(K\), and \(\mathcal B\otimes_K F=\mathcal M^\perp/\mathcal M\)
has dimension three \cite[\S\S7.2--7.3]{Hao}. In particular
\(\mathcal L(18P)\cap\mathcal M\) is exactly the denominator in
the definition of \(\mathcal B\).

Write \(B\) for the matrix of this form and take the columns
\[
 Q_2=(f^2,fg,g^2),\qquad V_2=(P_* f,P_* g,Q_*g)
\]
in \(\mathcal B\). By Lemma~\ref{M:trace} the three matrices
\begin{equation}\tag{P.7}\label{P:7}
 Q_2^{\trans}B Q_2=H_4,\qquad V_2^{\trans}B Q_2,\qquad
 V_2^{\trans}B V_2=H_4+dJ_*
\end{equation}
are Hankel, where \(J_*\) is the anti-identity matrix of size three.
The short trace argument uses only \eqref{P:6}, with \(Q_*f\)
and \(P_*g\) equal in the quotient. In particular it applies to
a logarithm defined over \(K\).

Put \(U_\pm=V_2\pm Q_2\). Lemma~\ref{M:trace} also gives \(d=0\),
so \(U_+^{\trans}BU_-=0\). The two column spaces are orthogonal
in a nondegenerate space of dimension three.
Replacing \(H\) by its inverse if necessary
interchanges them up to signs, so we take \(\rank U_-\le1\).

For a \(k\)-derivation \(R\) of \(F\), put
\[
 \nabla_R=R-\xi(R)=H\circ R\circ H^{-1},\qquad
 \mathcal S=\mathcal M+\nabla_{P_*}\mathcal M+
                         \nabla_{Q_*}\mathcal M .
\]
The factors \(H,H^{-1}\) act by multiplication. This connection is
flat and satisfies \(\nabla_R^3=\nabla_{R^3}\). The image of
\(\mathcal S\) modulo \(\mathcal M\) is the span of \(U_-\)
over \(F\). If it were zero, \(\mathcal M\) would be stable under
\(\nabla_D\), contrary to Lemma~\ref{M:lattice}. Its hypotheses
hold since \(x=f-vg\) has poles bounded by \(9P+9Q\) and
\(\nabla_D^3-\nabla_D=0\). The lattice argument applies with
this zero scalar even though the dimension obstruction of
Lemma~\ref{M:det} requires a nontrivial Artin--Schreier class.

Thus \(\dim_F\mathcal S=4\). If the line spanned by \(U_-\) were
isotropic, both \(U_-\) and \(U_+\), hence also \(Q_2\), would lie
in its orthogonal plane. The form on this plane has rank one,
again contradicting \(\rank H_4\ge2\). It follows that
\begin{equation}\tag{P.8}\label{P:8}
 \mathcal M\subset\mathcal S\subset\mathcal M^\perp,\qquad
 \operatorname{rad}\bigl(\Tr(ab)|_{\mathcal S}\bigr)=\mathcal M .
\end{equation}

\subsection{A horizontal line from the triple trace}

\begin{lemma}\label{P:horizontal}
The space \(\mathcal S\) is stable under all \(\nabla_R\).
There exists \(h_*\in\mathcal M\setminus F\) such that
\(\nabla_R h_*=0\) for all \(R\) and
\(\Tr(h_*\mathcal S^2)=0\).
\end{lemma}

\begin{proof}
Choose a basis \(R_1,R_2\) of \(\operatorname{Der}_k(F)\).
Write \(\nabla_i=\nabla_{R_i}\) and denote the induced linear maps by
\[
 A_i:\mathcal M\longrightarrow\mathcal S/\mathcal M,\qquad
 B_i:\mathcal S/\mathcal M\longrightarrow M/\mathcal S .
\]
Flatness gives \(B_1 A_2=B_2 A_1\). If \(A_1,A_2\) are independent,
restriction to their respective kernels gives \(B_1=B_2=0\).
Otherwise change the derivation basis so that \(A_2=0\ne A_1\).
Then \(B_2=0\). The plane \(N=\ker A_1\) contains \(1\), and
\(\nabla_2 N\subset N\). Indeed, for \(n\in N\),
\(\nabla_1\nabla_2 n=\nabla_2\nabla_1 n+\nabla_{[R_1,R_2]}n\)
belongs to \(\mathcal M\). If \(\nabla_1\) also preserved \(N\),
it would contain \(1,-f,-g\). Choose \(n\in N\) with
\(\nabla_1 n\notin N\). Now \(\nabla_1^2n\) generates
\(\mathcal S/\mathcal M\) modulo \(\mathcal M\), whereas
\(\nabla_1^3n=\nabla_{R_1^3}n\in\mathcal M\). Thus \(B_1=0\).

On \(H^{-1}\mathcal S\) the commuting operators \(D,\delta\)
are diagonalizable over \(F^3\), since each satisfies \(X^3=X\).
Multiplication by powers of \(v,t\) permutes their nine simultaneous
eigenspaces transitively. The pair \(v,t\) is a \(3\)-basis of
both \(F\) and \(M\), so the common constants in \(M\) are
\(M^3\). A basis of the zero eigenspace over \(F^3\), multiplied
by \(H\), gives a horizontal \(F\)-basis \(e_i=H b_i^3\) of
\(\mathcal S\), \(1\le i\le4\). Write \(1=\sum_i c_i e_i\).
The \(c_i\) are independent over \(F^3\). Any relation would
define a proper hyperplane in these coordinates containing \(1\)
and stable under both connections. Such a hyperplane must contain
\(f,g\) and then all of \(\mathcal S\).

Put \(T_{ijk}=\Tr(e_i e_j e_k)\in F^3\), since the product is
a cube. The radical in \eqref{P:8} gives
\begin{equation}\tag{P.9}\label{P:9}
 G_{ij}=\Tr(e_i e_j)=\sum_k T_{ijk}c_k,\qquad
 G=\mu z z^{\trans},\qquad \mu\in F^\times .
\end{equation}
Scale \(z\) to have a coordinate equal to one and set
\(W=\langle z_i\rangle_{F^3}\). Regard \(T\) as the matrix with
row index \(i\) and column index \((j,k)\). Its left kernel over
\(F^3\) is precisely the space of solutions of \(a^{\trans}G=0\),
by independence of the \(c_i\). Its row rank is therefore
\(\dim_{F^3} W\). The injection
\((d_i)\mapsto\sum_i c_i d_i\) from \((F^3)^4\) to \(F\)
sends its columns to \(G_{jk}\) by symmetry. Its column rank is
\(\dim_{F^3} W^2\).

Since \(1\in W\), equality of the ranks gives \(W=W^2\).
This finite-dimensional subalgebra of a field is a field. Its
degree over \(F^3\) divides nine and is at most four. Moreover
\(Gc=0\) by \(1\in\mathcal M\), so \(z^{\trans}c=0\) excludes
degree one. The degree is three and the left kernel has dimension
one. A nonzero vector \(a\) in it gives \(h_*=\sum_i a_i e_i\).
It lies in \(\mathcal M\) by \eqref{P:8}, is horizontal and
annihilates \(\mathcal S^2\) under trace. If it lay in \(F\), then
\(D\log h_*=x\) would belong to \(F\).
\end{proof}

Here and below \(R\log b\) denotes \(R(b)/b\). We can scale \(h_*\)
by an element of \(F^\times\) to obtain
\begin{equation}\tag{P.10}\label{P:10}
\begin{gathered}
 k_1=A f+B g+C(s),\qquad A,B\in K,\quad (A,B)\ne(0,0),\\
 \nabla_{P_*}k_1=\lambda_P k_1,\qquad
 \nabla_{Q_*}k_1=\lambda_Q k_1 .
\end{gathered}
\end{equation}
Indeed, on \(f,g\) the two maps to \(\mathcal S/\mathcal M\)
have entries over \(K\) in the basis given by a nonzero column
of \(U_-\). Their common kernel contains the nonzero direction
of \(h_*\) and at least one map is nonzero. This kernel is a line
defined over \(K\). Scaling preserves the line of \(h_*\) but may
change the connection eigenvalues.

In fact \(C,\lambda_P,\lambda_Q\in K+Ks\). Both connection
values on \(Af+Bg\) lie in \(\mathcal M\cap\mathcal L(18P)\),
so their coefficients of \(f,g\) have degree at most one in \(s\).
For \(A\ne0\) compare the \(f\) and then the \(g\) coefficient in
the \(Q_*\) equation, using \(\nabla_{Q_*}C=Q_*C-Cg\). This gives
the bounds on \(\lambda_Q,C\), and the \(P_*\) equation gives
the other bound. For \(B\ne0\) we may start with the \(P_*\)
equation. Thus \(k_1\in\mathcal L(9P)\).

\subsection{Coordinates determined by the line}

The Laurent polynomial \(D\log k_1-x=\lambda_P-v\lambda_Q\)
satisfies the same \(D^2\) equation as \(x\), so it belongs to
\(\FF_3\). Closedness gives \(D(\delta\log k_1-y)=0\).
Since \(\delta\log k_1-y=v\lambda_Q\in K+Kv\), this difference
belongs to \(K\). Hence \(\dlog k_1\) is regular as an absolute
differential and
\begin{equation}\tag{P.11}\label{P:11}
                  3\mid\divi_Y k_1 .
\end{equation}
For the last implication at a closed point of \(Y^\circ\), use the
generic point of its closure on the smooth \(k\)-surface \(U\).
A local equation of the divisor has nonzero absolute differential
in the residue field tensored with the ambient cotangent bundle.
Indeed the divisor is generically smooth over the perfect field
\(k\). Thus a logarithmic pole of coefficient prime to three
cannot disappear, even for an inseparable residue extension of
\(K\). At \(P,Q\) use rational parameters.

By Lemma~\ref{M:geometry}, subtracting the value at the end from
\(vk_1\) at \(P\) or from \(k_1\) at \(Q\) gives order in
\(\{1,2,4,5,8\}\). These orders are prime to three.
By \eqref{P:11} both functions are units at their respective ends.
If \(A=0\) in \eqref{P:10}, interchange the ends by \(v'=t/v\).
Then \(f'=y,\ g'=vf/t\), and \(vk_1\) has nonzero \(f'\)
coefficient. This change of derivation basis and scaling by a base
function preserve \(\mathcal M,\mathcal S\) and the stable line.
After division by the first coefficient we have
\begin{equation}\tag{P.12}\label{P:12}
 k_1=f+\lambda g+C,\qquad R=P_*+\lambda Q_*,\qquad
 R\log k_1=k_1+r,\qquad r\in K+Ks ,
\end{equation}
where \(\lambda\in K\) may vanish.

The plane \(\langle1,k_1\rangle_F\) is stable under \(\nabla_R\)
and hence under \(\nabla_{R^3}\). Since \(Rs=-s\), \(R^3-R\)
kills \(s\). If nonzero, it would be an \(F^\times\)-multiple of
\(\delta\), so \(\nabla_\delta1=-vg\) would belong to the plane,
contrary to independence. Hence \(R^3=R\).

For \(\lambda\ne0\), put \(w=\lambda s\). Since \(Rt=t(1+w)\),
\(R^3t=Rt\) gives \(R^2w=w-w^3\). We have
\(Rw=w[-1+(1+w)\delta\log\lambda]\). Evaluating the equation for
\(R^2w\) at \(w=-1\) gives \(-1-\delta\log\lambda=0\).
Thus \(t\lambda\in K^{\times3}\), and we may replace \(t\) by
\(1/\lambda\) without changing \(\delta\). Put \(\epsilon=1\)
in this case. If \(\lambda=0\), retain \(t\) and put \(\epsilon=0\).

Write \(q=k_1\), \(T=s\partial_t\), and \(z=T\log q\). As \(z\)
differs from \(g/t\) by an element of \(K+Ks\), the functions
\(1,s,q,z\) form a basis of \(\mathcal L(9P)\). We have
\begin{equation}\tag{P.13}\label{P:13}
\begin{gathered}
 R=D+(t+\epsilon s)\partial_t,\qquad [R,T]=T,\qquad T^3=0,\\
 Rq=q(q+r),\qquad Tq=qz,\qquad Rz=(q+1)z+T(r),\qquad Rr=1-r^2 .
\end{gathered}
\end{equation}
The bracket gives the formula for \(Rz\). Applying \(R\) twice
to \(R(1/q)=-1-r/q\) and comparing constant terms with
\(R(1/q)\) gives the last equation.

Changing \(\xi\) to \(\dlog q\) adds only a base scalar to each
connection operator. For either sign, the span of the images of
\(\mathcal M\) modulo \(\mathcal M\) is unchanged by this operation
or by the change to \(R,T\). With the minus sign the only nonzero
image on \(q,z\) is \(w_2=Tz-z^2\) modulo \(\mathcal M\). Thus
\(\mathcal S=\langle1,q,z,w_2\rangle_F\). With the plus sign
the images span the classes of \(2q^2,2qz,Tz+z^2\).
Orthogonality of the two spans and \eqref{P:8} give
\begin{equation}\tag{P.14}\label{P:14}
 \Tr(w_2q^2)=\Tr(w_2qz)=0,\qquad
 \Tr(w_2^2)=\Tr(w_2 z^2)\ne0 .
\end{equation}

\subsection{The projected curve and its equations}

Consider \(Y\to\PP^3\) with coordinates \([1:s:q:z]\).
If the image lies on a quadric, the geometric classification in
Lemma~\ref{M:geometry} leaves two types of cone. The top binary
quadratic has zero \(z^2\) coefficient, by multiplying the equation
by \(w_2\) and taking traces in \eqref{P:14}.

On the parabolic cone this binary form is a square up to a scalar,
hence proportional to \(q^2\). We get
\(z=b_2q^2+b_1q+b_0\) with \(b_i\in F\), \(b_2\ne0\), since
\(q\) has degree nine. Differentiating by \(R\) and comparing
the \(q^3\) coefficient with \eqref{P:13} gives \(2b_2=b_2\).

On the hyperbolic cone the binary factors are distinct and one is
\(q\). After a shear and translations over \(F\), the equation is
\[
 Z=q-b,\qquad W=z-eZ-d,\qquad ZW=L\in F^\times .
\]
The factors are unique up to scaling and interchange. Indeed the two
directions are determined by the top form and the translations by
the linear terms. Thus \(Z,W\) are multiples over the base of
\(z_*,1/z_*\) in the ruling coordinates of
\cite[\S9.5]{Hao}. Let \(l\) be the base linear form vanishing
on the vertex fibre. The sections \(lz_*,l/z_*\) each have four
nonzero values on that fibre. The first three power sums vanish
and the fourth is \(-4\) times the product of those four values.
Since \(W\) is a base multiple of one of the sections,
\(\Tr(W^4)\ne0\). Now
\[
 TW=(T\log L)W-(1+bW/L)zW,\qquad
 0=\Tr(W\,TW)=-(b/L)\Tr(W^4).
\]
The second identity follows by differentiating \(\Tr(W^2)=0\)
and using the short traces and \(ZW=L\). It gives \(q=Z\).
On the étale vertex fibre \(z_*\) has four simple zeros, four
simple poles and one unit value. A base factor shifts all nine
orders by the same integer, contradicting \eqref{P:11}.

Thus the curve is a smooth complete intersection of two cubics.
Their highest binary forms are coprime and their pencil contains
no nonzero combination of \(q^3,z^3\). The fibre Jacobian on
the curve is a nonzero multiple over \(K\) of \(s^2\).
These are the projection results of \cite[\S7.3 and \S\S8.1--8.3]{Hao}.
In particular, the cubic equations cut out the entire degree-nine
algebra over \(F\). Every relation of fibre degree at most three
is an \(F\)-linear combination of the two cubics. To see this,
in an expression with polynomial multipliers, any cancellation
of highest terms is a syzygy of the two coprime leading forms.
Subtracting a multiple of the elementary syzygy of the cubics
lowers the maximal degree until the multipliers are scalars.

The ten quadratic monomials in \(1,s,q,z\) form a basis of
\(\mathcal L(18P)\). In the expansion of \(w_2\) the coefficient
of \(z^2\) equals one by \eqref{P:14}. Thus
\begin{equation}\tag{P.15}\label{P:15}
 Tz=-z^2+Aq^2+Bqz+Cq+Ez+H_0 ,
\end{equation}
with \(A,B\in K\), \(C,E\in K+Ks\) and \(\deg_s H_0\le2\).
The expression \(R(Tz)-T(Rz)-Tz\), expanded formally using
\eqref{P:13} and \eqref{P:15}, gives a cubic relation. Its top
part is \(q(z^2+Bqz+Aq^2)\), and the coefficients of \(z^2,qz\)
in fibre degree two are \(0,\Pi\), where \(\Pi=B(r-1)+RB\).
Put
\[
                 y=z-Bq-\Pi,\qquad Z=T-BR .
\]
From here until the end of this section \(y\) denotes this new
coordinate. The relation just obtained and a complementary cubic
may be written as
\begin{equation}\tag{P.16}\label{P:16}
\begin{aligned}
 F_1&=q y^2+a q^3+c q^2+e q+L y+m,\\
 G_1&=y^3+p q^3+n q^2 y+I q^2+J qy+U' y^2+H_1 q+V y+W .
\end{aligned}
\end{equation}
Here \(a=A-B^2\) and \(a,n,p\in K\). The remaining coefficients
are polynomials in \(s\) making the total degrees at most three.
The shift removes \(q^2y,qy\) from \(F_1\). Coprimeness at \(q=0\)
allows the normalization of the \(y^3\) coefficient of \(G_1\)
to one. After removal of \(qy^2\), the absence of pure cubes
in the pencil gives \(n\ne0\).

\subsection{A simultaneous normal form for the cubics}

Write \(\mathcal J=(F_1)_q(G_1)_y-(F_1)_y(G_1)_q\).
The Jacobian of the highest forms vanishes in characteristic three.
Thus \(\mathcal J\) has fibre degree at most three and
\(\mathcal J-\alpha F_1-\beta G_1\) is a nonzero multiple of
\(s^2\) for some \(\alpha,\beta\in F\). Coefficient comparison gives
\begin{equation}\tag{P.17}\label{P:17}
\begin{gathered}
 \alpha=-J,\qquad \beta=-U',\qquad I=nU',\qquad V=e=-(U')^2,\\
 H_1=-JU'-Ln-U'c,\qquad cn=aJ+U'p .
\end{gathered}
\end{equation}
In order, \(qy^2,y^3,q^2y,y^2\) give the two multipliers and
\(I,V\). The coefficients of \(q^2,qy,q^3\) then read
\(n((U')^2+e)\), \(H_1+JU'+Ln+U'c\) and \(aJ+U'p-cn\).
Only \(n\) needs to be inverted.

In the new coordinates \eqref{P:13} and \eqref{P:15} give
\begin{equation}\tag{P.18}\label{P:18}
\begin{aligned}
 Rq&=q(q+r),& Ry&=(q+1)y+g_*,\\
 Zq&=q(y-h),& Zy&=-y^2+a q^2+i q+j y+l ,
\end{aligned}
\end{equation}
where \(g_*=\Pi-R\Pi+T(r)\), \(h=Br-\Pi\), and \(i,j,l\in F\).
In \(Ry\) the \(q\) term vanishes by the choice of \(\Pi\),
and in \(Zy\) the subtraction of \(BRy\) cancels the \(qy\) term.
Act on the polynomial ring \(F[q,y]\) by these formulas, including
the derivatives of the coefficients. The four expressions on the
left below have fibre degree at most three and vanish on \(Y\).
Indeed the degree-four contributions to \(RF_1,RG_1\) vanish,
and those to \(ZF_1,ZG_1\) are cancelled by the indicated terms.
Reading the coefficients of \(qy^2,y^3\) gives the identities
\begin{equation}\tag{P.19}\label{P:19}
\begin{aligned}
 RF_1&=(r-1)F_1,& RG_1&=-U'F_1,\\
 ZF_1+yF_1&=(-h-j)F_1,& ZG_1-nqF_1&=U'G_1 .
\end{aligned}
\end{equation}
The \(q^2y\) coefficient in the lower left equation gives \(-i=0\).
Using this and \eqref{P:17}, the \(q^3\) terms in the two equations
for \(G_1\) give
\begin{equation}\tag{P.20}\label{P:20}
                  Rp=(n-a)U',\qquad Zp=-U'p .
\end{equation}

Since \(p\in K\), the left sides are
\((t+\epsilon s)p_t\) and \((s-B(t+\epsilon s))p_t\).
The two linear polynomials multiplying \(p_t\) have coefficient
determinant \(t\), whereas the right sides span at most a line
over \(K\). Hence \(p_t=0\). If \(U'\ne0\), then \(n=a,\ p=0\),
and the leading forms share the factor \(y^2+a q^2\).
Thus \(U'=0\).

The \(q^2y\) coefficient of \(RG_1\) gives \(J=Rn-(r-1)n\).
The constant terms of the two equations for \(G_1\) now give
\(RW=ZW=0\), so \(W\in F^3\). Put
\(d=J/n=R\log n+1-r\). Substitution in \eqref{P:17} yields
\begin{equation}\tag{P.21}\label{P:21}
\begin{aligned}
 F_1&=q y^2+a q^2(q+d)+L y+m,\\
 G_1&=y^3+p q^3+nq(q+d)y-n Lq+W,\\
 L^2+d m&=\gamma s^2,\qquad \gamma\in K^\times,\\
 \Delta&=a(a-n)^2+p^2\ne0 .
\end{aligned}
\end{equation}
Indeed \(\mathcal J+ndF_1=n(L^2+dm)\), and \(\Delta\) is the
resultant of \(y^2+a\) and \(y^3+ny+p\), obtained by setting
\(q=1\) in the top forms. The degrees in \(s\) of \(d,L,m\)
are at most one, two and three, respectively.

\subsection{The relative scales at the two ends}

Primes will now denote differentiation in \(s\) with \(t\) fixed.
Solving the implicit equations \eqref{P:21} by the fibre Jacobian,
and then using \eqref{P:13}, gives
\begin{equation}\tag{P.22}\label{P:22}
\begin{aligned}
 D\log q
 &=\frac{(dL)'y+m'q-d'm+dm'+LL'}{\gamma s}\\
 &=q+r-\frac{t+\epsilon s}{s}(y+Bq+\Pi),\\
 (dL)'&=-\gamma(t+\epsilon s),\qquad
 m'=\gamma(s-B(t+\epsilon s)).
\end{aligned}
\end{equation}
For the first equality use \(D=-s\partial_s\),
\((F_1)_y=L-qy\), \((G_1)_y=nq(q+d)\), and \(W'=0\).
In the numerator
\((F_1)_y(G_1)_s-(G_1)_y(F_1)_s\) of \(q'\), eliminate \(qy^2\)
by \(F_1\). The last line follows by independence of \(1,q,y\)
over \(F\).

Write \(d=x_0+x_1s\), \(L=L_0+L_1s+L_2s^2\),
\(m=\sum_{j=0}^3m_js^j\).
If \(x_0=0\), then \(L_0=0\) by \eqref{P:21}, contrary to
\((dL)'(0)=-\gamma t\). Suppose \(\epsilon=0\). Then \(Rr=1-r^2\)
forces the linear coefficient of \(r\) to vanish by comparison
of \(s^2\). Thus \(d\) is independent of \(s\), and \eqref{P:22}
and \eqref{P:21} give \(L_2=m_3=0\). In the chart at infinity
divide both cubic equations by \(s^3\). Setting \(q/s=0\) on
the special fibre makes the first equation zero and the second a
monic cubic in \(y/s\). Hence there is a geometric point with
\(q/s=0\), whereas the fibre has only one point and \(q/s\) is
a unit there. This excludes \(\epsilon=0\).

We now have \(\epsilon=1\) and \(x_1\ne0\). Indeed \(x_1=0\)
would first give \(L_2=0\) from the \(s^4\) term of \(L^2+dm\),
contrary to the linear coefficient of \((dL)'\).
Set \(b_0=B,\ b_1=B-1\). The coefficients of \(s,s^3\)
in \(L^2+dm\) give
\begin{equation}\tag{P.23}\label{P:23}
 L_{2i}=b_i x_i^2,\qquad m_{3i}=-b_i^2 x_i^3
                       \qquad(i=0,1).
\end{equation}
For example, at zero use \(m_0=-L_0^2/x_0\) and
\[
 -L_0L_1+x_0m_1+x_1m_0=0,\qquad
 x_0 L_1+x_1 L_0=-\gamma t,\qquad m_1=-\gamma tB .
\]
At infinity the corresponding equations are
\[
 -L_1L_2+x_0m_3+x_1m_2=0,\qquad
 x_0 L_2+x_1 L_1=\gamma,\qquad m_2=\gamma(B-1).
\]
If \(b_i=0\), setting the corresponding coordinate \(q\) or
\(q/s\) equal to zero gives a point of the fibre, again impossible.

Eliminating \(L_1=-\gamma t/x_0-Bx_0x_1\), first in
\(x_0L_2+x_1L_1=\gamma\), then in
\(L_1^2-L_0L_2+x_0m_2+x_1m_1=\gamma\), gives
\begin{equation}\tag{P.24}\label{P:24}
\begin{gathered}
 \gamma(x_0+t x_1)=-x_0^2 x_1^2,\\
 x_0^2+t x_0x_1+t^2 x_1^2+x_0+t x_1=0 .
\end{gathered}
\end{equation}
In the second equation we used \(x_0+t x_1\ne0\) from the first.
Put \(\zeta=x_0-t x_1\). Then \(x_0+t x_1=-\zeta^2\), hence
\begin{equation}\tag{P.25}\label{P:25}
\begin{gathered}
 x_0=\zeta^2-\zeta,\qquad t x_1=\zeta^2+\zeta,\qquad
 \gamma=x_0^2x_1^2/\zeta^2,\qquad \zeta\ne0,\pm1,\\
 \gamma t^2/x_0^2=(\zeta+1)^2,\qquad
 \gamma/x_1^2=(\zeta-1)^2 .
\end{gathered}
\end{equation}

\subsection{The characteristic polynomial on the two fibres}

Use \(i=0\) at \(s=0\), \(i=1\) at \(s=\infty\).
Let \(a_*=s\) at the first end and \(a_*=1/s\) at the second.
In the corresponding chart put
\[
 X=\frac{q}{s^i x_i},\qquad Y_*=\frac{y}{s^i b_i x_i},\qquad
 A=\frac{a}{b_i^2},\qquad N=\frac{n}{b_i^2},\qquad
 P_0=\frac{p}{b_i^3},\qquad
 w=\frac{[s^{3i}]W}{(b_i x_i)^3}.
\]
For these calculations let \(h=N-A\), so
\(\Delta_*=A h^2+P_0^2=\Delta/b_i^6\ne0\). Specializing
\eqref{P:21} with \eqref{P:23} at \(a_*=0\) gives
\begin{equation}\tag{P.26}\label{P:26}
\begin{aligned}
 X Y_*^2+A X^2(X+1)+Y_*-1&=0,\\
 Y_*^3+P_0X^3+N X(X+1)Y_*-N X+w&=0 .
\end{aligned}
\end{equation}

In the entire chart, eliminate \(Y_*\) by the resultant of the
two normalized equations. Its degree in \(X\) is nine with
leading coefficient \(\Delta_*\). Dividing by this coefficient
gives the characteristic polynomial \(R_9(X,a_*)\) of the
function \(X\). Indeed, \(X\) generates \(M/F\) at the generic
point, and the projection is finite flat, so the identity of
monic polynomials extends to the fibre. At \(a_*=0\) the
resultant is
\(\Delta_*X^9+R_0X^6+QX^3-1-w\).
The single point of the length-nine fibre has \(X\)-value
\(\kappa\ne0\). Thus \(R_9(X,0)=(X-\kappa)^9\), giving
\begin{equation}\tag{P.27}\label{P:27}
\begin{aligned}
 Q&=AN+w^2-wN-P_0+N=0,\\
 R_0&=Ah^2-Nh-wP_0-NP_0=0,\\
 \Delta_*\kappa^9&=1+w .
\end{aligned}
\end{equation}

We give the elimination explicitly to compute the derivative even
when \(X-\kappa\) has order two. In the original coordinates set
\[
 \begin{aligned}
 U&=L^2-qm+(n-a)q^3(q+d),\\
 V&=Lm+(adL+W)q^2+(a-n)Lq^3+p q^5 .
 \end{aligned}
\]
Then \(q^2G_1-(qy-L)F_1=Uy+V\). With \(b=nq(q+d)\),
\(c=W+p q^3-nLq\), \(e=a q^2(q+d)+m\), the resultant is the
determinant of multiplication by \(F_1\) modulo \(y^3+by+c\),
\[
 \mathcal R=
 \det\begin{pmatrix}
 e&-cq&-Lc\\
 L&e-bq&-bL-cq\\
 q&L&e-bq
 \end{pmatrix},
 \qquad
 q^2\mathcal R=qV^2-LVU+eU^2 .
\]
Expansion gives \([q^9]\mathcal R=\Delta\) and
\(\mathcal R_q=n(L^2+dm)U\). In particular these identities
require no division by \(U\).

In the two charts put
\[
 c_*=\frac{N\gamma}{\Delta_*b_i^2x_i^4},\qquad
 U_*=(1+X)(1+hX^3),\qquad
 V_*=-1+(A+w)X^2-hX^3+P_0X^5 .
\]
The normalized \(L^2+dm\) before the constant scalings is
\(\gamma s^2/s^{4i}=\gamma a_*^2\). In the chart with
\(q/s^i=x_iX\) the normalized \(U,V\) specialize to
\(b_i^2x_i^4 U_*, b_i^3x_i^5 V_*\), respectively. Hence
\((R_9)_X\) is divisible by \(a_*^2\) and
\begin{equation}\tag{P.28}\label{P:28}
 \left.\frac{(R_9)_X}{a_*^2}\right|_{a_*=0}=c_*U_*,
 \qquad U_*Y_*+V_*=0\pmod {a_*}.
\end{equation}

Since the quadric cases are excluded, Lemma~\ref{M:geometry}
gives \(\ord(X-\kappa)\in\{1,2\}\). If the order is two,
the value of \((R_9)_X/a_*^2\) on the curve has order eight.
Indeed in a geometric parameter of the normal closure the initial
term of \(X-\kappa\) has degree four. The eight nonidentity
elements of the cyclic wild group give the eight other sheets.
Six have lower jump one and two have lower jump seven. As four
is prime to three, the corresponding differences have orders
\(4+1\) and \(4+7\). Taking the product, descending through the
tame quadratic extension and removing \(a_*^2\) gives
\[
                (6\cdot5+2\cdot11)/2-18=8 .
\]
Since \(\ord a_*=9\), \eqref{P:28} forces a root of multiplicity
four of \(U_*\) at \(\kappa\), so \(\kappa=-1,\ h=1\).
When \(X-\kappa\) is a parameter the same computation with initial
degree two gives order zero. We call such an end a parameter end.

\subsection{The two local constraints}

At a parameter end we compute \((R_9)_{a_*}(X,0)\).
The base term in \eqref{P:22} satisfies
\[
 -d'm+dm'+LL'=\gamma\bigl(sr-(t+s)\Pi\bigr).
\]
Comparing the constant and quadratic coefficients with
\eqref{P:23} gives
\(\Pi(0)=-Bx_0\) and \([s](\Pi-r)=-(B-1)x_1\).
At zero use \(D=-a_*\partial_{a_*}\), and at infinity use
\(D=a_*\partial_{a_*}\) on \(q/s\). Thus in the local ring
modulo \(a_*\) we have
\begin{equation}\tag{P.29}\label{P:29}
 a_*^2\partial_{a_*}X=\sigma_i X(Y_*+X-1),\qquad
 \sigma_0=t b_0x_0,\qquad \sigma_1=-b_1x_1 .
\end{equation}
The derivative is taken with \(t\) fixed, and the factor \(a_*^2\)
cancels the pole allowed by the different.

Write \(B_*=1-A-w,\ C_*=h-P_0\). Differentiate
\(R_9(X,a_*)=0\) on the curve and use \eqref{P:28} and
\eqref{P:29}. The identity
\(X[-V_*+(X-1)U_*]=B_*X^3+C_*X^6\) gives
\begin{equation}\tag{P.30}\label{P:30}
 (R_9)_{a_*}(X,0)=-c_*\sigma_i(B_* X^3+C_* X^6).
\end{equation}
This is an identity of polynomials. Both sides have degree less
than nine and \(1,X,\ldots,X^8\) form a basis of the length-nine
local algebra because \(X-\kappa\) is a parameter.

Translate \(X=\kappa+u_*\) and write
\[
 R_9=u_*^9+a_*(A_0+B_0u_*^3+C_0u_*^6)
               +a_*^2R_2(u_*)+O(a_*^3),\qquad
 J_0=R_2'(0),\quad G_0=[u_*^2]R_2 .
\]
Here \(A_0\ne0\) by order nine, \(J_0\ne0\) by \eqref{P:28},
and \(B_0\ne0\) by the pole of order six. The local equations for
the jumps \((1,7)\) give
\begin{equation}\tag{P.31}\label{P:31}
 J_0^3=B_0^{10}/A_0^4,\qquad
 G_0^3/J_0^3=C_0/B_0+B_0/A_0 .
\end{equation}
Indeed these are \eqref{F:17} with \(x_*=B_0/A_0\) and
\(\bar a=C_0\). To check the input, put
\(R_1=A_0+B_0u_*^3+C_0u_*^6\). Substitution once gives
\[
       1/a_*=-R_1/u_*^9+R_2/R_1+O(u_*^9).
\]
The three polar coefficients are \(-A_0,-B_0,-C_0\), and
the linear and quadratic coefficients of the regular part are
\(J_0/A_0,G_0/A_0\). These are exactly the data for
Lemma~\ref{M:polar} at the original completed extension.
From \eqref{P:28}, \(J_0=c_*U_*(\kappa)\) and
\(2G_0=c_*U_*'(\kappa)\), whence
\(G_0/J_0=-1/(1+\kappa)\). The translation in \eqref{P:30}
also gives \(B_0=-c_*\sigma_i(B_*-C_*\kappa^3)\).

We next treat both contact orders. Substitution of
\(N=A+h,\ P_0=h-C_*,\ w=1-A-B_*\) in \eqref{P:27} yields
\begin{equation}\tag{P.32}\label{P:32}
\begin{aligned}
 Q&=B_*^2+(1+h)B_*+C_*+(1-h)(1+A),\\
 R_0+hQ&=(B_*+h-1)(B_*h-C_*) .
\end{aligned}
\end{equation}
If \(h=1\), the first equation gives \(C_*=B_*-B_*^2\),
and the second gives \(B_*^3=0\). Then \(B_*=C_*=0\), impossible
at a parameter end by \eqref{P:30} and \(A_0\ne0\).
Thus \(h=1\) characterizes order two.

For \(h\ne1\) we are at a parameter end. If \(C_*=B_*h\),
solving \(Q=0\) for \(A\) and substituting gives
\[
 \Delta_*=\frac{B_*^2h^3}{h-1},\qquad
 1+w=-\frac{B_*^2}{h-1}.
\]
Now \(\Delta_*\kappa^9=1+w\) forces \(1+h\kappa^3=0\),
contrary to \(U_*(\kappa)\ne0\). Hence the first factor in
\eqref{P:32} vanishes. For both contact orders we obtain
\begin{equation}\tag{P.33}\label{P:33}
 B_*=1-h,\qquad C_*=(h-1)A,\qquad
 P_0=N-Ah,\qquad w=h-A .
\end{equation}

Let \(X_0=\kappa^3\). At a parameter end, \eqref{P:30} and
\eqref{P:33} express \((A_0,B_0,C_0)\) as
\(-c_*\sigma_i(1-h)\) times
\(\bigl(X_0(1-AX_0),1+AX_0,-A\bigr)\).
The second equation of \eqref{P:31} becomes
\[
 -\frac1{1+X_0}
   =-\frac{A}{1+A X_0}+\frac{1+A X_0}{X_0(1-A X_0)} .
\]
The denominators are nonzero by \(J_0B_0A_0\ne0\). Clearing them
gives the constraint at a parameter end
\begin{equation}\tag{P.34}\label{P:34}
 A^2 X_0^3-A^2 X_0^2+A X_0^2+A X_0-X_0+1=0 .
\end{equation}

\subsection{Comparison of the two ends}

\begin{proof}[Conclusion of the proof of Proposition~\ref{P:dependence}]
Returning to the common coefficients, \eqref{P:33} gives
\(p=b_i n-a(n-a)/b_i\) at each end. Since \(b_0-b_1=1\),
\[
       a(n-a)=-nB(B-1),\qquad p=-n(B+1).
\]
Set \(\rho=a/n\), \(x=(B-1)/B\). Both are nonzero and distinct
from one. In the following formulas use \(x\) at \(i=0\) and
replace it by \(1/x\) at \(i=1\). With \(d_*=1-\rho\) we obtain
\begin{equation}\tag{P.35}\label{P:35}
\begin{aligned}
 A&=-x/d_*,\qquad h=-x/\rho,\qquad
 \mathcal D=1+(1+\rho)x+x^2,\\
 \mathcal N&=\rho\{\rho d_*-(1+\rho)x\},\\
 \Delta_*&=\frac{x^2\mathcal D}{\rho^2d_*^2},\qquad
 X_0^3=\frac{d_*\mathcal N}{x^2\mathcal D}.
\end{aligned}
\end{equation}
In particular \(\mathcal D\ne0\). The last equality follows from
\eqref{P:27} using \(w=h-A\). At a parameter end, cube
\eqref{P:34}, substitute \eqref{P:35}, and multiply by
\(x^2d_*^4\mathcal D^3\). This gives
\begin{equation}\tag{P.36}\label{P:36}
\begin{aligned}
 P(x,\rho)={}&x^2d_*\mathcal N^3
       -(x^4+x d_*^3)\mathcal N^2\mathcal D\\
       &-(x^3d_*^2+d_*^5)\mathcal N\mathcal D^2
                   +x^2d_*^4\mathcal D^3=0 .
\end{aligned}
\end{equation}
The degree in \(x\) is at most eight, and
\(P(0,\rho)=-\rho^2(\rho-1)^6\ne0\).
Write \(P^\vee(x,\rho)=x^8P(1/x,\rho)\).

If one end has order two, after interchanging \(x,1/x\) if
necessary we have \(x=-\rho\). Two ends of order two would give
\(x^2=1\), so \(x=-1,\ \rho=1\), which is excluded. The other
end therefore gives \(P^\vee(-\rho,\rho)=0\). This polynomial
in \(\rho\) takes the value one at zero, so \(\rho\) and \(x\)
belong to \(k\).

If both ends are parameter ends, then \(P=P^\vee=0\).
We verify that the resultant in \(x\) is nonzero as a polynomial
in \(\rho\) over \(\FF_3\). Take \(\alpha^2+\alpha-1=0\).
Both specialized leading coefficients are nonzero. In
\(\FF_9[x]\) put
\[
 \begin{aligned}
 P(x,\alpha)={}&-x^8+(\alpha-1)x^6+x^5+(\alpha-1)x^4\\
              &+x^3-x^2-x+1-\alpha,\\
 E={}&\alpha x^7-(\alpha+1)x^6+(\alpha-1)x^3
                   +x^2+(1-\alpha)x-\alpha,\\
 F_*={}&(\alpha+1)x^7+(1-\alpha)x^4+(\alpha+1)x^3\\
       &+(1-\alpha)x^2+(\alpha-1)x+\alpha .
 \end{aligned}
\]
Multiplication with \(\alpha^2=1-\alpha\) gives
\(EP(x,\alpha)+F_*P^\vee(x,\alpha)=1\). Thus the resultant is
nonzero, and its vanishing at \(\rho\) forces \(\rho\in k\).
Since \(P(0,\rho)\ne0\), we get \(x\in k\) as well.

In both cases \(B=1/(1-x)\), \(a=-B(B-1)/(1-\rho)\),
\(n=a/\rho\) and \(p=-n(B+1)\) are constants in \(k\).
Equations \eqref{P:27} and \eqref{P:33} then give \(\kappa,w\in k\)
at each end. At least one end is a parameter end. There \(J_0\)
is \(c_*\) times a nonzero constant, and \(A_0,B_0\) are
\(c_*\sigma_i\) times nonzero constants. The first equation of
\eqref{P:31} implies \((c_*\sigma_i^2)^3\in k^\times\), hence
\(c_*\sigma_i^2\in k^\times\). By \eqref{P:29} this forces one of
\(\gamma t^2/x_0^2,\gamma/x_1^2\) to be constant. Equation
\eqref{P:25} gives \(\zeta\in k\).

Finally \(n\in k^\times\) implies \(r=1-d\). Comparing constant
terms in \(Rr=1-r^2\) now gives
\[
                  t\,\partial_t x_0=x_0(1+x_0).
\]
The left side is zero, whereas
\(x_0=\zeta^2-\zeta\ne0\) and \(1+x_0=(\zeta+1)^2\ne0\).
This contradiction excludes independent directions.
\end{proof}

\section{One additional rational three-torsion class}\label{sec:oneextra}
Assume $d_K=2$ and return to \eqref{P:5}. Fix a representative
$T_0\in J[3](K)$ of a generator modulo $D_1$. Since $\tau$ fixes
$D_1$, it acts on the quotient line by a sign $\varepsilon$. Thus
\begin{equation}\tag{P.37}\label{P:37}
 \tau x=\varepsilon x+j,\qquad
 \tau y-\varepsilon y\in K,\qquad j\in\FF_3 .
\end{equation}
Indeed the relative logarithms give the first equality. The absolute
form $\tau\xi-\varepsilon\xi-j\,\dlog v$ is regular with zero
relative projection. Its horizontal coefficient is regular on the
complete curve, hence constant. This uses only the action on rational
torsion. Proposition~\ref{P:dependence} leaves one direction to
consider, with either one or both of $f,g$ nonzero modulo
$\langle 1,s\rangle_K$.

\subsection{A direction at just one end}
After interchanging the ends by $v\mapsto t/v$ if necessary, take
$g\in\langle1,s\rangle_K$. Indeed the interchange sends $(x,y)$
to $(-x,x+y)$ and exchanges the two directions up to scaling and
the change of trivialization. The possible term in $v$ in $x=f-vg$
must vanish. Otherwise $x^3$ has a pole of order $27$ at $Q$,
whereas $D^2$ on a regular function has pole order at most $19$
and on a multiple of $v$ at most $9$. Hence $y=vg\in K$ and
closedness gives $\delta x=Dy=0$. Thus $x\in\mathcal L(9P)$,
and $Dx=P_*x$ and $D^2x=x-x^3$ are regular at $Q$.

Lemma~\ref{M:single} gives contact three at $Q$, $h^0(9P)=3$, and
\[
 Dx=a x^2+b x+c,\qquad a=\pm1,\quad b\in K+Ks,\quad c\in K[s].
\]
Comparing the coefficients of $x$ and $1$ in the second derivative
gives $ac=Db+b^2-1$, $Dc+bc=0$ and hence $D^2b=b-b^3$.
A pole of the Laurent polynomial $b$ would have strictly larger order
in its cube than in the other terms. Thus $b\in\FF_3$.
Replacing $x$ by $ax-b$ gives $Dx=x^2-1$. The new $x$ still satisfies
a relation of the form \eqref{P:37}. Applying $\tau$ to this
Riccati equation and comparing the coefficients of $x^2$ and $x$
forces $\varepsilon=1$ and the new translation to be zero. In
particular $\tau x=x$.

Use the chart $(a,X)=(v,vx)$ at $P$ and $(s,x)$ at $Q$, reusing
$a$ for the base parameter. In each chart take the derivative of
the monic degree-nine polynomial in its root variable, evaluate at
the root and divide by the square of the base parameter. Call these
functions $J_P,J_Q$. The polynomial coefficients are integral on
each chart, and every coefficient of index $i$ (that of degree
$9-i$) has degree at most $i$ in the base parameter by the change
$X=vx$. For $3\nmid i$ it vanishes to order at least two at the
corresponding end in each chart. Indeed every integral power trace
is divisible by the square by the inverse different, and Newton's
identities give the assertion. Thus $J_P,J_Q$ are regular on their
respective charts, $J_P=v^4J_Q$ on the overlap, and their zero
orders at $P,Q$ sum to at most $36$.

At contact at least three the conjugate differences in the closure
for a lower jump $k'$ have order at least
$\min(6+3k',8+k')$. In a parameter upstairs the leading possible
term has degree six and is a cube, and the next possible degree is
eight. There are six differences with $k'=1$ and two with $k'=7$.
After division by the tame index two and subtraction of $18$ this
gives at least $24$ zeros. Thus $X$ has contact $j_P=1$ or $2$.
The equation
\[
 aDX=X^2+aX-a^2
\]
has left side of order $j_P-1$, since $D$ on a parameter has
order $-9$. If $\alpha=X(P)=0$ the right side has order $2j_P$,
an impossibility. So $\alpha\ne0$ and $j_P=1$.

Set $z=X-\alpha$. Total ramification and the coefficient bounds
above put the monic equation in the form
\[
 z^9+a(A+Bz^3+Cz^6)+a^2R_2(z)+O(a^3)=0 .
\]
For $3\nmid i$, the two vanishings force the original coefficient
to have degree at most $i-2$, hence it vanishes identically for
$i=1,2$. The index-three term has zero derivative even after
translation. Thus $\deg R_2'\le4$. Differentiate by $D$, use
$Da=a$ and the equation for $aDX$, divide by $a$, and reduce modulo
$a$, equivalently modulo $z^9$. This gives the polynomial identity
\[
 A+Bz^3+Cz^6=-(\alpha+z)^2 R_2'(z),
\]
since both degrees are below nine. Evaluation at $-\alpha$ and
comparison of the first two coefficients at zero give
\[
 A-B\alpha^3+C\alpha^6=0,\qquad
 J_0=R_2'(0)=-A/\alpha^2,\qquad G_0=[z^2]R_2=A/\alpha^3 .
\]
The local jump identity \eqref{P:31} applies since $z$ is a
parameter. In particular $AB\ne0$. Put $X_1=B\alpha^3/A$ and
$Z_1=C\alpha^6/A$. Then
\[
 1-X_1+Z_1=0,\qquad -1=Z_1/X_1+X_1 .
\]
Consequently $X_1^2-X_1-1=0$. All the coefficients are fixed by
$\tau$, so $X_1\in\FF_3(u)$, whose constants contain no such root.
This excludes a single end.

\subsection{Two proportional nonzero directions}
Write $g=-\lambda f+C_1+C_2s$ with $\lambda\in K^\times$ and
$C_i\in K$. Put $f'=f-C_1/\lambda$, $r=C_1/\lambda-C_2$ and
$w=\lambda v$. Then
\[
 x=(1+w)f'+r,\qquad y=-wf'+C_2,\qquad
 \Theta=\delta+\frac{w}{1+w}D .
\]
The direction ratio in \eqref{P:37} fixes $\lambda$ under $\tau$.
The common value at $w=-1$ gives $\tau r=\varepsilon r+j$,
so $\tau f'=\varepsilon f'$. Set $a_0=\delta\lambda/\lambda$.
Closedness says
\[
 (1+w)\delta f'+wDf'+(a_0+1)wf'=-\delta r .
\]
Thus $\Theta$ preserves $\langle1,f'\rangle_F$. Its cube minus
itself is a base multiple of $D$, by restriction to $K(v)$ and
separability. If this multiple were nonzero, $D$ would preserve
$\langle1,x\rangle_F$, contradicting $D^2x=x-x^3$ and degree nine.
Therefore $\Theta^3=\Theta$. For $l=1+w$ one has
$\Theta l=(a_0+1)l-(a_0+2)+l^{-1}$. The leading terms of
$\Theta^2 l$ are $-l^{-3}+(a_0+2)l^{-2}$, so the coefficient
of $l^{-4}$ in $\Theta^3 l$ forces $a_0=1$. In particular
$\lambda/t\in K^{\times3}$.

Evaluate the closedness equation and $D^2x=x-x^3$ on the entire
\'etale fibre $w=-1$. We obtain
\begin{equation}\tag{P.38}\label{P:38}
 c:=r-r^3=\delta r,\qquad \delta c=c,\qquad
 (Df'-f')|_{w=-1}=c .
\end{equation}
In particular $c$ is an Artin--Schreier difference over $K$.
Set $F_1=(Df'-f'-c)/(1+w)$, regular over that fibre.
At $P$ its pole order is at most eighteen, and division cancels
the possible pole at $Q$. In the notation of \eqref{F:12}--\eqref{F:13}
with $l_0=0$ we have
\[
 \begin{gathered}
 Z=v/(1-w),\quad S=Z+\lambda Z^2,\quad W=(1-\lambda Z)^3,\\
 X=Z(f'+c),\quad Y_1=Z^2F_1,\qquad
 \mathcal D^2X=(c/\lambda)^3(H-W)-X^3 .
 \end{gathered}
\]
Here $H=L_0^3$ is the homogenizing variable. The function $X$
generates the same degree-nine field. The use of
$SD/(1-\lambda Z)$ as a regular local derivation at the ends
requires only the local rings there.

If $c\ne0$, then $c/t$ is a cube. Multiply $v$ by $\lambda/c$
and replace $\lambda$ by $c$, preserving $w,D,\delta$.
The equations for $g_1=f'+c$ and $F_1$ are precisely \eqref{M:8},
by closedness, the equation for $D^2x$ and commutation of
$\delta,D$. Now $\tau c=\varepsilon c$, so the new $v,\lambda,f'$
all transform by $\varepsilon$. Proposition~\ref{M:homogeneous}
excludes these data. The sign here comes from \eqref{P:37}, and
the elimination uses no nonzero Galois translation.

\subsection{The homogeneous equation with zero forcing}
We now have $c=0$ and $r\in\FF_3$. The two end values of the
forcing are both zero before centering. We spell out which
coefficient arguments survive this change. In the notation of
\eqref{F:15}--\eqref{F:22} one has $\tau X=\varepsilon X$ and
the coefficients in the horizontal presentation belong to $K^3$.
The contact estimates in Section~\ref{F:local} use the jumps,
the sign, the degree bound on the derivative and the fourth
trace. They give $\bar b\ne0$ and contact one or two at each end,
independently of the derivatives of the forcing in \eqref{F:14}.
After the centering of \eqref{F:20} we have
$\theta=\theta_0H$ for some $\theta_0\in K$. We temporarily
adopt the coefficient letters of that equation, including its
local variables $r,f,g$.

\proofpart{Contact two}
If one end has contact two, use the local calculation of
Section~\ref{F:second} with $\gamma=1$, through the comparison of
the second jump with the last equation of \eqref{F:22}. It gives
\begin{equation}\tag{P.39}\label{P:39}
 \begin{gathered}
 g_*=y_*=(t_1)_*=m_*=v_{3*}=0,\qquad
 N=n_*=\theta_0\ne0,\\
 a^2=b^2,\qquad bd+ae=0,\qquad f^3=b^4Ne .
 \end{gathered}
\end{equation}
In particular \eqref{F:19} rules out contact one at the other
end. Applying the same calculation there gives
$g=y=t_1=0$, $n=NH$, $l=b^2NH$ by \eqref{F:21}, and $m=\mu S^3$
for some scalar $\mu$. Indeed a quadratic vanishing at $W=\pm H$
is a multiple of $H^2-W^2$. In the third equation of \eqref{F:22}
the coefficient of $v_3$ is $D_*=b^3NH\ne0$ and all other terms
are even in $W$. Its odd part forces $v_3$ to be even. This step
allows both derivatives in \eqref{F:14} to vanish.

\proofpart{Contact one}
Suppose both ends have contact one. The common trace in
\eqref{F:23}--\eqref{F:26} and the sign in \eqref{P:37} give the
same $z$ at both ends, and $x_-=\pm x_+$ in the local notation.
For opposite signs the elimination of Section~\ref{F:opposite}
uses only the coefficient identities to exclude $e\ne0$ and
$e=0,\ Y\ne0$. When $Y=e=0$, the remaining possibilities either
fail the order test on the \'etale chart there or give
$g=0,\ n=NW$ with $N\ne0$. The latter contradicts
$n-g=\gamma^3\theta_0 H$ in \eqref{F:20}. Thus the signs agree.
Equation~\eqref{F:26} and equality of the two $y_*$ give equal
end values of $n,g,t_1,y,l,m$. The linear forms are multiples of
$H$ and the quadratic $m$ is even in $W$. Now $L_2\ne0$ by
\eqref{F:19}, so the second equation of \eqref{F:22} makes
$v_3$ even too. These equalities descend on undoing any auxiliary
scaling, since they express equality of the original coefficients
at $W$ and $-W$.

\subsection{The involution in the degree-nine field}
Undo the centering and put $H=1$. In both cases the coefficients
of the monic polynomial belong to $K^3[S]$, since $W^2=1+\lambda^3S^3$.
The reflection in $Z$ fixes $S$ and negates $W$. It preserves the
actual minimal equation, and hence defines a $K$-involution on
$M=K(Z,X)$ and on the smooth projective model:
\begin{equation}\tag{P.40}\label{P:40}
 \iota(Z)=-1/\lambda-Z,\qquad \iota(X)=X,\qquad
 \iota(v)=1/(\lambda^2 v),\qquad M^\iota=K(S,X).
\end{equation}
Indeed $Z$ is quadratic over the displayed subfield and is moved.

We verify the fixed points, including the case of two contacts of
order two. Both fixed base values $w=1,-1$ lie in the \'etale
locus. As in Section~\ref{F:fixed}, the permutation on each fibre
normalizes $G$, whose normalizer modulo $G$ has order three.
Thus a nonidentity involution fixes just one sheet. At $w=1$
the values of $X/Z$ are negated. They cannot all vanish since this
would remove all poles of the nonconstant $X$. There is one fixed
point there.

At $w=-1$ put $S_0=-1/\lambda$ and work with the centered equation,
$\gamma=1$. If only one sheet were fixed, four exchanged pairs
would have equal $X$-values within each pair. The degree-four
derivative bound forces four distinct double roots and a simple
root, since any additional coincidence increases the degree of
the common divisor with the derivative beyond four. The monic
derivative has no cubic term, and the octic coefficient of the
original polynomial vanishes. Thus the simple root is zero and
\[
 \begin{aligned}
 \mathcal P(X,S_0)&=X(X^4+JX+K_0)^2,\\
 J&=g+e S_0/b,\qquad K_0=-(y+f S_0+iS_0^2)/b .
 \end{aligned}
\]
Here $g,y$ are evaluated at $(H,W)=(1,0)$. Coefficients of $X^6$
and $X^5$ give $aS_0=-J$, $bS_0^2=-K_0$. Since
$[K^3(S_0):K^3]=3$, it follows that $g=0$, $e=-ab\ne0$,
$y=f=0$ and $i=b^2$. The linear form $y$ is a multiple of $H$
in both cases, so $y_*=0$. At contact one the unscaled relation
following \eqref{F:24} gives $e m_*=0$, contradicting
$m_*\ne0$ in \eqref{F:26}. At contact two, $f=0$ contradicts
\eqref{P:39}. All nine sheets at $w=-1$ are fixed.

There are ten fixed points, so the quotient
$\pi_0:Y\to Y_0=Y/\iota$ has genus three. Return to the original
$r\in\FF_3$ and $X=Zf'$. Since $D(1/S)=-(1+w)/Z$,
\[
 (x-r)d_{\Rrel}\log v=-X\,d_{\Rrel}(1/S).
\]
The right side is invariant. Injectivity of the relative logarithm
therefore makes $T_0-rD_1$ an invariant divisor class.

\section{A constant quotient after a prime-to-three extension}\label{sec:descent}

\subsection{Two additional rational classes}
Suppose now that $d_K=3$. Choose a basis $D_1,T_1,T_2$.
We do not require a Frobenius eigenline in the quotient.
Apply \cite[Lemmas~6.2 and~6.3, \S6.3]{Hao} to the two
relative logarithms. They give a common $K$-involution interchanging
the ends with
\[
 \iota^*v_0=\kappa/v_0,\qquad (1-\iota^*)T_i=c_iD_1,
 \qquad\kappa\in K^\times,\quad c_i\in\FF_3 .
\]
Since $\iota^*D_1=-D_1$, the classes $T_i'=T_i-(c_i/2)D_1$
are invariant.

We recall why the fixed point calculation of
\cite[proof of Proposition~10.2]{Hao} applies to this involution.
The geometric count uses only the two logarithms. On the complete
intersection the fixed plane meets the curve in nine points, and
the complementary coordinate point lies on both even equations.
On the hyperbolic cone the four simple zeros and four simple poles
of the invariant parameter on one ordinary fibre cannot be fixed,
since the action on the tangent there would be both $+1$ and $-1$.
There is one fixed point on this fibre. On the other fibre the
polynomial of the invariant parameter has nonzero constant term
and derivative of the form $H^2Z^3(c_1-bZ)$ with $H\ne0$, in
the notation of that proof. There is at most one double root
and no other repeated root. At least seven sheets are fixed.
The tame double cover formula
$18=4g(Y_0)-4+\#\operatorname{Fix}(\iota)$ forces ten fixed
points in total, one on one fibre and nine on the other.
Thus again $g(Y_0)=3$. No descent of the involution beyond $K$
is needed.

\subsection{The normalized projection}
In the case $d_K=3$ set $s_0=v_0+\kappa/v_0$. Among the two
fixed base values the one with just one fixed sheet gives a
unique finite branch value $\alpha$ of $s_0$ on the quotient.
It is separable and unique, hence rational. Put
$\mathfrak t=(s_0-\alpha)/A_Q$. For $d_K=2$ take instead
$\mathfrak t=1/S=1/v+\lambda+\lambda^2v$.
In either case
\begin{equation}\tag{P.41}\label{P:41}
 \begin{gathered}
 [K(Y_0):K(\mathfrak t)]=9,\qquad
 \divi(\mathfrak t)=2D'+O-9R,\qquad
 \divi(d_{\Rrel}\mathfrak t)=D'.
 \end{gathered}
\end{equation}
Here $D'$ is the sum of four distinct points splitting separably,
and $O,R$ are rational. Indeed adjoining $v_0$ recovers $K(Y)$.
In the resulting diagram the two quadratic maps ramify together
at a fixed sheet, whereas each exchanged pair gives a double point
below. This accounts for all finite ramification. The unique simple
point in that fibre is rational, and the two ends map to the same
rational pole. The two quadratic maps are locally unramified of
degree one there, preserving the completed extension with its
jumps and different exponent eighteen. This cancels the double
pole of the differential on the line pulled back with index nine.

Over both $K$ and geometric constants, the quadratic base change
exhibits $G$ as a normal subgroup of index at most two of the
projection group. Its normalizer modulo $G$ has order three,
so both groups equal $G$. In particular the decomposition group
over zero normalizes its inertia involution. It is contained in
the centralizer of order eight in $G$. The quotient by inertia
has order dividing four, and the corresponding residue extension
splits the four double points simultaneously.

\subsection{A regular lift of the base derivation}
We show that $t\partial_t$ on $K$ has a regular lift $\Theta$
to $Y_0$ with $\Theta^3=\Theta$ and $\Theta\mathfrak t=0$.

When $d_K=2$ the operator already constructed has these properties
in the function field upstairs, by $\delta\lambda=\lambda$ and
the expression for $1/S$. Uniqueness of extension through a
separable field extension makes it commute with $\iota$. At $P$,
$\delta$ is regular and the factor $w/(1+w)$ cancels the pole
of $D$, so the induced lifting is regular at $R$. At each double
point, after a separable extension, one may use a completed
parameter whose square is $\mathfrak t$. The derivation kills this
parameter. At all other finite points use \'etaleness. Regularity
descends from these local extensions.

For $d_K=3$ take absolute logarithms of divisor representatives
for the two invariant classes, and average each form with its
pullback by $\iota$. Their relative projections are unchanged.
At a fixed point choose an anti-invariant local parameter $z$
after a separable extension. In an invariant absolute form the
coefficient of $du$ is even and that of $dz$ odd. Hence the two
averages descend to regular absolute forms on $Y_0$, including
at the branch points. Their relative projections are independent
Cartier-fixed forms. Indeed they are independent over $\FF_3$
by pullback and injectivity, and remain independent over geometric
constants by semilinearity of Cartier applied to a shortest
normalized relation. The nonzero exact form $d_{\Rrel}s_0$ lies
in the kernel of Cartier, so these three forms span the relative
canonical space. The third has the regular absolute lift
\[
 ds_0-s_0\,\dlog A_Q=A_Q\,d(s_0/A_Q),
\]
because at $R$ the three polar coefficients of $s_0/A_Q$ are
cubes in the parameter coming from $Q$.

It follows that the connecting map on global forms of the
absolute cotangent sequence is zero. With $du$ as basis the
extension class lies in $H^1(Y_0,T_{Y_0/K})$ and, by Serre
duality, annihilates the products of canonical forms. For a
smooth plane quartic they span the bicanonical space, since
there is no quadratic relation. In the hyperelliptic case
the class is invariant under the canonical involution, and
the invariant bicanonical space over geometric constants is
spanned by $x^j(dx/y)^2$, $0\le j\le4$, on $y^2=h(x)$.
These too are products, and the anti-invariant space pairs
to zero. Hence the sequence splits.

The regular lift $\Theta_0$ of $\partial_u$ is unique, since the
relative tangent bundle has negative degree. Its cube is a
regular relative vector field, hence zero. Evaluation of the
third absolute lift on $\Theta_0$ gives a constant
$\Theta_0s_0-s_0 A_Q'/A_Q$. At a double point $s_0-\alpha$
vanishes to order two, so its derivative vanishes there. The
constant is therefore $\alpha'-\alpha A_Q'/A_Q$. This is exactly
$\Theta_0\mathfrak t=0$. Put $\Theta=(t/t')\Theta_0$, where
$t'=\partial_u t\ne0$. The difference $\Theta^3-\Theta$ again
vanishes by restriction to $K$ and absence of regular relative
vector fields.

\subsection{Descent of the classes}
For either construction and any invariant class $T'$ just obtained,
put $S'=2(\pi_0)_*T'$. This is rational three-torsion on the quotient
and $\pi_0^*S'=2(1+\iota^*)T'=4T'=T'$. There is at least one
nonzero such class. Its relative logarithm is
$F_0\,d_{\Rrel}\mathfrak t$, where
\begin{equation}\tag{P.42}\label{P:42}
 0\ne F_0\in\mathcal L(D'),\qquad
 -\partial^2F_0=F_0^3,\qquad \partial\mathfrak t=1 .
\end{equation}
Indeed the pole bound follows from \eqref{P:41}. In the relative
three-basis $1,\mathfrak t,\mathfrak t^2$ over geometric constants,
$-\partial^2$ extracts the coefficient of $\mathfrak t^2$,
which is $F_0^3$ by Cartier fixedness.

Apply Proposition~\ref{F:constant} to \eqref{P:41} and \eqref{P:42}
with the regular lift just obtained. Its group and jump assumptions
were verified above. We obtain a finite separable extension $L/K$
of degree prime to three and a smooth projective genus-three curve
$C/k$ with
\begin{equation}\tag{P.43}\label{P:43}
                       (Y_0)_L\simeq C_L .
\end{equation}
Here the constant-model argument only needs
$F_0\ne0$ and fixedness in \eqref{P:42}. No assumption on
$\Theta F_0$ enters this application. The splitting
of the double points is controlled by the arithmetic group.
The remaining coordinate scalings in that argument are at most
quadratic at each step, so their compositum with the residue field
still has degree prime to three.

The finite group scheme $J_C[3]$ over the algebraically closed
field $k$ satisfies $J_C[3](L)=J_C[3](k)$, since any field-valued
point factors through the reduction. Thus for each $T_0\in J[3](K)$
there are $b\in\FF_3$ and $S_0\in J_C[3](k)$ such that
\begin{equation}\tag{P.44}\label{P:44}
 (T_0-bD_1)_L=\psi^*S_0,\qquad
 \psi:Y_L\longrightarrow (Y_0)_L\xrightarrow{\ \sim\ }C_L .
\end{equation}
Indeed in dimension two use the invariant generator modulo $D_1$,
and in dimension three use the two adjusted generators on the same
quotient and take linear combinations. This is an equality of
divisor classes. In dimension one the left hand side can be made
zero over $K$ and no quotient is required.

\section{Division on the surface and vanishing at every length}\label{sec:norm}

\subsection{The vertical relations}
For a closed point $c$ of the affine $u$-line let $Z$ range over
the prime components of $U_c$. Restriction to the generic fibre
gives the exact sequence
\begin{equation}\tag{P.45}\label{P:45}
 0\longrightarrow\bigoplus_{c\in k}
 \frac{\bigoplus_{Z\subset U_c}\Z[Z]}{\Z\cdot\sum_{Z\subset U_c}[Z]}
 \longrightarrow\Pic(U)\longrightarrow
 J(K)/\langle D_0\rangle\longrightarrow0 .
\end{equation}
To see this, take closures of divisors on the regular surface.
A relation supported on vertical primes is the divisor of a
generic unit. Such a unit has divisor on $Y$ supported on $P,Q$,
hence is in $K^\times v_0^{\Z}$ since $D_0$ has order nine.
The factor $v_0$ is a global unit. The divisors of $u-c$ are the
whole fibres with multiplicity one on every component by
\'etaleness. Since $k$ is algebraically closed these generate
all relations. The left group is free, so generic restriction
is injective on torsion.

\subsection{Division followed by the finite flat norm}
If $d_K=1$, \eqref{P:4} and \eqref{P:45} already give zero
three-torsion on both sides and hence zero three-primary torsion.
Suppose $d_K>1$. Let $B_L$ be the normalization of $\AAf^1_k$
in $L$ and $N=[L:K]$. This is a smooth curve finite flat over
the line. Write
\[
 U_L=U\times_{\AAf^1_k}B_L,\qquad \sigma:U_L\longrightarrow U .
\]
Here $\sigma$ is finite locally free of rank $N$ and may ramify
on special fibres. The source is smooth, being \'etale over
$B_L\times\Gm$, and integral by flatness and geometric integrality
of the generic fibre.

The map $\psi$ of \eqref{P:44} defines a rational map from $U_L$
to $C$. Embed $C$ in its Jacobian using a $k$-point.
Weil's extension theorem for maps from smooth varieties to abelian
varieties \cite[\S3]{MilneAV} extends the composite everywhere.
Since $C$ is closed and $U_L$ is reduced, the extension factors
through $C$. Denote it by $\Psi:U_L\to C$.

Let $D\in\Pic(U)[3]$. By \eqref{P:4} represent its restriction
by $T_0$ and choose $S_0$ as in \eqref{P:44}. For every $j\ge0$
choose $S_j\in J_C(k)$ with $3^j S_j=S_0$, possible because
multiplication by three is a surjective isogeny and $k$ is
algebraically closed. Thus $3^{j+1}S_j=0$. Regarding $S_j$ as
a line bundle on $C$, set
\begin{equation}\tag{P.46}\label{P:46}
          B_j=\operatorname{Nm}_{\sigma}(\Psi^* S_j)\in\Pic(U).
\end{equation}
The finite flat norm commutes with base change and maps
$\sigma^*\mathcal A$ to $\mathcal A^{\otimes N}$, as follows
from the determinant description
$\det\sigma_*\mathcal B\otimes(\det\sigma_*\cO_{U_L})^{-1}$.
On the generic open curve $D_1$ restricts to zero. Consequently
$B_0$ and $ND$ have the same generic restriction. Both are killed
by three, so injectivity in \eqref{P:45} gives
\begin{equation}\tag{P.47}\label{P:47}
                    3^j B_j=B_0=ND\quad\text{in }\Pic(U).
\end{equation}
Choose $a\in\Z$ such that $aN\equiv1\pmod3$. Then
$3^j(aB_j)=D$ for every $j$.

The order of operations accounts for all components of each fibre.
Indeed after subtracting a principal divisor over the original
generic curve from a representative of $B_0-ND$, let its vertical
coefficients be $e_Z$. Since the class is killed by three, the
integers $3e_Z$ on a given fibre are equal. Thus all $e_Z$ there
are a common $e_c$, and the single function
$\prod_c(u-c)^{e_c}$ removes the residual divisor. This is a finite
product. Ramification and residue degrees over the new base have
already entered the norm. We have made no assertion of torsion
injectivity over $B_L$, whose Picard group may be nonzero.

\subsection{Three-primary torsion}
Suppose $3^rD=0$, $r\ge1$. Apply the construction with $j=r$
to $3^{r-1}D$ to get $3^rB=3^{r-1}D$ with $B$ three-primary.
Now $D-3B$ is killed by $3^{r-1}$. Induction proves \eqref{P:1},
and \eqref{P:2} follows since the image in $\Pic(U)/3$ is zero.

For surjectivity on torsion, start with an arbitrary class in
$\Pic(Y^\circ)[3]$. The construction \eqref{P:44}--\eqref{P:46}
of $aB_0$ uses just this generic class and lifts it to
$\Pic(U)[3]$. Given a generic class killed by $3^r$, lift its
$3^{r-1}$-multiple in this way and divide the lift by $3^{r-1}$
using \eqref{P:1}. Subtracting the restriction of the resulting
class leaves a generic class killed by $3^{r-1}$. Induction and
\eqref{P:45} give the claimed isomorphism. Together with
Proposition~\ref{F:vanishing} this proves Theorem~\ref{thm:main}.

\subsection{Passage to higher lengths}
\begin{proof}[Proof of Corollary~\ref{cor:all}]
For $V=X,U$ the power map on $\Gm$ is injective on the small
\'etale site because all objects are reduced. Its cokernel
sequence yields
\[
 0\longrightarrow\Pic(V)/3^m\longrightarrow H^1(V,\sL_m)
   \longrightarrow H^2(V,\Gm)[3^m]\longrightarrow0 .
\]
The map $\sL_1\to\sL_m$, $h\mapsto h^{3^{m-1}}$, induces inclusion
on the right and multiplication by $3^{m-1}$ on the left. Since
$\Pic(X)=0$, every element of $E_m[3]$ comes from a unique first
class on $X$. Its restriction to $U$ has zero Brauer image, so is
represented by $D\bmod3$ for a line bundle $D$. It vanishes at
length $m$ precisely when $3^{m-1}D=3^m D'$ for some $D'$,
equivalently when $D-3D'$ is killed by $3^{m-1}$. By injectivity
of $i$ this identifies
\[
 E_m[3]\simeq \im i\ \cap\
 \im\big(\Pic(U)[3^{m-1}]\longrightarrow H^1(U,\sL_1)\big)=0
\]
by \eqref{P:2}. As $E_m$ is killed by $3^m$, it is zero.

Finally the periodic descent theorem \cite[Theorem~A]{Hao} gives
\[
 \cK_m(p)\simeq
 \big(E_m\otimes_{\Z/3^m} W_m(k)\big)^{\tau\otimes\varphi},
 \qquad \rho=1\otimes\varphi^{-1}=\tau\otimes1 ,
\]
where $\varphi$ is Witt Frobenius and $\rho$ is the return induced
by cyclotomic restriction. This uses the quotient
$W\Omega^1/V^mW\Omega^1$ with its $dV^m$ terms and the difference
operator on the full product of paths, as in that theorem.
Thus every $\cK_m(p)$ vanishes and so does its direct limit.
\end{proof}

\newpage
\phantomsection
\section*{Computational checks}
\addcontentsline{toc}{section}{Computational checks}
The source archive contains five Python programs and their reference
logs in \texttt{anc/}. With Python 3.12 and SymPy 1.14 installed, run
\begin{center}
\texttt{python3 -IB anc/replay.py -{}-strict}
\end{center}
from the directory containing \texttt{main.tex}. The reference
run used Python 3.12.14 and SymPy 1.14.0. The option shown requires
byte-for-byte agreement with the logs. A line marked
\texttt{REJECTED} records detection of a deliberately altered identity.
\begin{itemize}
\item \texttt{geometry.py} checks the trace, Riccati, Jacobian and
differentiation identities in Section~\ref{sec:independent}.
\item \texttt{fibres.py} constructs the Sylvester determinant, expands
the two ends and checks the degree-$136$ resultant and the
B\'ezout certificate.
\item \texttt{specialization.py} uses elementary arithmetic over
$\FF_9$ to check the reciprocal polynomial calculation and the
separable specialization of cycle type $(4,5)$.
\item \texttt{quartic.py} checks coefficient eliminations, the
involution action, Witt carry terms and the trace comparison.
\item \texttt{independent.py} recomputes the cubic norm and the
resultant by a B\'ezout matrix. It also checks the permutation
counts and examples of the local norm multiplicities.
\end{itemize}
The programs verify finite algebraic calculations. The geometric,
descent and cohomological arguments are given in the text.

\phantomsection
\section*{Author contributions, AI assistance and review}
\addcontentsline{toc}{section}{Author contributions, AI assistance and review}
Rui Hao directed the research on base-change kernels in characteristic three and the extension of the degree-nine analysis to all lengths.

OpenAI's ChatGPT and Codex assisted with developing and checking the arguments, carrying out symbolic and finite-field calculations, preparing the verification programs, drafting and typesetting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version and the accompanying verification files. The internal checks do not constitute external peer review. This manuscript makes no claim of priority.

\phantomsection


\begin{thebibliography}{9}
\addcontentsline{toc}{section}{References}
\bibitem{Hao}
R. Hao, \emph{Cartier Bounds for Base-Change Kernels in THH
Fixed-Point Towers}, Hexagon Math,
\href{https://hexagonmath.org/abs/2612.10817v1}{2612.10817v1}.
\bibitem{MilneAV}
J. S. Milne, \emph{Abelian varieties}, in G. Cornell and
J. H. Silverman (eds.), \emph{Arithmetic Geometry}, Springer,
1986, pp.~103--150.
\bibitem{SerreAG}
J.-P. Serre, \emph{Algebraic Groups and Class Fields},
Graduate Texts in Mathematics \textbf{117}, Springer, 1988.
\end{thebibliography}
\end{document}